\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[margin=1.05in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,enumitem}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={The simplex bound for coverings by equal spherical caps},pdfauthor={Daniel Berlin}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}
\allowdisplaybreaks[2]
\title{The simplex bound for coverings by equal spherical caps}
\author{Daniel Berlin}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We prove L.~Fejes T\'oth's simplex bound for coverings by
congruent spherical caps in every dimension.
If $m$ caps of angular radius $0<r<\pi/2$ cover $S^{n-1}$,
$n\ge3$, then $mV\ge\Omega$, where $V$ is the normalized
volume of a regular spherical simplex of circumradius $r$
and $\Omega$ is the sum of its normalized vertex solid angles.
Aquila established the bound for all radii when $n\le40$
or $n\ge10^{10^{11}}$, and for a restricted range of radii
in the intervening dimensions.
To close this gap, we exploit cancellations across the entire covering
fan to bound the number of caps directly, treating all $n\ge400$ at once.
We use rigorous interval arithmetic to verify the estimates in this
argument and the local comparisons for $41\le n\le399$.
For $n\ge41$, we also prove that equality holds if and only
if the cap centers are the $n+1$ vertices of a regular
simplex or the $2n$ vertices of a regular cross-polytope,
and the caps have the corresponding covering radius.
A full Lean formalization is in progress (see Section~\ref{sec:verification}).\footnote{Lean source: \href{https://github.com/dberlin/random-agent-research/tree/main/spherical-covering}{\nolinkurl{github.com/dberlin/random-agent-research/tree/main/spherical-covering}}.}
\end{abstract}

\section{The bound and the two comparisons}\label{sec:main}
Write $S^{n-1}$ for the unit sphere in $\mathbb R^n$. A cap of centre $p\in S^{n-1}$ and radius $r$ is the closed set
\[
 C(p,r)=\{x\in S^{n-1}:\langle p,x\rangle\ge\cos r\}.
\]
All spherical volumes, including those of links, are fractions of the area of the sphere on which they are measured. Given $n$ independent unit columns $p_i$ with Gram matrix $G$, let $T$ be the intersection of their positive hull with $S^{n-1}$. Let $V(T)$ be its volume and $L_i(T)$ the volume on $S^{n-2}$ of the directions at $p_i$ pointing into $T$. Put
\[
 \Psi_G=\frac{\sum_i L_i(T)}{V(T)},\quad
 s=\sin^2r,\quad K=n\cos^2r=n(1-s),\quad
 a=\frac{K-1}{n-1},\quad G_*=(1-a)I+a\mathbf1\mathbf1^\top.
\]
The eigenvalues of $G_*$ are $K$ and $1-a$ with multiplicities $1$ and $n-1$. Its columns in a Gram representation lie at angular distance $r$ from the direction of their sum. Thus $\Psi_*(s):=\Psi_{G_*}$ is the ratio for a regular spherical simplex of circumradius $r$.

\begin{theorem}\label{thm:cover}
Let $n\ge3$ and $0<r<\pi/2$. If $m$ caps of radius $r$ cover $S^{n-1}$, then
\begin{equation}\label{eq:bound}
 m\ge\Psi_*(\sin^2r).
\end{equation}
For $n\ge41$ equality holds precisely in the following two cases, up to isometry:
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item $m=n+1$, the centres form a regular simplex, and $\cos r=1/n$;
\item $m=2n$, the centres form a regular cross-polytope, and $\cos^2 r=1/n$.
\end{enumerate}
\end{theorem}

Multiplication by the area fraction of a cap gives the density form of the conjecture of L.~Fejes T\'oth \cite[p.~34]{FT}; see \cite[\S6]{JM} and \cite[eq.~(5)]{Caps}. The parameter $n$ here is the ambient dimension. We use Aquila's results \cite{Caps,Four,Aquila} in the following precise form. The bound holds for $3\le n\le40$, and also for $n\ge10^{10^{11}}$. In every dimension it holds for $K\le6.0025$ and $K\ge4000$. For $K\le1$ the equality classification follows from \cite[Every dimension, part (a)]{Aquila}, which uses Schejter's bound $m\ge n+nK$ and its equality case \cite{Schejter}. For $n\ge22$ a stronger, local conclusion holds on certain intervals: subject to
\begin{equation*}\tag{M}\label{eq:M}
 y^\top G y\ge (K/n)(\mathbf1^\top y)^2\qquad(y\in\mathbb R^n),
\end{equation*}
we have $\Psi_G\ge\Psi_*(s)$, strictly unless $G=G_*$, for $1\le K\le6.0025$ or $s\le s_L(n)$ \cite[Intervals of radii, part (b)]{Aquila}. We use the latter interval only for $41\le n\le399$. There $s_L(n)=1-e(n)$, where one takes the last applicable column of
\begin{equation}\label{eq:exterior}
\begin{array}{c|rrrrrrrr}
 n\text{ at least}&41&50&60&80&100&150&200&300\\\hline
 e(n)&.380&.370&.360&.350&.340&.325&.310&.300
\end{array}
\end{equation}
All terminating decimals specifying inequalities or intervals are exact.

Our proof uses two different objects of comparison. A local comparison charges each chamber of a triangulation at least the regular ratio times its volume. It can use \eqref{eq:M} on \emph{signed} vectors, a consequence of a common supporting plane, not of containment of the vertices in an arbitrary cap. The second comparison instead bounds the number of centres directly. It uses cancellations across the complete fan; it gives no assertion about the price of a single chamber. This distinction lets us treat the entire unbounded range $n\ge400$ without a separate verification in each dimension.

\subsection{From a covering to a complete fan}
\begin{lemma}\label{lem:fan}
For a covering as in Theorem~\ref{thm:cover}, there is a triangulation of $S^{n-1}$ whose vertices are exactly the distinct centres, whose chambers satisfy \eqref{eq:M}, and for which
\begin{equation}\label{eq:fan}
 \sum_T V(T)=1,\qquad \sum_T V(T)\Psi_{G(T)}=\#\{\text{distinct centres}\}.
\end{equation}
If $n\ge41$ and $K>1$, a local comparison strict off $G_*$ on all these chambers implies $m>\Psi_*(s)$.
\end{lemma}
\begin{proof}
Remove repeated centres. The support function of their convex hull $B$ in each unit direction is at least $\cos r$, so $B$ contains the ball of radius $\cos r$ about zero. Each centre is exposed by the tangent plane to the unit ball there. Triangulate the boundary of $B$ without adding vertices: order the vertices once and, in each face, cone from the least vertex over the recursively triangulated facets not containing it. This restricts to the same triangulation on common faces, by induction on dimension. Radial projection is a homeomorphism from the boundary onto the sphere. The columns of each chamber lie on a supporting hyperplane $u^\top p_i=h$ with $\|u\|=1$ and $h\ge\cos r>0$. Affine independence on this plane gives linear independence. For every real $y$,
\[
 \Big\|\sum_i y_i p_i\Big\|^2\ge\Big\langle u,\sum_i y_i p_i\Big\rangle^2
 =h^2\Big(\sum_i y_i\Big)^2,
\]
which gives \eqref{eq:M}. The chambers partition the sphere up to null boundaries. At each vertex their links likewise partition the unit tangent sphere, giving \eqref{eq:fan}.

If all chambers had Gram matrix $G_*$, the interior dihedral angle $\theta$ at every codimension-two face would satisfy
\[
 \cos\theta=\frac{a}{1+(n-2)a}.
\]
Indeed the facet normals are the normalized dual columns, with Gram entries before normalization given by $G_*^{-1}$, and the interior angle supplements the angle between outward normals. Since $0<a<1$, the cosine lies between $0$ and $1/(n-1)<\cos(2\pi/5)$. Four such angles sum to less than $2\pi$ and five to more. A transverse circle around a codimension-two face must make a full turn, a contradiction. Thus at least one chamber pays strictly more, and \eqref{eq:fan} proves the claim even if the original list had repetitions.
\end{proof}

\subsection{Gaussian normalization}
For $A\subset\mathbb R^n$ write $I_G(A)=\int_A\exp(-x^\top Gx/2)\,dx$. Let $O_0$ be the positive orthant and $O_1$ the union of the orthants having exactly one negative coordinate. Then
\begin{equation}\label{eq:price}
 \Psi_G=n+\frac{I_G(O_1)}{I_G(O_0)}.
\end{equation}
Indeed a standard Gaussian lies in the cone with probability $V(T)$. Writing the Gaussian as $\sum_i x_i p_i$ gives the common multiplier $(2\pi)^{-n/2}\sqrt{\det G}$ times $I_G(O_0)$. Freeing $x_i$ while retaining the other inequalities gives probability $L_i(T)$: projection onto $p_i^\perp$ removes this coordinate and leaves the cone of tangent directions, and the projected Gaussian is standard there. Summing counts $O_0$ exactly $n$ times and $O_1$ once, apart from null coordinate planes. In particular at $K=1$ the ratio is $2n$. At $\cos r=1/n$ the radial facets of a regular simplex give congruent regular chambers and hence ratio $n+1$ by \eqref{eq:fan}. Both polytopes really cover at the stated radii: their centred inradii are respectively $1/\sqrt n$ and $1/n$, by their facet equations.

\subsection{How the intervals fit together}
\begin{proof}[Proof of Theorem~\ref{thm:cover}]
By the cited theorems we need only prove strictness for $n\ge41$ and $K>1$. In the local ranges below, apply Lemma~\ref{lem:fan}. For $41\le n\le399$ we already have the local comparison up to $6.0025$ and from $ne(n)$ onwards. For $41\le n\le45$ the direct calculation of Section~\ref{chart:main} covers $992\le1600s\le b_n$ with
\[
 (b_{41},b_{42},b_{43},b_{44},b_{45})=(1366,1372,1377,1382,1387).
\]
Here $992/1600=1-.38$ and $n(1-b_n/1600)\le6.0025$ in each case.

For $46\le n\le399$, take the union of the applicable rows of the following table. These are the parts of the angular comparison of Section~\ref{ang:main} used here.
\begin{center}
\begin{tabular}{c@{\qquad}c@{\qquad}c@{\qquad}c}
\toprule
$n$&$K$&$n$&$K$\\\midrule
$46$--$399$&$[6,7]$&$101$--$399$&$[12,18]$\\
$46$--$399$&$[7,9]$&$181$--$321$&$[18,24]$\\
$67$--$399$&$[9,12]$&$251$--$321$&$[24,30]$\\\bottomrule
\end{tabular}
\end{center}
The other local calculations in Section~\ref{chart:main} extend from $K=k$ through $K=ne(n)$ as follows:
\[
\begin{array}{c|rrrrrr}
 n&46\text{--}53&54\text{--}66&67\text{--}76&77\text{--}87&88\text{--}99&100\\\hline
 k&8&9&10&11&12&12\\[3pt]
 n&101\text{--}180&181\text{--}250&251\text{--}335&336\text{--}342&343\text{--}365&\\\hline
 k&18&24&30&40&50&
\end{array}
\]
Thus the local rows overlap through $n=321$. For $322\le n\le365$ the angular comparison reaches $18$, and the covering comparison of Section~\ref{sig:main} gives strictness for $18\le K\le50$, reaching every remaining local row. For $366\le n\le399$ the same argument reaches $120\ge .30n$. Finally for $n\ge400$ the covering comparison applies to every $K\ge6$, overlapping the initial local interval. All joins are inclusive. This proves strictness and leaves exactly the two stated equality cases for $n\ge41$.
\end{proof}

\section{Angular comparison near the large-cap end}\label{ang:main}

\begin{proposition}\label{ang:prop}
Let $G$ be a positive definite $n\times n$ matrix with unit diagonal satisfying \eqref{eq:M}. In each of the following rectangles one has $\Psi_G\ge\Psi_*(1-K/n)$, strictly unless $G=G_*$:
\[
\begin{array}{c|rrrrrr}
 K &[6,7]&[7,9]&[9,12]&[12,18]&[18,24]&[24,30]\\\hline
 n_{\min}&46&46&67&101&181&251\\
 n_{\max}&599&399&399&399&321&321
\end{array}
\]
\end{proposition}

The difficulty is to retain strictness for chambers arbitrarily close to the regular one. A uniform additive error in the price, however small, would lose precisely these chambers. We instead approximate auxiliary functions and subtract their values and first derivatives on the regular locus before estimating the error. This makes the loss proportional to the energy of the deformation. The argument extends the angular comparison of \cite[\S\S16--17]{Aquila}. We give the criterion first and then verify it on closed rectangles in the continuous variables $t=1/n$ and $K$. Only the geometric conclusion requires integral $n$.

\subsection{Reduction to scalar tests}\label{ac:main}
We use the conditional law and tangent construction of
\cite[\S\S16--17, (C1)--(C15)]{Aquila}. The tests below allow small
errors of either sign on the regular diagonal. In particular, we do not
need an exact stationary point there.

Put $t=1/n$, $R=\sqrt K$, $A_0=(K-1)/(1-t)=na$, $b=A_0/R$,
$d=1-a$, $D=G-G_*$, $U=\mathbf1^\top D\mathbf1$ and
$\Pi=I-t\mathbf1\mathbf1^\top$. By \eqref{eq:M}, $D+d\Pi\succeq0$,
so $U\ge0$. Let $\mu$ have density proportional to
$\exp(-w^\top Gw/(2K))$ on the positive orthant. Set
\[
 W=\frac{\sqrt{nK}\,w}{\sqrt{w^\top Gw}},\qquad
 S=t\mathbf1^\top W,\qquad q^2=\mathbb E|Dw|^2=\mathbb E|DW|^2.
\]
Indeed $w$ is $W$ times an independent $\chi_n/\sqrt n$, by polar
coordinates in $G^{1/2}w/\sqrt K$. This factor has second moment one
and mean $\sigma\ge1-t$ (use $\mathbb E\chi_n=(n-1)\mathbb E\chi_n^{-1}$
and Jensen). Stars denote the law or geometry for $G_*$; in
$q_*^2=\mathbb E_*|Dw|^2$ we retain $D$.

Delete coordinate $i$ by setting it to zero in $w$, obtaining $w_{-i}$.
Normalize this vector as for $W$ to obtain $W^\circ$, and write
\[
 T=T_i=t\mathbf1^\top W^\circ,\quad x=(GW^\circ)_i/R,\quad
 r=bT,\qquad v=(DW^\circ)_i=R(x-r).
\]
Here and throughout the angular calculation $r$ is a transverse variable,
not the cap radius. We have $|x|<\sqrt n$ by strict Cauchy--Schwarz,
and $0\le S,T\le1$ by \eqref{eq:M}. More precisely, in a Gram
representation there is a vector of norm at most one with projections
$\sqrt{Kt}$ on every column: the functional assigning that value to
each column is contractive by \eqref{eq:M}. Its projection on the unit
direction represented by $W^\circ$ is $T$. Resolving along column $i$
therefore gives
\begin{equation}\label{ac:projection}
 T\le t\sqrt K\,x+\sqrt{(1-Kt)(1-tx^2)}
 \le 1-\tfrac12 t(\sqrt K-x)^2.
\end{equation}

Conditional on $W^\circ$, put $w_{-i}=\rho W^\circ$, $w_i=\rho Ry$.
The volume element in these variables has radial factor $\rho^{n-1}$;
integrating $\rho$ gives the law $Z^n\,dy/M$ on $y\ge0$, where
\[
 Z=(1+t(2xy+y^2))^{-1/2},\quad M_{m,j}=\int_0^\infty y^jZ^{n+m}\,dy,
 \quad M_m=M_{m,0},\quad M=M_0,\quad N=M_1.
\]
With $Y=RyZ$ one has $W=ZW^\circ+Ye_i$, $S=TZ+tY$ and $(DW)_i=vZ$.
Write $\mathbb E_x$ for this conditional expectation. Then
\[
 z=\mathbb E_x Z=N/M,\quad h=\mathbb E_x(GW)_i=\frac R{(1-t)M},
 \quad \ell=\mathbb E_x Y=h-Rxz,
\]
by integrating $R(x+y)Z^{n+1}$. For a scalar $L_0>0$ set
\[
 G_0(x)=(1-tx^2)^{-(n-1)/2},\qquad f=L_0G_0/M.
\]
Freeing coordinate $i$ extends the integral in $y$ to the whole line,
giving $2M(0)G_0(x)$ by completing the square. Hence by \eqref{eq:price}
$\sum_i\mathbb E f(x_i)=L_0\Psi_G/(2M(0))$, where $x_i$ denotes the
argument $x$ at exit $i$.

Use subscript $0$ for evaluation at the root $h_0=K\ell_0$, that is,
$x_0N(x_0)=(K-1)/(K(1-t))$. On $x>0$, $xN$ increases strictly by
substituting $y=u/x$; it goes from zero to one at $x=\sqrt n$
(where $Z=(1+y/\sqrt n)^{-1}$), and $K<n$.
With primes on $f,\ell$ denoting differentiation in $h$, put
\[
 \beta=\frac{f'_0}{1-K\ell'_0},\qquad Q=-\beta Kh_0\ell'_0,
 \qquad p=f-f_0+\beta(K\ell-h).
\]
By the Signs and convexity lemma of \cite{Aquila}, applied as in
\cite[\S16, The conditional law]{Aquila}, $h$ increases strictly,
$\ell$ decreases, and $f,\ell$ are convex in $h$. Thus for
$\mathcal B_u=u-u_0-u'_0(h-h_0)$ we have
$p=\mathcal B_f+\beta K\mathcal B_\ell\ge0$ when $\beta>0$.

Take $\theta=.22$, $\varepsilon=10^{-10}$ and polynomials $H,C,B$
(depending on $t,K$). Define as in \cite[(C1)]{Aquila}
\begin{equation}\label{ac:fields}
\begin{aligned}
 R_1(T,x)&=f-\mathbb E_x[(S-Y)H(S)+vZC(S)],\\
 F(T)&=R_1(T,r),& g(T)&=\frac{\partial_x R_1(T,r)}{Rz(r)},\\
 P(T,x)&=R_1(T,x)-F(T)-vz(x)g(T),\\
 j(T,x)&=\mathbb E_x[YC(S)-B(S)+\theta vZC(S)],&j_0(T)&=j(T,r).
\end{aligned}
\end{equation}
Here $S=TZ+tY$ also for formal arguments. The following table is indexed
by the left endpoint $k$ of each $K$ interval in Proposition~\ref{ang:prop}.
\[
\begin{array}{c|cccccccc}
 k&l_-&l'&\beta_+&\delta&b_0&b_1^+&a_v&a_j\\\hline
 6&.938&.16&.75&.179&.44&5&500&.18\\
 7,9&1-.42/K&1.1/K&.85&.309&.46&1.7K&2000&.15\\
 12&1-.44/K+.32t&1.1/K&.85&.395&.47&1.7K&2500&.15\\
 18&1-.45/K+.28t&1.1/K&.85&.389&.455&1.7K&2000&.15\\
 24&1-.46/K+.24t&1.1/K&.90&.405&.47&1.7K&2500&.15
\end{array}
\]
Require the centre and support tests
\begin{equation}\label{ac:center}
\begin{gathered}
 l_-<\ell_0<1,\quad -l'<\ell'_0<0,\quad .55<\beta<\beta_+,
 \quad Q>2,\quad 0<n(1-f_0)<\delta,\\
 B(S)\ge b_0+b_1(S-\ell_0)\quad(0\le S\le1),\qquad 0\le b_1\le b_1^+,
\end{gathered}
\end{equation}
the diagonal bounds (now primes denote $T$ derivatives)
\begin{equation}\label{ac:diagonal}
 |F-1|,\ |F'|,\ |F''|,\ |g|,\ |g'|,\ |j_0|,\ |j_0'|\le\varepsilon
 \qquad(0\le T\le1),
\end{equation}
and for every feasible exit the cone tests
\begin{equation}\label{ac:cone}
 P\ge0,\qquad (vz)^2\le a_v(1+2p)P,\qquad
 (j-j_0)^2\le a_j(1+2p)P.
\end{equation}

\subsection{The tangent excess}\label{ac:tangent}
Suppose $\Psi_G\le\Psi_*(s)$. We use the following bounds, grouped by
the constants needed in the proof. The first row allows $n\le599$;
all the others use $n\le399$.
\begin{equation}\label{ac:costs}
\begin{array}{c|rrrrrrr}
 k&\Delta_+&u_+&p_+&b_-&c_L&c_q&c_{\rm loss}\\\hline
 6&.18&.30&.19&.434&.000005&3450&.853\\
 7,9&.31&.40&.34&.436&.000003&16800&.896\\
 12,24&.41&.453&.455&.456&.0000021&23875&.970\\
 18&.39&.442&.44&.447&.000003&18800&.980
\end{array}
\end{equation}
In the regular geometry $v=0$, $\sum_i\mathbb E_* h=nK\mathbb E_* S$
and $\sum_i\mathbb E_*\ell=n\mathbb E_* S$ (here $S$ is taken in that
geometry). Also $\sum_i(S-W_i)H(S)=0$ identically in either geometry.
Thus the regular excess is
\[
 \Delta=\sum_i\mathbb E_*p(x_{*i})
 =n(\mathbb E_*F(T_{*1})-f_0)<\delta+n\varepsilon<\Delta_+ .
\]
In particular $\sum_i\mathbb E(f-f_0)\le\Delta$.

We detail the use of \cite[(C6)]{Aquila} with these constants. Set
$m=\mathbb E W$, $z_i=(Gm)_i-h_0$, $u_i=z_i/h_0$,
$P_i=\mathbb E p(x_i)$ (not the expectation of $P$). Then
\[
 \begin{aligned}
 J_i&=P_i-(\beta/\ell_0)z_i(m_i-\ell_0)\\
 &=\mathbb E\mathcal B_f+\beta K(1-u_i)\mathbb E\mathcal B_\ell+Qu_i^2,\\
 \sum_i J_i&=\sum_i\mathbb E(f-f_0)
 -\frac{\beta}{\ell_0}(m^\top Gm-2h_0\mathbf1^\top m+nh_0\ell_0)
 \le\Delta ,
 \end{aligned}
\]
the last bracket being at least $nK(t\mathbf1^\top m-\ell_0)^2$.
For $u_i>1$ use $m_i(Gm)_i\le K/\sigma^2$: indeed the marginal
density of $w_i$ at zero is $\mathbb E(Gw)_i/K$ by integration by
parts, so its log-concave survival function is at most the exponential
with this rate, and $\mathbb E w=\sigma m$. Using the tangent to $f$
in the first expression for $J_i$ gives
\[
 J_i\ge\beta\left[(1+K|\ell'_0|)z_i-h_0
 -\frac K{\sigma^2\ell_0}\frac{z_i-h_0}{z_i+h_0}\right]\ge Q .
\]
Indeed the bracket increases from $Q/\beta$ at $z_i=h_0$ since
$2\sigma^2\ell_0^2>1$ ($\sigma\ge45/46$, $\ell_0>.93$).
Thus every $J_i$ is nonnegative and no $u_i>1$ can occur. Now
\[
 |u_i|\le\sqrt{\Delta/Q}<u_+,\qquad
 J_i\ge (1-(u_i)_+)P_i+Qu_i^2\ge P_i-P_i^2/(4Q).
\]
First $\sum_iP_i\le\Delta_+/(1-u_+)$, then
$\sum_iP_i\le\Delta_+/(1-\Delta_+/(8(1-u_+)))<p_+$.

The tangent for $f$ gives $\sum_i z_i\le\Delta/f'_0\le\Delta/\beta$;
hence the tangent for $\ell$ gives
$\mathbb E S\ge\ell_0-l'\Delta/(n\beta)$. This holds also with stars,
in particular $\mathbb E_*S_*>.92$. Add the constant
$\mathbb E_*j_0(T_{*1})$ to $B$ so that henceforth
$\mathbb E_*j_0(T_{*i})=0$ for all $i$. This costs at most
$\varepsilon$ in the support bound, leaves $j-j_0$ and $j_0'$ unchanged,
and gives, with $\eta=10^{-5}\mathbf1_{\{q\le.2\}}$,
\begin{equation}\label{ac:support}
 \bar b=\mathbb E B(S),\qquad
 \bar b-\eta\ge b_0-\frac{b_1^+l'\Delta_+}{.55n}
                   -\varepsilon-10^{-5}>b_- .
\end{equation}
Here the minimum dimensions in table order are $46,46,101,181$.

\subsection{Changing the probability law and the exit arguments}\label{ac:transport}
We prove the following version of \cite[(C8)]{Aquila}:
\begin{equation}\label{ac:change}
\begin{aligned}
 \sum_i\left(\mathbb E F(T_i)-\mathbb E_*F(T_{*i})
             +\mathbb E[g(T_i)(DW)_i]\right)&\ge-c_L q^2-.2\eta U,\\
 |(\mathbb E j_0(T_i))_i|&\le10^{-6}q .
\end{aligned}
\end{equation}
For $q>.2$ the losses are at most $2n\varepsilon+\sqrt n\,\varepsilon q$
and $2\sqrt n\,\varepsilon$, respectively, which suffice even for the
smallest $c_L$ at $n\le399$ and for the first row at $n\le599$.

Let $q\le.2$. Write $D_f,D_b$ for the relative entropies of $\mu$
with respect to $\mu_*$ and conversely, and $\mathcal H$ for the
$L^2$ distance of their square-root densities. Throughout, $d>.82$,
$Kd>5$ (for $k=6$ use $d\ge39/45$). We need
\begin{equation}\label{ac:entropy}
 \mathcal H^2\le D_f\le q^2/(2Kd),\quad q_*\le2q,\quad
 |D\mathbf1|\le3q,\quad D_b\le q^2 .
\end{equation}
We give the estimates to make explicit the uniformity of
\cite[(C9)--(C12)]{Aquila}. The first two inequalities follow from
$-\log u\ge1-u$ on the square root of the density ratio and the
orthant Gaussian logarithmic Sobolev inequality used in (C9):
the reference curvature is $d/K$ and the log likelihood gradient
is $-Dw/K$. Thus $\mathcal H\le.32q$. Factoring the difference of
densities and using Cauchy--Schwarz gives
\[
 |(\mathbb E-\mathbb E_*)V|\le
 \mathcal H\sqrt{2(\mathbb E|V|^2+\mathbb E_*|V|^2)}
\]
for any vector statistic $V$. We record a short proof of the moment
bound needed here. For a linear form $X$ of a log-concave random
vector, let $Z=X-X'$ with $X'$ an independent copy. Unless $X$ is
constant, symmetry and log concavity of $Z$ imply that
$S(x)=\Pr(|Z|>x)$ is log concave for $x\ge0$ with $S(0)=1$.
Thus $S(x+y)\le S(x)S(y)$. Integrating this inequality first with
weight one and then with weight $xy$ gives
\[
 \mathbb E Z^2\le2(\mathbb E|Z|)^2,\qquad
 \mathbb E Z^4\le6(\mathbb E Z^2)^2.
\]
Put $m_j=\mathbb E X^j$. Expanding the second inequality and using
$\mathbb E(X^2-8m_1X+4m_1^2)^2\ge0$ to eliminate $m_3$ gives
$m_4\le12m_2^2-8m_1^2m_2\le12m_2^2$. These bounds also hold for
constant $X$. Applying Minkowski to the squared coordinates gives
$\mathbb E|Dw|^4\le12q^4$, and likewise with stars. Hence
$|q_*^2-q^2|\le\sqrt{24}\mathcal H\sqrt{q_*^4+q^4}$, with
$\sqrt{24}\mathcal H<.314$. This gives $q_*\le2q$ and then
$q_*\ge|\mathbb E_*DW_*|=|D\mathbf1|\mathbb E_*S_*$.

For the reverse entropy a midpoint argument avoids a transport map.
Write $\rho,\tau$ for the densities of $\mu,\mu_*$, respectively,
$H_D(w)=w^\top Dw/(2K)$ and $C_D(w)=|Dw|^2/(2Kd)$. Set
\[
 A_D(x)=\log(\tau(x)/\rho(x))-C_D(x),\qquad B_D(y)=-C_D(y).
\]
Then
\[
 \log\tau(x)+A_D(x)+\log\rho(y)+B_D(y)
 \le 2\log\tau((x+y)/2).
\]
Indeed the two normalization constants cancel, and
\[
 H_D(x)-H_D(y)=\frac{(x-y)^\top(Dx+Dy)}{2K}
 \le\frac{d|x-y|^2}{4K}+C_D(x)+C_D(y).
\]
The first term is at most the midpoint gain of the regular quadratic
potential. Applying Pr\'ekopa--Leindler to $\tau e^{A_D},\rho e^{B_D},\tau$
and using Jensen's inequality gives
\[
 0\ge\mathbb E_* A_D+\mathbb E B_D
   =D_b-\frac{q_*^2+q^2}{2Kd}.
\]
The exponential factors may first be truncated from above and the
truncation then removed by monotone convergence. This proves
\eqref{ac:entropy}.

On the same input $w$ compare
\[
 h_i^D=\frac{w_{-i}^\top Dw_{-i}}{w_{-i}^\top G_*w_{-i}},
 \qquad T_i=T_{*i}(1+h_i^D)^{-1/2}.
\]
Both arguments belong to $[0,1]$ under either law by \eqref{eq:M}.
Factoring the difference of squares gives
\[
 |T_i-T_{*i}|\le |h_i^D|,\qquad
 |T_i-T_{*i}+\tfrac12 T_{*i}h_i^D|\le (h_i^D)^2 .
\]
For example, with $u=\sqrt{1+h_i^D}$ the second remainder equals
$T_i(u-1)^2(u+2)/2$. Under the regular law put
$Z_i^2=W_{*,-i}^\top G_* W_{*,-i}/(nK)$, where $W_{*,-i}$ deletes
coordinate $i$ without renormalizing. We claim that for every bounded
nonnegative function $J$ of the deleted direction,
\[
 \mathbb E_*[Z_i^4 J]\ge(1-4/n)\mathbb E_*J.
\]
Indeed, write $Q(w)=w^\top G_*w$ and $A_i=w_i(G_*w)_i$.
Scaling coordinate $i$ by $s>0$ raises $Q$ by at most $(s^2-1)A_i$,
since the off-diagonal entries are nonnegative. Changing variables
and using $e^u\ge1+u$ gives
\[
 s^{-1}\mathbb E_*J\ge\mathbb E_*J+(1-s^2)\mathbb E_*[A_iJ]/(2K).
\]
The two sides agree at $s=1$, so $\mathbb E_*[A_iJ]=K\mathbb E_*J$.
Now $Q(w)(1-Z_i^4)\le2(Q(w)-Q(w_{-i}))\le4A_i$.
Radial independence and $\mathbb E_* Q=nK$ give the claim. Also
\[
 nK Z_i^2 h_i^D=(W_*-2W_{*i}e_i)^\top DW_*,
\]
whose square is at most $(nK/d)|DW_*|^2$ by reflection. Squaring
and summing, with $J=(h_i^D)^2$ in the claim, gives
$\|h^D\|_{2,*}\le q_*/\sqrt{(1-4/n)Kd}\le2q$; the norm denotes the
root mean square of the Euclidean length.

For the second line of \eqref{ac:change}, change law on the vector
$(j_0(T_i))_i$, subtracting the constant introduced by centring
inside the difference of expectations. Then change arguments under
$\mu_*$. The two costs total at most
$(.64\sqrt n+2)\varepsilon q<10^{-6}q$. For the $g$ term use
$\sum_i g(T_i)(Dw)_i/\sigma$, whose expectation is unchanged by
the radial identity. Changing law costs at most
$.32\sqrt{10n}\,\varepsilon q^2/\sigma$ by the density bound and
$q_*\le2q$. Changing arguments costs at most
$\varepsilon\|h^D\|_{2,*}q_*/\sigma$. The remaining regular expectation
is linear in $D$ and permutation invariant, so we may replace $D$ by
its permutation average, with diagonal zero and off-diagonal entries
$U/(n(n-1))$. This matrix has operator norm $U/n$, so the remaining
cost is at most $\sqrt{K/d}\,\varepsilon U/\sigma$ since
$\mathbb E_*|w|^2\le nK/d$.

For $L_D=\sum_i(F(T_i)-1+\varepsilon)$ and its regular counterpart
$L_{\ast}=\sum_i(F(T_{*i})-1+\varepsilon)$, we have
$0\le L_D,L_{\ast}\le2n\varepsilon$. Write $s=\sqrt{\rho/\tau}$.
Since $s-1\ge\log s$, expanding the square gives
\[
 s^2 L_D\ge L_D+ L_{\ast}\log(\rho/\tau)
                   +2(s-1)(L_D-L_{\ast}).
\]
The log likelihood ratio is $-D_b-H_D+\mathbb E_*H_D$, so
\[
 \mathbb E L_D\ge\mathbb E_*L_D-2n\varepsilon q^2
 -\operatorname{Cov}_*(L_{\ast},H_D)
 -2\mathcal H\|L_D-L_{\ast}\|_{2,*}.
\]
Here $\|L_D-L_{\ast}\|_{2,*}\le2\sqrt n\,\varepsilon q$ by the
argument bound. Taylor expansion gives
\[
 L_D\ge L_{\ast}-\tfrac12\sum_i F'(T_{*i})T_{*i}h_i^D
                       -\tfrac32\varepsilon |h^D|^2 .
\]
In expectation the linear term costs at most $\varepsilon U/(2d)$
by permutation averaging ($|h_i^D|\le U/(nd)$ after replacement),
and the remainder costs at most $6\varepsilon q^2$. For the covariance
with $L_{\ast}$ the same averaging gives
$0\le\mathbb E_*H_D$ and
$\mathbb E_*(L_{\ast}H_D)\le n\varepsilon U/d$:
the averaged quadratic is nonnegative on the orthant and at most
$U|w|^2/(2nK)$. In total the coefficients
of $q^2$ and $U$, respectively, are at most
\[
 \varepsilon\left(\frac{.32\sqrt{10n}+4}{\sigma}+2n+6+
             \frac{4\sqrt n}{\sqrt5}\right)<c_L,\qquad
 \varepsilon\left(\frac{\sqrt{K/d}}{\sigma}+\frac1{2d}
             +\frac nd\right)<.2\eta .
\]
This proves \eqref{ac:change}.

\subsection{Closing the comparison}\label{ac:closure}
Set
\[
 P_\Sigma=\sum_i\mathbb E P(T_i,x_i),\quad
 \xi=\mathbb E[WC(S)],\quad e=\xi-\bar b\mathbf1,\qquad
 z'=D(\xi-\eta\mathbf1).
\]
For a linear form $X$ in $w$ one has $\mathbb E X^2\le5(\mathbb E|X|)^2$
as in \cite[(C13)]{Aquila}. Indeed, for an independent copy $X'$,
$|X-X'|$ has log-concave survival function $A$ by symmetry and
log-concavity of the marginal density in the nonconstant case.
Then $A(u+v)\le A(u)A(v)$ for $u,v\ge0$; integrating gives
$2\operatorname{Var} X\le2(\mathbb E|X-X'|)^2\le8(\mathbb E|X|)^2$.
Radial independence and $\sigma\le1$ transfer the inequality to $W$.
Since $\mathbb E|(DW)_i|=\mathbb E(|v|z)$ and
$\mathbb E j(T_i,x_i)=(e+\theta D\xi)_i$, weighted Cauchy--Schwarz
in \eqref{ac:cone}, using $\mathbb E(1+2p)\le1+2p_+$ at each exit,
gives
\[
 \begin{aligned}
 q^2&\le5a_v(1+2p_+)P_\Sigma=c_qP_\Sigma,\\
 |e+\theta z'|&\le\sqrt{a_j(1+2p_+)P_\Sigma}
                 +(10^{-6}+3\theta\,10^{-5})q .
 \end{aligned}
\]
Here we used \eqref{ac:change} and, only when $\eta\ne0$,
\eqref{ac:entropy} for $D\mathbf1$.

Apply $D+d\Pi\succeq0$ to $\xi-\eta\mathbf1=e+(\bar b-\eta)\mathbf1$.
Completing the square yields
\[
 (\bar b-\eta)(\mathbf1^\top D\xi-\eta U)
 \ge-d|e|^2-e^\top z'
 \ge-\frac{|e+\theta z'|^2}{4\theta(1-d\theta)} ,
\]
since the difference after clearing the denominator is
$|(1-2d\theta)e-\theta z'|^2$. By \eqref{ac:support} and $d\le1$,
the total fractional loss is bounded in each row of \eqref{ac:costs} by
\[
 \frac{(\sqrt{a_j(1+2p_+)}+
           (10^{-6}+3\theta\,10^{-5})\sqrt{c_q})^2}
      {4\theta(1-\theta)b_-}+c_Lc_q<c_{\rm loss}<1 .
\]
Finally, summing \eqref{ac:fields}, the $H$ correction vanishes and
the $C$ correction contributes $\mathbf1^\top D\xi$. The linear
term $vz g$ has expectation $\mathbb E[g(T_i)(DW)_i]$.
Thus by \eqref{ac:change}
\[
 \frac{L_0}{2M(0)}(\Psi_G-\Psi_*(s))
 \ge .8\eta U+(1-c_{\rm loss})P_\Sigma .
\]
For $D\ne0$, $q>0$ by the positive density on the open orthant,
so $P_\Sigma>0$, a contradiction. Consequently
\eqref{ac:center}--\eqref{ac:cone} suffice for
Proposition~\ref{ang:prop}. It remains to verify these scalar tests.

\subsection{A common diagonal and the strip \texorpdfstring{$6\le K\le7$}{6 to 7}}\label{ab:main}
We verify the scalar criterion of Section~\ref{ac:main} on the closed rectangle
\[
 1/599\le t\le1/46,\qquad 6\le K\le7.
\]
Only the application to a simplex requires $1/t$ integral. We describe the
calculation in detail here, then give the changes for the other strips.
All file names in this subsection are relative to \texttt{certificates/uniform62/}.

Use $w=(t-t_c)/t_w$ with $t_c,t_w$ the midpoint and half-width, and
$\lambda=2K-13$; both variables run from $-1$ to $1$. Here $w$ is a scalar,
not the Gaussian vector. Put $\xi=K-1$, $a=t\xi/(1-t)$, $R=\sqrt K$,
$b=\xi/((1-t)R)$, $r=bT$ and $V=bS$. In these coordinates
\[
 V=(r+ay)Z,\qquad b(S-Y)=(r-\xi y)Z,\qquad v=R(x-r).
\]
Thus all radii have the same diagonal $x=r$, and $0\le r\le b\le R_{\max}=2.33$
(the code's \texttt{R} is $R_{\max}$). Write
\[
 H(S)/b=\sum h_k V^k,\quad RC(S)=\sum c_k V^k,\quad B(S)=\sum B_k V^k.
\]
The degree in $V$ is 30. These coefficients and the scalar $L$ in
$f=LG_0/M$ are tensor Chebyshev polynomials of degrees at most $(26,22)$ in
$(w,\lambda)$. In \texttt{fit.py} the proposal uses $27\times23$ parameter
nodes, solving first for $h_k,L$ on 32 diagonal nodes and then for $c_k,B_k$
on 31 nodes. The final dyadic midpoints define the polynomials; neither
accuracy of collocation nor conditioning of these solves is assumed. In
particular the verification workers receive these coefficients as exact
mantissa--exponent pairs.

With $Z=(1+t(2xy+y^2))^{-1/2}$, all integrals below from zero to infinity, set
\[
 \begin{gathered}
 J_{q,k}=\int Z^{n+q}V^k\,dy,\qquad Y_k=\int yZ^{n+1}V^k\,dy,\\
 M=J_{0,0},\qquad N=J_{1,0}=M_1,\qquad G_0=(1-tx^2)^{-(1-t)/(2t)}.
 \end{gathered}
\]
Multiplying out the conditional expectations gives the two numerators
\begin{equation}\label{ab:raw}
\begin{aligned}
 \mathcal U&=M(R_1-1)=LG_0-M+
 \sum_k\big[\xi h_k Y_k+\{r(c_k-h_k)-xc_k\}J_{1,k}\big],\\
 \mathcal V&=Mj=\sum_k\big[c_kY_k-B_kJ_{0,k}+.22(x-r)c_kJ_{1,k}\big].
\end{aligned}
\end{equation}
Together with $M,N,Q_0=5/(1-t)-6xN$ these are the fields to be
approximated. At fixed $t$ they are polynomials in $r,\lambda$ with
univariate functions of $x$ as coefficients. We shall divide by $x-r$
polynomially, never by an interval containing zero.

\paragraph{Moments at real nodes.}
The beta integral and \cite[(C14)--(C15)]{Aquila} give
\[
 M(0)=\frac{\sqrt{\pi n}\,\Gamma((n-1)/2)}{2\Gamma(n/2)},\qquad
 N(0)=\frac{\pi}{2(1-t)M(0)},\qquad M'(0)=N'(0)=-1.
\]
Here and below derivatives of moments are in $x$. To pass from coefficient
$l$ to $l+2$ multiply by $(1+(l-1)t)/(l+2)$ for $M$ and $(1+lt)/(l+2)$
for $N$. For $|x|\le u=3.5$ both degree-470 truncations have error
$<10^{-100}$: start at $2,2u$ for the two parities and iterate
$u^2(1+l/46)/(l+2)$. At orders 470 and 471 the bounds are $<7\cdot10^{-103}$
and subsequent ratios are below $.3$. Similarly at $u=2.33$ degree 200
has error $<10^{-67}$, with subsequent ratios below $.15$.
For $M_{m,j}=\int y^j Z^{n+m}\,dy$ the remaining entries in
\texttt{moments} follow by integrating the derivatives of
$(y+x)Z^{n+m-2}$ and $y^{j-1}Z^{n+m-2}$:
\begin{align*}
 (1+(m-2)t)(1-tx^2)M_{m,0}&=(1+(m-3)t)M_{m-2,0}-tx &&(m\ge2),\\
 (1+(m-2)t)(M_{m,j}+xM_{m,j-1})&=\mathbf1_{j=1}+(j-1)M_{m-2,j-2} &&(1\le j\le m),
\end{align*}
omitting the last term at $j=1$. Binomial expansion of $(r+ay)^k$ now
supplies \eqref{ab:raw}.

\paragraph{A holomorphic surrogate.}
The ellipse for $w$ will cross $t=0$. We do not continue the gamma ratio
through zero. Only for the error analysis replace $\log M(0)$ by
\begin{equation}\label{ab:stirling}
\begin{aligned}
 &\tfrac12\log(\pi/2)+\left(\frac1{2t}-1\right)\log(1-t)+\tfrac12\\
 &\quad+\sum_{j=1}^{45}\frac{\mathcal B_{2j}(2t)^{2j-1}}{2j(2j-1)}
 \big((1-t)^{1-2j}-1\big),
\end{aligned}
\end{equation}
where $\mathcal B_i$ are Bernoulli numbers, and define the surrogate for
$N(0)$ by the same product identity. This is Stirling's expansion at
$(n-1)/2,n/2$ with a removable singularity at $t=0$. On the positive real
axis the absolute remainder in $\log\Gamma$ is bounded by the first omitted
term (Stirling's remainder theorem). Since both arguments are at least
$22.5$, this is at most $4\cdot90!/((2\pi)^{92}22.5^{91})<2\cdot10^{-58}$
for each, using $|\mathcal B_{2j}|\le4(2j)!/(2\pi)^{2j}$. For $|t|\le.04$
the terms before the sum other than $\tfrac12\log(\pi/2)$ have modulus
$<.07$ by the log series; the sum is bounded by
\[
 2\sum_{j=1}^{45}\frac{4(2j-2)!}{(2\pi)^{2j}}
 (2\cdot.04/.96)^{2j-1}<.017.
\]
Thus both surrogate initial values have modulus below 2, and the errors in
both real initial values are $<10^{-55}$.

\paragraph{Majorants for interpolation.}
For $|t|\le\tau\le.04$, $|x|\le u$, $\tau u^2<1$, put
$G_{\rm maj}=(1-\tau u^2)^{-1/(2\tau)}$.
The even series of $G_0$ starts at 1 and has the multiplier for $M$.
Separating the first factor $1-t$ and comparing to the binomial series gives
\[
 |G_0|\le(1+\tau)G_{\rm maj},\qquad
 |M|,|N|\le\big(2(1+\tau)+u\big)G_{\rm maj}\le12G_{\rm maj}
\]
for the ranges below, using the surrogate at complex $t$. For the odd
terms use $(1+(2i+1)\tau)/(2i+3)\le(1+2i\tau)/(2i+2)$.
The same moment bounds apply to the real replacement errors divided by
$10^{-55}$, by linearity of the series in the initial values.

For the propagation in \texttt{approx\_bound} put
$z_a=r-ax$, $e_k=1+(k-1)t$, $f_k=1+kt$, $D_x=1-tx^2$. Then
\begin{equation}\label{ab:rec}
\begin{aligned}
 Y_k&=(r^k+kaJ_{0,k-1})/e_k-xJ_{1,k},\\
 J_{2,k}&=\big((1-t)J_{0,k}+ktz_aJ_{1,k-1}-txr^k\big)/(f_kD_x),\\
 J_{0,k+1}&=z_aJ_{1,k}+a(r^k+kaJ_{0,k-1})/e_k,\\
 J_{1,k+1}&=z_aJ_{2,k}+a(r^k+kaJ_{1,k-1})/f_k.
\end{aligned}
\end{equation}
Indeed integrating the derivative of $(r+ay)^k Z^{n+k-1+q}$ gives
$\int(y+x)Z^{n+1+q}V^k\,dy=(r^k+kaJ_{q,k-1})/(e_k+qt)$ for $q=0,1$.
Use $V=(z_a+a(y+x))Z$ for the last two lines. For the second, integrate
the derivative of $(y+x)Z^nV^k$ and substitute
$t(y+x)^2=Z^{-2}-D_x$. Terms multiplied by $k$ vanish at $k=0$.
These identities give holomorphic continuations for the surrogate fields
by recurrence; they are affine in the starting moments, so the absolute
recurrence also bounds their differences.

Use $|r|\le2.34$, real $|\lambda|\le1$ and the following three modes,
where an ellipse of radius $\rho$ is the image of $|\zeta|=\rho$ under
$(\zeta+\zeta^{-1})/2$, with its interior:
\[
\begin{array}{c|ccc}
 &w&u&\text{quantity bounded}\\\hline
 0&\text{ellipse }5&3.51&\text{surrogate}\\
 1&[-1,1]&3.5(2.6+1/2.6)/2&\text{real-parameter fields}\\
 2&[-1,1]&3.51&\text{replacement error}/10^{-55}
\end{array}
\]
Take $\tau$ the rightmost $t$ and $t_-$ the leftmost. The program checks
$t_->-.015$, $\tau<.04$, $1-\tau u^2>0$. Thus $|1+jt|\ge1+jt_->0$
for $0\le j\le30$. Use $|a|\le6\tau/(1-\tau)$,
$|z_a|\le2.34+u|a|$, and take absolute sums of calibration coefficients
with weights $5^i$ for $T_i(w)$ in mode 0, unit weights otherwise.
In \eqref{ab:raw} and $Q_0$ the external factors $x$ can be independent
variables of modulus at most $u$. Applying these bounds to \eqref{ab:rec}
and \eqref{ab:raw} gives a common majorant of
\emph{twice} the program's \texttt{total} in each mode: its $40\cdot12G_{\rm maj}$
covers $M,N,Q_0$ and the subtracted $M$, while the doubling covers
$1+\tau$ on the $L G_0$ term without any normalization assumption on $L$.
We therefore double each of the three error tests below.

\paragraph{Interpolation including derivatives.}
At $m$ nodes $\cos((2i+1)\pi/(2m))$, $0\le i<m$, interpolation uses the
discrete cosine transform, with row $k$ equal to the values of $T_k$
times $(2-\mathbf1_{k=0})/m$. Discrete orthogonality and Cauchy--Schwarz
bound the operator norm on the real interval by $\sqrt{2m}$. For a
function bounded by $B$ on the ellipse of radius $\rho$, Laurent expansion
gives coefficients bounded by $2B\rho^{-j}$. At the nodes each omitted
$T_j$ agrees with zero or with $\pm T_l$, $l<m$, by the cosine formula.
The error is therefore at most $4B\rho^{1-m}/(\rho-1)$.

Use 88 nodes in $w$ and, at those nodes, 158 nodes in $x/3.5$ for the
moments and $G_0$. Multiply externally by $x$ \emph{after} interpolation,
retaining degree 158. For partial derivatives in $x,r$ of total order
at most two the tests, with $B=2\,\texttt{total}$ in each respective mode,
give upper bounds
\[
 20000\,B\,\frac{4\cdot5^{1-88}}{5-1},\qquad
 100 B\,158^4\,2.6^{-158},\qquad
 20000\,B\,10^{-55},
 \qquad\text{each }<2\cdot10^{-20}.
\]
Indeed modes 0 and 2 allow Cauchy disks of radius $.01$. In mode 1 use
Markov's inequality twice for $T_j$ and its alias ($j^2,j^4$), and
Cauchy disks of radius $.01$ in $r$ and the independent external $x$.
Even after the product rule each polynomial factor with its coefficient
costs at most $4j^4$ times the coefficient bound for $j\ge158$.
Summing uses $\sum_{j\ge158}(j/158)^4\,2.6^{158-j}<2$, giving the stated
conservative factor 100. Compare first with the surrogate, interpolate
it in $w$, return to the true functions at the $w$ nodes and interpolate
in $x$ there. The $w$ norm is below 14. Including up to four partials
in differentiation along $x=r$, the error is at most
\[
 4(1+1+14+14)\,2\cdot10^{-20}<3\cdot10^{-18}.
\]
This also bounds the errors of first and second Taylor divided differences
in $x$ about $r$, by the integral remainder, including at coincidence.

\paragraph{The centre.}
We give the independent normalization tests before using $p$ in the cone
estimates. Write $h_c=1-t$ (not the conditional mean $h$), $m=M(x)$,
$\nu=N(x)$ and
\[
 q_c=1-h_cxm,\qquad b_1=1-h_c\nu(x+m),\qquad d_1=q_c-Kb_1.
\]
The centre $h_0=K\ell_0$ has equation $Kh_c x_0N(x_0)=K-1$.
In \texttt{centers.py} a tensor polynomial $\widehat x$ of bidegree
$(12,12)$ is proposed from seven Newton steps starting at $2.1$ at
each of $13\times13$ nodes. The coefficient sums (excluding the constant
when bounding variation) certify $1.8<\widehat x<2.32$ and, with weights
$2^{i+j}$ on the full sums, $|\widehat x|<3$, $|L|<1$ on the product of
radius-2 ellipses. Evaluate the following twelve fields at $x=\widehat x$:
\begin{equation}\label{ab:centre}
\begin{gathered}
 Kh_c x\nu-(K-1),\quad m-LG_0,\quad LG_0-(1-.179t)m,\\
 1-.938^2K(h_cm)^2,\quad K(h_cm)^2-1,\quad q_c,\quad -b_1,\quad
 b_1+.16q_c,\quad d_1,\\
 (.995h_cm)^2-K(.55d_1)^2,\quad K(.75d_1)^2-(h_cm)^2,\quad
 -.995Kb_1-2q_cd_1.
\end{gathered}
\end{equation}
The ellipses give $|t|<.025$, $|K|<8$, so
$|m|,|\nu|\le(2(1+.025)+3)(1-.025\cdot9)^{-20}<1000$ and
$|G_0|<200$ for the surrogate. Substitution bounds each field by $10^{18}$,
the first by $10^5$. Interpolate on $92\times92$ nodes. The successive
errors sum to at most $4\cdot2^{-91}(1+\sqrt{184})$ times the respective
bound, hence below $3\cdot10^{-8}$ and, for the first, $10^{-19}$.
Replacing initial values and using degree 200 at the real nodes adds
less than $10^{-40}$: even on $|m|,|\nu|\le 2$, $|G_0|\le200$ the
partial derivatives in $m,\nu$ are below $10^{10}$ by substitution,
and the two interpolation norms multiply to at most 184.

The absolute coefficient sum for the first interpolant plus $10^{-13}$
is below $10^{-11}$. For each other interpolant keep both indices through
13, convert to Bernstein degree 14 in both arguments and subtract the
absolute omitted sum and $10^{-13}$ from every coefficient. The tested
lower endpoints exceed $10^{-5}$. Here and below we use the nonnegative
basis $\binom di s^i(1-s)^{d-i}$ on a linearly rescaled interval
$0\le s\le1$; the coefficients of $\sum p_j s^j$ in it are
$\sum_{j\le i}p_j\binom ij/\binom dj$, a factorial convolution.
The basis sums to one.

To transport the signs to $x_0$, substitute $v'=xy$ in $xN$.
Its derivative on $[1.79,2.33]$ is at least
\[
 \int_{.5}^1\frac{(1+t)(v')^2}{x^3}
 (1+t(2v'+(v')^2/x^2))^{-(n+3)/2}\,dv'
 \ \ge\ \frac{.125}{2.33^3}e^{-1.066(1+.5/1.79^2)}>.002.
\]
The first test thus locates the root within $10^{-9}$ of $\widehat x$.
Dropping $y^2$ gives $m,\nu<.6$ on this interval, and the derivative
integrals are bounded in modulus by their values at zero, namely 1.
Consequently $|q_c|,|b_1|\le1$, $|d_1|\le8$, $|d_1'|<34$;
also $|G_0'|<100$. Differentiating \eqref{ab:centre} gives derivative
bounds below 4000 for the last eleven entries, so their changes cost
less than $4\cdot10^{-6}$. All eleven are positive at $x_0$.

In particular $1-.179t<f_0<1$, so $f_0>.995$ and $L>0$.
By \cite[(C15)]{Aquila}, $D_xM'=-q_c$, $D_xN'=xN-1$.
Differentiate $h=R/(h_cm)$, $\ell=h-Rx\nu/m$, $f=LG_0/m$,
using $D_xG_0'=h_c xG_0$. This gives at the root
\[
 \ell_0=\frac1{Rh_cm},\qquad
 \ell'_0=\frac{b_1}{q_c},\qquad
 \beta=\frac{f_0h_cm}{R d_1},\qquad
 Q=-\frac{f_0Kb_1}{q_cd_1},
\]
where $\ell'_0$ is in $h$. The remaining signs therefore imply
$.938<\ell_0<1$, $-.16<\ell'_0<0$, $.55<\beta<.75$ and $Q>2$.

\paragraph{Diagonal cancellation.}
Set $q_r=r/R_{\max}$. At each $w$ node and for each power of $\lambda$,
use powers of $q_r$ and the Chebyshev basis in $x/3.5$.
For input coefficients $a_j$ the quotient by $x-r$ has coefficients
computed downwards from zeros above its degree by
\[
 b_{j-1}=2(a_j+rb_j)/3.5-b_{j+1}\quad(j\ge1),
 \qquad b_0\gets b_0/2\quad\text{at the end}.
\]
The remainder is $a_0+rb_0-3.5b_1/2$ by the Chebyshev product rule.
Dividing $\mathcal U$ twice and $\mathcal V$ once thus gives as remainders
the approximations to $\mathcal U(r,r),\mathcal U_x(r,r),\mathcal V(r,r)$.
In \texttt{check.py}, \texttt{bound\_diag} converts these and their
total $r$ derivatives to Bernstein degree 190 on $0\le q_r\le1$.
Summing absolute bounds over $\lambda$ powers, the node tests give
\[
\begin{array}{c|ccc}
 &0&1&2\\\hline
 \mathcal U(r,r)&3\cdot10^{-19}&3\cdot10^{-17}&4\cdot10^{-15}\\
 \mathcal U_x(r,r)&8\cdot10^{-18}&10^{-15}&\\
 \mathcal V(r,r)&2\cdot10^{-18}&3\cdot10^{-16}&
\end{array}
\]
Multiply by 14 and add $3\cdot10^{-18}$ for the true fields.
Here $M,N>.12$ by integrating on $[0,.5]$, using the lower bound
$\exp(-(1+1/46)(2.33+.25)/2)$ for the integrands. Their derivative
moduli of orders one and two are at most 1 and 2 by comparison at zero.
Use the identities on the diagonal
\begin{equation}\label{ab:diagonal}
 M(F-1)=\mathcal U,\qquad N Rg=\mathcal U_x-(F-1)M',\qquad
 Mj_0=\mathcal V .
\end{equation}
For example for $M A=D$ use successively
$|A|\le |D|/.12$, $|A_r|\le(|D_r|+|A|)/.12$,
$|A_{rr}|\le(|D_{rr}|+2|A_r|+2|A|)/.12$.
Applying these rules also with $N$, and charging $b\le2.33$ per
$T$ derivative, gives
\[
 |F-1|<7\cdot10^{-17},\qquad |Rg|<1.6\cdot10^{-15},\qquad
 |j_0|<3\cdot10^{-16}.
\]
The required $T$ derivatives ($F',F'',g',j_0'$) are below
$4\cdot10^{-12}$ in modulus.

\paragraph{Off the diagonal: errors in the quotients.}
For a field $A$ let $[A]_i$ be the remainder after subtraction of its
Taylor polynomial in $x$ at $r$ through degree $i-1$, divided by
$(x-r)^i$ and continuously extended. The two quotients from the division
above approximate $[\mathcal U]_2,[\mathcal V]_1$. By \eqref{ab:diagonal}
the fields actually needed are
\begin{equation}\label{ab:quotients}
\begin{aligned}
 D_P&=\frac{MP}{(x-r)^2}
      =[\mathcal U]_2-(F-1)[M]_2-Rg[N]_1,\\
 D_j&=\frac{M(j-j_0)}{x-r}
      =[\mathcal V]_1-j_0[M]_1 .
\end{aligned}
\end{equation}
On $|x|\le3.5$ completing the square and extending integration to the
whole line bounds $M,N$ by $4(1-3.5^2/46)^{-23}<6000$
(use that $(1-ct)^{-1/t}$ increases in $t$). From
$D_x A'=\gamma x A-1$, $D_x A''=\gamma A+(\gamma+2t)xA'$
for $(A,\gamma)=(M,1-t),(N,1)$, both derivative orders are below
$10^6$ in modulus. By Taylor's theorem the corrections in
\eqref{ab:quotients} therefore cost less than $10^{-8}$.

Here are the remaining error charges in \texttt{check.py}.
\begin{itemize}[leftmargin=*,nosep]
\item At each $w$ node retain 15 powers of $\lambda$ starting with the
constant, 30 modes of $T_i(2q_r-1)$ and 72 modes of $T_j(x/3.5)$.
Before the transverse conversion drop powers $q_r^l$ with $l\ge124$.
The coefficient of $T_i(2q_r-1)$ in $q_r^l$ is
$(2-\mathbf1_{i=0})\binom{2l}{l-i}/4^l$, by expanding
$\cos^{2l}(\phi/2)$ at $2q_r-1=\cos\phi$.
Charge absolute sums for every deletion, including entire rows if
their sum is below $10^{-13}$ and the $x$ tails of $M,N,Q_0$.
The tested total is less than $5\cdot10^{-9}$ per node.
\item Quantize the fewer than 66000 retained entries per node to units
$2^{-72}$, with certified errors below $2^{-71}$ per entry. Both this
error sum and the preceding charge are multiplied by 14 for interpolation
in $w$.
\item The 88 by 88 cosine transform is performed on integers with
matrix entries in units $2^{-100}$ within $2^{-99}$ of the exact ones.
The quantized node rows have absolute sums below $2^{28}$ in real
units. Thus the total error from this matrix is below $88^2\,2^{-71}$.
Round the result down to units $2^{-68}$, dropping whole $w$ modes of
absolute sum below $2^{-34}$. The exact integer sum of both losses is
below $2^{148}$ in units $2^{-172}$.
\end{itemize}
Including the analytic errors and quotient corrections the total is
below $2\cdot10^{-7}$ per field.

\paragraph{The middle cone.}
We work with a common tensor Bernstein basis in $q_r,x/3.5,w$,
of degrees $48,71$ and nine above the last retained $w$ index.
In \texttt{middle.py} each change-of-basis entry is in units $2^{-88}$
and certified within $2^{-87}$; the remaining computations are integral.
The error in each transformed basis \emph{function} is at most $2^{-87}$
by partition of unity. Since the original functions have modulus at most
one, the product error is below $4\cdot2^{-87}$. The retained coefficient
sum is checked below $2^{42}$, so the additional field error is below
$2^{-43}$, irrespective of intermediate Bernstein coefficient sizes.

On $x/3.5\in[-.5,0],[0,1]$ use the full $w,q_r$ intervals.
On $[-1,-.75],[-.75,-.5]$ split $w$ at $-.25,.25,.625$.
Writing $h_x$ for the right endpoint in $x$ and $t_-$ for the left
endpoint in $t$, one may restrict to
\begin{equation}\label{ab:projection}
 q_r\le T\le\sqrt{(1-Kt)(1-x^2t)}+\sqrt K\,xt
 \le 1-t_-\big(3+h_x^2/2-\sqrt6\,h_x\big).
\end{equation}
Indeed in a unit-column realization $p_i$ of $G$, the functional
$\sum y_i p_i\mapsto\sqrt{Kt}\sum y_i$ has norm at most one by
\eqref{eq:M}. Its representing vector has projections $\sqrt{Kt}$ on
$p_i$ and $T$ on the unit direction of $\sum W_i^\circ p_i$.
The inner product of these two unit directions is $x\sqrt t$.
Project perpendicular to $p_i$ and apply Cauchy--Schwarz, then AM--GM
and $x\le h_x<0$. Round the resulting upper endpoint for $2q_r-1$
upwards in units of $2^{-15}$.

A lower bound for $M(1+2p)$ on $x\ge0$ is $M$ by the tangent inequality.
On $x\le0$ we have $N>0$, hence $Q_0=5/(1-t)-6xN>0$ \emph{before}
any minorization. In fact
\[
 M(K\ell-h)=R\left(\frac{K-1}{1-t}-KxN\right)\ge RQ_0,
\]
so $f_0<1$, $f>0$ and $2\beta R>1.1\sqrt6>2.67$ give the lower bound
$-M+2.67Q_0$. Call the respective lower bounds $W_c$.
The negative-side linear combination is rounded down, and $10^{-6}$
covers all the errors above even for this combination.

For each common Bernstein index the tests on the coefficients of
$D_P,D_j,W_c,N$, denoted here by $d_p,e_j,W_b,N_b$, are
\begin{equation}\label{ab:cone}
 d_p,W_b>0,\qquad 7N_b^2<500d_pW_b,\qquad
 100e_j^2<18d_pW_b .
\end{equation}
Use lower bounds for $d_p,W_b$ and upper bounds for $|e_j|,|N_b|$,
each worsened by $10^{-6}$ rounded upwards. For $\lambda$ take the
constant term with the sum of absolute nonconstant terms as error;
if necessary use each half of $[-1,1]$ separately, summing signed
monomial ranges. These tests cover both halves including their endpoints.
For fixed arguments a field error can be inserted as the same constant
in every coefficient, by partition of unity. The inequalities then pass
to the functions: the cone $z^2\le c d W$, $d,W\ge0$ is convex by
Cauchy--Schwarz. Since $vz=R(x-r)N/M$, \eqref{ab:quotients} now gives
\begin{equation}\label{ab:target}
 P\ge0,\qquad (vz)^2\le500(1+2p)P,\qquad
 (j-j_0)^2\le.18(1+2p)P
\end{equation}
on the whole feasible middle interval, with equality in the vanishing
terms at the diagonal.

\paragraph{Support and the two tails.}
We give the estimates used in \texttt{tails.py}, adapting the tail
argument of \cite[\S17, positive and negative tails]{Aquila}.
Use 64 equal closed cells in $\lambda$ and 16 in $w$, with the polynomials
in powers of these variables and Bernstein degree $d_B=36$ in
$V\in[0,R_{\max}]$. Form derivative differences before interval evaluation.
Restrict the value coefficients to $[0,b_{\max}]$, with $b_{\max}$ taken
at the upper $K$ endpoint and $t=1/46$. Indeed $b$ increases in both
parameters. For $\alpha=b_{\max}/R_{\max}$ the restriction matrix in
row $l$, column $i\le l$ is
$\binom li\alpha^i(1-\alpha)^{l-i}$ by the binomial theorem.
Undo the scaling to $H,C,B$; write subscripts $-,+$ for the resulting
lower and upper bounds. The tests give $H_->0$, $C_-\le0\le C_+$ and
positive derivatives $H',C'$ (in $S$) by the consecutive differences
on the original interval. Denote the upper derivative bound for $C$ by
$C'_+$. At index $l$ the restricted $B$ coefficient exceeds
$.44+5(b_{\max}l/(b d_B)-.938)$, proving
\[
 B(S)>.44+5(S-.938)\ge .44+5(S-\ell_0)\qquad(0\le S\le1).
\]

Put $u_*=3.5$. For $x\ge u_*$, $z\le1$ since $Z\le1$;
$\ell\le\ell(0)=h(0)\le R$ by the signs and convexity lemma of
\cite{Aquila} and the second moment on the half-sphere. Hence
$h=\ell+Rxz\le R(1+x)$. Dropping $y^2$ in $M$ yields
$M\le1/((1-2t)x)$, so
\[
 f/x\ge f_+=L(1-2t)\exp((1-t)u_*^2/2).
\]
Write $C_a=\max(-C_-,C_+)$, $B_a=\max(-B_-,B_+)$.
Since $0\le v\le Rx$, $S\le1$ and $YH(S)\ge0$, the defining formulas give
\begin{align*}
 P/x&\ge P_+=f_+-(1.01+H_+)/u_*-(C_a+.00001)R,\\
 (1+2p)/x&\ge W_+=2f_+-1.01/u_*-1.5R(1+1/u_*),\\
 |j-j_0|/x&\le J_+=C_a R(1/u_*+\theta)+(B_a+.005)/u_* .
\end{align*}
Here we used $f_0<1$, $\beta<.75$ and the diagonal bounds.
The interval tests give $P_+,W_+>0$, $K<500P_+W_+$ and
$J_+^2<.145P_+W_+$, which suffice for \eqref{ab:target}.

For $x\le-u_*$ set $u=Rx$ and $X=Y+uZ$, with conditional expectation
denoted by $E_x$. The symmetric density proportional to
$(1-X^2/(nK))^{(n-3)/2}$ on $|X|\le\sqrt{nK}$ has second moment $K$;
we retain $X\ge u$. Thus $E_xX^2\le K$ and the retained mass is at
least $3/4$. Integrating the density times $X$ and using
$M(0)\ge\sqrt{\pi/2}$ (compare its integrand to $e^{-y^2/2}$) gives
\[
 0<h/R\le\frac{e^{-2(1-t)}}{(1-t)\,2M(0)\,(3/4)}<.09 .
\]
Since $Z=\sqrt{1-X^2/(nK)}/\sqrt{1-tx^2}$,
$z\ge(1-t)/\sqrt{1-tx^2}\ge1$. Set
\[
 y_0=|u|z,\quad \lambda'=1/y_0,\quad \mu'=T/|u|,
 \qquad 0\le\lambda',\mu'\le 1/(Ru_*),\qquad E_Z A=E_x(ZA)/z.
\]
Now $|vz|/y_0=1+A_0\mu'$ and $K\ell-h=Ky_0+(K-1)h$, so
\[
 (1+2p)/y_0\ge W_-=1.1K-1/(Ru_*)>0.
\]

Pair $X$ with $-X$ where both occur. The two arguments
$S=(T+t|u|)Z+tX$ differ by $2tX$ for $X>0$, and the unpaired positive
part accounts for the whole mean $h$. Monotonicity and the derivative
bound therefore give
\[
 E_x XH(S)\ge0,\qquad .09 R C_-\le E_x XC(S)\le .09 R C_++tK C'_+ .
\]
Write $\widetilde C=C+g(T)$ and
$D_-(s)=\min(0,s(A_0\widetilde C(s)-H(s)))$.
Since $0\le TZ\le S$,
\[
 E_x[TZ(A_0\widetilde C(S)-H(S))]\ge E_x D_-(S)
 \ge E_ZD_-(S)-t d_-,
 \qquad d_-=H_+-A_0 C_-+1 .
\]
Indeed $-d_-\le D_-\le0$ on $[0,1]$ and
$E_x(1-Z/z)_+\le E_x(X^2/(nK))\le t$ by the square-root formula.
Insert $Y=X+|u|Z$ and $v=-|u|-A_0T$ in $P,j$. The preceding bounds
give $P/y_0\ge E_Z P_-(S)$ and
$-E_Z J_2(S)\le(j-j_0)/y_0\le E_Z J_1(S)$, where
\begin{align*}
 P_-(s)&=C(s)-10^{-9}+(1-t)H(s)
           +\lambda'(D_-(s)-td_--1.01),\\
 J_1(s)&=\gamma C(s)+\lambda'(.09R C_++tK C'_+-B_-+.005),\\
 J_2(s)&=-\gamma C(s)+\lambda'(B_+-.09R C_-+.005),\qquad
 \gamma=1-\theta(1+A_0\mu').
\end{align*}
In particular the allowance $10^{-9}$ exceeds $|g|$.

For clarity, let $H_i,C_i$ be the restricted coefficients, and
$v_l=l/(d_B+1)$. Elevate $H,C$ by one degree, using e.g.\
$(1-v_l)C_l+v_l C_{l-1}$ (omit zero factors). In $P_-$ replace $D_-$
by the polynomial with coefficients
\[
 \min\left(0,\frac{b_{\max}}b v_l
       \big[A_0(C_{l-1}-10^{-9})-H_{l-1}\big]\right),
\]
taking zero at $l=0$. Before clipping, these are the product coefficients
for $s(A_0(C(s)-10^{-9})-H(s))$. Clipping gives a lower bound by
concavity of $\min(0,\cdot)$ and positivity of the basis.

For every elevated index and all four corners of the
$(\lambda',\mu')$ rectangle the coefficient tests are
\[
 P_->0,\qquad (1+A_0\mu')^2<500P_-W_-,\qquad
 J_i^2<.18P_-W_-\quad(i=1,2).
\]
These expressions use bounds on a whole parameter cell. The quantities
inside the cones are affine in the two rectangle variables. Convexity
thus passes the tests first to all rectangle points, then through the
Bernstein average and the probability average $E_Z$. The two one-sided
bounds imply \eqref{ab:target} also on this tail.

\paragraph{Replay.}
From \texttt{certificates/}, with assertions enabled, run
\begingroup\small
\begin{verbatim}
uv run --no-project -p 3.13 --with python-flint==0.9.0 python -B uniform62/verify.py
\end{verbatim}
\endgroup
The checks use Arb at 320 bits and the exact integer operations described
above; printed floating-point diagnostics do not enter any test.
The centre, support, diagonal and cone tests give the hypotheses of
Section~\ref{ac:main} on this strip, proving the asserted comparison
including strictness off $G_*$.

\subsection{The strips starting at 7, 9 and 18}\label{as:main}

We use the construction of Section~\ref{ab:main}, recording the changes
needed when the interval in $K$ is wider. In particular, the upper
bound on $r=bT$ will depend on the position in the strip. Throughout
this subsection the strips are indexed by their lower endpoints $K_-$;
$K_+$ is the upper endpoint. The following are the argument rows for
\texttt{uniform63/}, in the order
\[
 K_-,K_+,n_{\min},n_{\max},D,m_w,m_\lambda,u,N_w,N_v,
 A_1,A_2,A_3,\rho_w,\rho_v.
\]
\begin{verbatim}
 7  9  46 399 34 30 29 3.75 82 151 16 31 71  5.4 2.75
 9 12  67 399 38 31 32 4.1  82 154 19 35 78  7   3.1
18 24 181 321 52 24 36 5.55 64 166 23 42 97 18   3.5
\end{verbatim}
From that directory append each row to \texttt{python -B verify.py}.
For the first two rows repeat the same arguments with
\texttt{python -B finish.py}; for the third repeat them twice with
\texttt{python -B closewide.py}, appending respectively
\texttt{endpoints} and \texttt{interior} after the row. Only use the
\texttt{band} file just generated from the same row. The checks use
432 bits in the first two strips and 540 in the third (collocation
proposals at 640 and 960 bits). The numbers of retained $w$ modes are
$27,25,17$ respectively.

\paragraph{Rescaling and analytic errors.}
Map $[K_-,K_+]$ and $[1/n_{\max},1/n_{\min}]$ increasingly to
$[-1,1]$ with coordinates $\lambda,w$. Write
\[
 R_{\max}=b(K_+,1/n_{\min})+.005,\qquad q=r/R_{\max},
 \qquad x=X_c+X_w v,\quad -1\le v\le1,
\]
where $X_c,X_w$ are the midpoint and half-length of $[-2.95,u]$.
Here $q$ is a local polynomial coordinate, and \texttt{R} in the
program is $R_{\max}$, not $R=\sqrt K$. Use degree $D$ in $V=bS$
and $m_w,m_\lambda$ Chebyshev modes in the parameters for the
calibrations. The final dyadic midpoints define the inputs. Retain
the same raw numerators $U_1=M(R_1-1), V_1=Mj$, moments $M,N=M_1$
and multiplication by the external $x$ after moment interpolation;
the fifth field now is
\begin{equation}\label{as:weight}
 Q_0=(K_--1)/(1-t)-K_-xN.
\end{equation}

For the degree-640 Taylor evaluation of $M,N$ the two parity bounds
at degrees 640 and 641, obtained by starting at $2,2u$ and multiplying
by $u^2(1+l/n_{\min})/(l+2)$ at step $l\mapsto l+2$, are each
below $10^{-128}$ in the first two strips and $2\cdot10^{-154}$ in
the third. Subsequent ratios are below $.34$ and $.23$ respectively;
the node balls of radius $10^{-100}$ suffice. Use the same 45-term
Stirling surrogate as before. In the third strip the two gamma
arguments are at least 90, so the log remainders are at most
$4\cdot90!/((2\pi)^{92}90^{91})<4\cdot10^{-113}$; the initial-value
errors are below $10^{-105}$ there and $10^{-55}$ elsewhere.

Use $N_w,N_v$ nodes and the indicated ellipse radii. In the
majorant recurrence of Section~\ref{ab:main} use
$|a|\le(K_+-1)\tau/(1-\tau)$ for $|t|\le\tau$,
$|r|\le R_{\max}+.01$, and $|x|\le u+.01$ except on the $v$ ellipse,
where the bound is $X_c+X_w(\rho_v+\rho_v^{-1})/2$. This last bound
also accommodates independent disks of radius $.01$ for the external
$x$ about its real values. In all three modes $\tau<.04$, the bound
on $\tau|x|^2$ is less than one, and $1+j\Re t>0$ for $0\le j\le D$;
$\Re t$ itself need not be positive. The majorant $12G_{\rm maj}$ for the two
moments suffices since $2(1+\tau)+|x|<12$; the multiplier 200 on
this majorant covers $M,N,Q_0$ and the raw constant $M$. The factor
2 on the scale term already covers $|G_0|/G_{\rm maj}$.

The derivative costs through total order two are the Cauchy factor
20000 for the $w$ interpolation and initial-value replacement, and
$100N_v^4\rho_v^{-N_v}$ times the majorant for the $v$ interpolation:
$X_w>1$ and $\sum_{j\ge N_v}(j/N_v)^4\rho_v^{N_v-j}<2$ since
$N_v\ge151$, $\rho_v\ge2.75$. The $w$ operator norm is below 13.
Thus the three \texttt{approx\_bound} tests below $10^{-20}$ cost
less than $3\cdot10^{-18}$ together, even allowing
$4(1+13+1+13)$ for diagonal derivatives, interpolation and replacement
both at the nodes and throughout. This bound also applies to the
continuous divided differences.

\paragraph{Division in two Chebyshev bases.}
At each $w$ node, for each $\lambda$ power, convert the $q$ powers to
$T_i(2q-1)$ \emph{before} division. In descending division by $x-r$
the recursion in the $v$ basis is
$b_{j-1}=2(a_j+(r-X_c)b_j)/X_w-b_{j+1}$, halving $b_0$ at the end;
the remainder is $a_0+(r-X_c)b_0-X_w b_1/2$. On encoding a transverse
coefficient list as an ordinary polynomial $B_*(z)$ in a dummy
variable, multiplication by $r-X_c$ acts by
\[
 (R_{\max}/2-X_c)B_*(z)+\tfrac14 R_{\max}
 \left(zB_*(z)+\frac{B_*(z)-B_*(0)}z+zB_*(0)\right).
\]
Indeed $2T_1 T_i=T_{i+1}+T_{|i-1|}$. This avoids forming high
transverse powers during division. Differentiate transverse lists by
$c_{k-1}=c_{k+1}+4k b_k/R_{\max}$, starting with zeros above the
degree and again halving $c_0$. The sums of absolute coefficients over
both indices give the following node bounds on $U_1$, $\partial_x U_1$
and $V_1$ at $x=r$, each followed by its total $r$ derivatives:
\begin{equation}\label{as:diagonal}
 (5\cdot10^{-19},8\cdot10^{-17},2\cdot10^{-14}),\quad
 (8\cdot10^{-18},3\cdot10^{-15}),\quad (2\cdot10^{-18},10^{-15}).
\end{equation}
Multiply by 13 and add $3\cdot10^{-18}$. On the diagonal $r\le3.24$
in the first two strips, $r\le4.73$ in the third. Integrating up to
$.3$ with $\log(1+z)\le z$ gives $M,N>.1$; derivative moduli of
orders one and two are at most $1,2$. Applying the product identities
\[
 M(F-1)=U_1,\qquad NRg=\partial_xU_1-(F-1)M',\qquad Mj_0=V_1
\]
gives $|F-1|<10^{-16}$, $|Rg|<2.2\cdot10^{-15}$ and
$|j_0|<3\cdot10^{-16}$. Differentiating, with a factor $b$ per
$T$ derivative, gives $|F'|<6\cdot10^{-14}$, $|F''|<7\cdot10^{-11}$
and $|g'|,|j_0'|<10^{-11}$. The corrections from the polynomial
quotients to
\[
 d_c=MP/(x-r)^2,\qquad e_c=M(j-j_0)/(x-r)
\]
cost less than $10^{-8}$ by the same divided-difference estimates:
use the derivative bounds above on $x\ge0$ and $10^6$ through order
two on the negative part.

Retain $A_1,A_2,A_3$ entries in the $\lambda$ power, transverse
Chebyshev and $v$ Chebyshev indices. Every omitted coefficient,
including the $v$ tails of $M,N,Q_0$, is charged absolutely, below
$5\cdot10^{-9}$ per node. There are fewer than 200000 retained entries
per node, each rounded within $2^{-71}$. Multiply both losses by 13.
The $w$ transform costs at most $82^2\cdot2^{28-99}$ by the row norm
and matrix-entry checks, and the exact integer charge for rounding to
$2^{-68}$ and dropping whole modes is below $2^{-24}$. Thus each
field has error below $1.4\cdot10^{-7}$ including the corrections.

\paragraph{Feasible domains and the weight.}
The following two observations apply also to the remaining strips.
By \eqref{eq:M} the linear functional taking every vertex to
$\sqrt{Kt}$ has norm at most one. Its value on the normalised
deleted direction is $T$, and that direction has inner product
$x\sqrt t$ with the deleted vertex. Resolving perpendicular to this
vertex and applying the arithmetic--geometric mean inequality gives
\begin{equation}\label{as:projection}
 T\le\sqrt{(1-Kt)(1-x^2t)}+\sqrt K\,xt
 \le 1-\tfrac12 t(\sqrt K-x)^2.
\end{equation}
Next, take $W=M$ or $W=\alpha Q_0-M$ as specified below. The first
is a minorant of $M(1+2p)$ by the tangent inequality. In the second
case the coefficient test proves $W>0$ independently. Thus $Q_0>0$,
even on any positive $x$ cell using this test, and
$xN<1/(1-t)$. The expression $(K-1)/(1-t)-KxN$ is therefore
increasing in $K$ at fixed $t,x$. As $f\ge0$, $f_0<1$ and
$\alpha\le1.1\sqrt{K_-}\le2\beta R$, we have
\[
 M(1+2p)\ge -M+2\beta R\big((K-1)/(1-t)-KxN\big)
 \ge \alpha Q_0-M .
\]
In particular the test need not discard this stronger weight at $x=0$.

The common Bernstein tests in these three strips are
\begin{equation}\label{as:cones}
 d_c,W>0,\qquad K_+ N^2<2000 d_c W,\qquad 100e_c^2<15d_cW .
\end{equation}
Use lower coefficients for $d_c,W$, upper absolute bounds for $N,e_c$
and floor the linear combination for $W$ before applying allowances.
A uniform error may be added as a constant in the common basis at
each argument. Thus convexity of the two rotated quadratic cones
gives the tests for the true fields, and multiplication by
$(x-r)^2/M^2$ yields the desired inequalities including the diagonal.

\paragraph{Fixed and moving transverse intervals.}
For $K_-=7,9$ use $\alpha=2.90,3.30$ respectively on $x\le0$, and
$W=M$ on $x\ge0$. The $x$ breakpoints are
\[
 -2.95,\ -2.225,\ -1.5,\ 0,\ 2,\ u .
\]
Use all $w$ except on the first two intervals, where the cuts are
$-.25,.25,.625$. On a parameter cell with bounds $K_l,K_h,t_l,t_h$
take the upper endpoint of $q$ to be $b(K_h,t_h)/R_{\max}$,
multiplied on a negative cell of right endpoint $h$ by
$1-t_l(\sqrt{K_l}-h)^2/2$ by \eqref{as:projection}. Round the
resulting upper endpoint of $2q-1$ upwards to units $2^{-15}$.
Use degrees $53,A_3-1$ in $q,v$ and nine above the last retained
$w$ degree. Each $\lambda$ polynomial is bounded first by its
constant and the absolute nonconstant sum. On either side of zero
one can instead sum exact monomial ranges, bisecting dyadic
intervals down to width $1/64$. If necessary subdivide the
$\lambda$ cell itself down to width $1/8$, recomputing the transverse
interval and basis. Acceptance requires a full cover.

For $K_-=18$ use all $w,\lambda$ and the cells
$[-2.95,0],[0,3.5],[3.5,5.55]$. Use $\alpha=4.50$ on both of
the first two and $W=M$ on the last. Let $e(\lambda)$ be the
tangent at $K=23$ to $b(K,t_h)/R_{\max}$, multiplied for
$h<\sqrt{18}$ by $1-t_l(\sqrt{18}-h)^2/2$. By concavity of
$(K-1)/\sqrt K$ and \eqref{as:projection},
\[
 q=y e(\lambda),\qquad 0\le y\le1
\]
covers every feasible argument. This keeps the large transverse
values at the upper end of the strip from entering the test at the
lower end. The affine bound can exceed one; approximation errors
are needed only at actual $q\le1$.

Here \texttt{coupled.py} uses degrees 96 in $v$ and nine above the
last degree in $w$. Expand $T_i(2q-1)$ in exact integer powers.
For $j\le41$ enclose the coefficients of $e(\lambda)^j$ by dyadics
$p_l$ within $2^{-231}$. For $J=A_1+A_2-2=63$, the Bernstein
coefficient of index $m$ for $\lambda^a\sum_l p_l\lambda^l$ is
\[
 \frac{[z^m](z-1)^a(1+z)^{J-j-a}
       \sum_{l=0}^j p_l(z-1)^l(1+z)^{j-l}}{\binom Jm}.
\]
This is the substitution $\lambda=(z-1)/(z+1)$. The coefficients
for $y^j$ are $\binom ij/\binom{50}j$ at degree 50. Common multiples
clear both denominators; the contractions after quantisation are
exact. Since the roots of $T_i(2q-1)$ are positive its power
coefficient norm is $|T_i(-3)|\le6^i$. Thus the substitution costs
at most $2^{42}6^{41}\cdot42\cdot2^{-231}<10^{-20}$ by the tested
retained norm. In all three strips the other basis entries have
errors below $2^{-87}$, costing at most $2^{42}\cdot4\cdot2^{-87}$
by partition of unity at actual arguments (charge these changes
before the substitution). Even for the substitution error the
changed $v,w$ factors have product below 2. The allowance $10^{-6}$
in \eqref{as:cones} thus covers also the factor $1+\alpha\le5.50$
on the field errors.

\paragraph{Centre constraints.}
For use in all five strips write $h=1-t$, $m=M(x)$, $z=N(x)$,
$q_1=1-hxm$, $b_1=1-hz(x+m)$ and $d_1=q_1-Kb_1$. Denote by
$1-\delta/K$ the required lower bound for $\ell_0$, by $c$ the
upper bound for $n(1-f_0)$, by $\beta_+$ the upper bound for
$\beta$, and by $\gamma$ a lower bound for $f_0$. The twelve
fields, in test order, are
\begin{equation}\label{as:fields}
\begin{aligned}
 &Khxz-(K-1),\quad m-L_0G_0,\quad L_0G_0-(1-ct)m,\\
 &K-(K-\delta)^2(hm)^2,\quad K(hm)^2-1,\quad
 q_1,\quad -b_1,\quad Kb_1+1.1q_1,\quad d_1,\\
 &(\gamma hm)^2-K(.55d_1)^2,\quad K(\beta_+d_1)^2-(hm)^2,\quad
 -\gamma Kb_1-2q_1d_1 .
\end{aligned}
\end{equation}
Use $(\delta,c)=(.42,.309)$ in the first two strips,
$(.45-.28tK,.389)$ in the third, with $\gamma=.99,\ \beta_+=.85$.
At the zero $x_0$ of the first field, positivity of the others
suffices: the next two give $1>f_0>1-ct>\gamma$, and the formulae
of Section~\ref{ab:main} give
\[
 \ell_0=(Rh m)^{-1},\quad \ell'_0=b_1/q_1,\quad
 \beta=f_0hm/(R d_1),\quad Q=-f_0 K b_1/(q_1 d_1).
\]

The degree-$(16,16)$ proposal $\widehat x$ lies in $(1.8,3.4)$
or, for $K_-=18$, $(1.8,4.8)$. Here and below paired bounds in this
paragraph refer to those two cases. On the product of radius-2
ellipses the coefficient tests give $|\widehat x|<4,5.4$ and
$|L_0|<1$; in the second case $|L_0|<.0002$ on the real box.
The surrogate majorants at $\widehat x$ give the following upper
bounds:
\[
\begin{array}{c|rrrrrrr}
 K_-&|t|& |K|& |m|,|z|&|G_0|& |q_1|& |b_1|& |d_1|\\\hline
 7,9&.025&13&166000&29000&690000&2.83\,10^{10}&3.7\,10^{11}\\
 18&.006&26&6.8\,10^7&10^7&3.8\,10^8&4.7\,10^{15}&1.23\,10^{17}
\end{array}
\]
Thus the first field is bounded by $10^7,10^{11}$ and all fields
by $2\cdot10^{24},5\cdot10^{35}$. With $l=112,160$ Chebyshev
nodes per axis, multiply by $4\cdot2^{1-l}(1+\sqrt{2l})$:
the first error is below $10^{-16}$ and the others below
$6\cdot10^{-8},10^{-10}$. The degree-360 real Taylor errors
are below $10^{-77},10^{-86}$ by the parity bound. Together with
the initial errors these cost less than $10^{-30}$ even allowing
$10^{10}$ for amplification in \eqref{as:fields} and $2l$ for
interpolation. The first coefficient norm plus $10^{-16}$ is
tested below $10^{-14}$. For each other field retain orders
$0,\ldots,13$ in each variable; every degree-$(14,14)$ Bernstein
coefficient minus the omitted norm and $10^{-13}$ exceeds $10^{-5}$.

For $1.79\le x\le a_*$, $a_*=3.41,4.81$, the substitution
$s=xy$ in $xN$ and integration over $1/2\le s\le1$ give
\[
 (xN)'\ge .125\,a_*^{-3}
 \exp\big(-1.066(1+.5/1.79^2)\big)>.0009,\ .0003
\]
respectively. Indeed the differentiated integrand is
$(1+t)s^2 x^{-3}(1+t(2s+s^2/x^2))^{-(n+3)/2}$.
The first field has the additional factor $Kh$ in its derivative,
so $|x_0-\widehat x|<5\cdot10^{-12}$. On these enlarged intervals
$m,z\le1/((1-2t)x)<.6$ by dropping $y^2$, and $|m'|,|z'|\le1$.
Hence $|q_1|,|b_1|\le1$, $|d_1|\le25$, $|d_1'|\le170$ and
$|L_0G_0'|\le4000$ by the real bounds on $L_0$ and
$G_0'/G_0=h x/(1-tx^2)$. Differentiation of \eqref{as:fields}
now costs at most $250000$ per unit displacement for each remaining
field. The eleven signs thus persist at $x_0$.

\paragraph{Support and endpoint tests.}
Use $96,96,192$ equal $\lambda$ cells respectively and 24 equal $w$
cells. Convert $H/b,RC,B$ to Bernstein degree $d_B=2D+12$ in $V$ on
$[0,R_{\max}]$. Form first differences for derivatives before interval
evaluation, and restrict the values to $[0,b_{\max}]$, with $b_{\max}$
taken at the cell's upper $K$ and the strip's largest $t$. The restriction
matrix has entries $\binom ij a^j(1-a)^{i-j}$ for $j\le i$,
$a=b_{\max}/R_{\max}$. With
$s_*=.7K_{\rm mid}/(1-t_{\rm mid}K_{\rm mid})^2$ the tests give
\[
 0<s_*<1.7K,\qquad B(S)-s_*(S-1+\delta/K)>b_*,
 \qquad b_* = .46,\ .46,\ .455
\]
in strip order, using a further Bernstein split at $.94 b_{\max}$
if necessary. Since $\ell_0>1-\delta/K$, this proves the required
support. The tests also give $H,H'>0$; unlike the monotone case,
the derivative of $C$ may have either sign.

Here are the endpoint inequalities in a form also used for the
two strips below. Write $H_+,C_\pm,B_\pm$ for the coefficient
bounds on values, adjoining zero to the $C$ bounds and to the
bounds $C'_\pm$ on derivatives with respect to $S$. Write
$C_a=\max(C_+,-C_-)$ and $B_a=\max(B_+,-B_-)$. On $x\ge u$ put
$F_+=L_0(1-2t)G_0(u)$, evaluating $G_0(u)$ at the lower $t$
endpoint for a lower bound: the nonconstant coefficients of
$\log G_0(u)$ in $t$ are positive since $u^2>2$.
Then $f/x\ge F_+$ by dropping $y^2$ in $M$. By decreasing mean
excess $\ell\le R$, and $z=M_1/M\le1$, $0\le v=R(x-r)\le Rx$
(here $v$ denotes the exit variable). Hence $h_{\rm ang}=\mathbb E_x X
=\ell+Rxz\le R(1+x)$ for $X=(GW)_i$. Substitution in
\cite[(C1), (C4) and \S17]{Aquila} gives
\begin{align*}
 P/x&\ge P_+=F_+-(1.01+H_+)/u-(C_a+.00001)R,\\
 (1+2p)/x&\ge W_+=2F_+-1.01/u-2\beta_+R(1+1/u),\\
 |j-j_0|/x&\le J_+=C_a R(1/u+\theta)+(B_a+.005)/u .
\end{align*}
The checks give $P_+,W_+>0$, $K<2000P_+W_+$,
$J_+^2<.15P_+W_+$.

For $x\le-u_-$, $u_-=2.95$, use the negative-tail argument of
\cite[\S17, following (C15)]{Aquila}. Recall that the symmetric
law of $X$ is cut at $Rx$, removing only $X^2\ge4K$; hence
$\mathbb E_x X^2\le K$ and the retained fraction is at least $3/4$.
Consequently $z\ge(1-t)/\sqrt{1-tx^2}\ge1$, and
\[
 0<h_{\rm ang}/R\le
 \frac{\exp(-2(1-t))}{(1-t)\,2M(0)\cdot .75}<.09 .
\]
Pairing opposite $X$ gives a difference $2tX$ in $S$; the unpaired
positive part contributes the entire mean. Thus $\mathbb E_x XH(S)
\ge0$ and $\mathbb E_x XC(S)$ lies in
\[
 [ .09R C_-+tK C'_-,\ .09R C_++tK C'_+ ] .
\]
Independently $\mathbb E_x|X|\le R$ gives
$\mathbb E_x X_+\le.545R$ and $\mathbb E_x(-X)_+\le.5R$.
Intersect the preceding interval with
$R[.545 C_--.5 C_+,\ .545 C_+-.5 C_-]$, denoting the resulting
bounds by $L_X,U_X$.

Set $y_0=|Rx|z$, $\lambda'=1/y_0$, $\mu'=T/|Rx|$ and use
$\mathbb E_Z$ for weighting by $Z/z$. Both parameters belong to
$[0,1/(Ru_-)]$. Then $(1+2p)/y_0\ge W'=1.1K-1/(Ru_-)$, since
$K\ell-h_{\rm ang}=Ky_0+(K-1)h_{\rm ang}$. Put
\[
 D_-(S)=\min\{0,S(A_0(C(S)+g(T))-H(S))\}.
\]
Form a polynomial lower bound $\underline D$ by replacing $g$ by
$-10^{-9}$, multiplying by $S$ in degree $d_B+1$ and clipping each
coefficient above at zero. This works by concavity of $\min(0,\cdot)$.
The largest absolute clipped coefficient $d_-$ bounds $|D_-|$.
Since $TZ\le S$ and $\mathbb E_x(1-Z/z)_+\le
\mathbb E_x X^2/(nK)\le t$, we have
\[
 \mathbb E_x[TZ(A_0(C+g)-H)]\ge\mathbb E_Z\underline D-td_- .
\]
Indeed $Z/z$ is $\sqrt{1-X^2/(nK)}$ divided by its conditional mean.
Inserting $Y=X+|Rx|Z$ now gives $P/y_0\ge\mathbb E_Z P'$ and
$\pm(j-j_0)/y_0\le\mathbb E_Z J'_\pm$, where
\begin{align*}
 P'&=C-10^{-9}+(1-t)H+\lambda'(\underline D-td_--1.01),\\
 J'_+&=(1-\theta(1+A_0\mu'))C+\lambda'(U_X-B_-+.005),\\
 J'_-&=-(1-\theta(1+A_0\mu'))C+\lambda'(B_+-L_X+.005).
\end{align*}
The shifts cover $g,F-1,j_0$. At every common degree-$(d_B+1)$
index and every corner in $\lambda',\mu'$ the tests are
\[
 P',W'>0,\qquad (1+A_0\mu')^2<2000P'W',\qquad
 (J'_\pm)^2<.15P'W'.
\]
These bounds extend to the rectangle, polynomial arguments and
expectations by convexity; $|v|z/y_0=1+A_0\mu'$. This proves
both endpoint comparisons without any monotonicity assumption on $C$.

\subsection{The strips starting at 12 and 24}\label{as:bridges}

In this subsection paired data, separated by a semicolon, refer to
$[12,18]\times[101,399]$ and $[24,30]\times[251,321]$ in $(K,n)$,
respectively. The commands from the certificate directory are
\begin{verbatim}
python -B fields.py bridge63
python -B fields.py last63
\end{verbatim}
They read \texttt{bridge63/coeff2.json} and
\texttt{last63/coeff.json} at $640;780$ bits. These dyadic inputs
specify $L_0$ and the coefficients of $H/b,RC,B$ in $V$. The driver
checks exact transfer and regenerates the interior table. Use
$K=15+3\lambda;27+3\lambda$ with the previous scaling of $t$, and
$[-3.5,u]$ for $x$. In the notation of Section~\ref{as:main} the
data are
\[
\begin{array}{c|rr|rrr|rrrr|rrr}
 K_-& R_{\max}&u&D&m_w&m_\lambda&N_w&N_v&\rho_w&\rho_v&A_1&A_2&A_3\\\hline
 12&4.09&4.95&44&24&38&89&214&7&2.55&27&44&107\\
 24&5.34&6.18&56&20&38&64&224&16&2.7&30&55&126
\end{array}
\]
In particular $0\le r\le b<R_{\max}$. Use \eqref{as:weight}
with the indicated $K_-$.

\paragraph{Analytic and diagonal errors.}
Use degree $600;720$ at the moment nodes. The parity comparison at
that degree and the next gives bounds $3\cdot10^{-124};3\cdot10^{-176}$
per term, with subsequent ratios below $.29$, sufficient for balls
of radius $10^{-123};10^{-173}$. At $|x|\le R_{\max}$ the same
comparison at degree 400 gives error below $10^{-94}$.
Stop the Stirling surrogate at $j=75;79$. The two respective
bounds per log gamma are
\[
 \frac{4\cdot150!}{(2\pi)^{152}50^{151}}<4\cdot10^{-115},
 \qquad
 \frac{4\cdot158!}{(2\pi)^{160}125^{159}}<6\cdot10^{-181},
\]
allowing initial errors $10^{-104};10^{-172}$. On $|t|\le.020$
the nonconstant elementary part is bounded by $.04$ from the log
series; the Bernoulli contribution is bounded by
\[
 \sum_{j=1}^{79}\frac{8(2j-2)!}{(2\pi)^{2j}}
          (.040/.98)^{2j-1}<.009 .
\]
Thus both surrogate initial moduli are below 2.

Both $w$ ellipses have $|t|\le.020$ and $\Re t>-.015$.
Use $|r|\le R_{\max}+.01$, $|x|\le u+.01$ except on the
$v$ ellipse, where the program uses $u(\rho_v+\rho_v^{-1})/2$;
$2(1+\tau)+|x|<12$ throughout. The multipliers $100;220$ on $12G_{\rm maj}$
cover $M,N,Q_0$ and the constant moment in $U_1$. In particular
for the last strip the external $x$ in $Q_0$ has the sharper
bound $X_c+X_w(\rho_v+\rho_v^{-1})/2<8.771$, so
$24\cdot8.771+23/(.98\cdot12)+3<216$. Double each of the three
tested errors below $10^{-23}$ to cover $|G_0|/G_{\rm maj}$. With the same
Cauchy and Markov factors as before ($N_v\ge214$, $\rho_v\ge2.55$)
and $w$ norm below 14, the combined error through order two is
below $3\cdot10^{-21}$.

Use the same two-basis division. In the order of \eqref{as:diagonal}
the node bounds now are
\[
 (10^{-18},10^{-16},1.6\cdot10^{-14}),\qquad
 (3\cdot10^{-18},3\cdot10^{-15}),\qquad (2\cdot10^{-18},10^{-15}).
\]
Multiply by 14 and add $3\cdot10^{-21}$. Integrating
$\exp(-1.01(5.34+.25)y)$ up to $.5$ gives $M,N>.12$ on the
diagonal. With derivative bounds $1,2$ the product identities give
$|F-1|<1.2\cdot10^{-16}$, $|Rg|<1.4\cdot10^{-15}$,
$|j_0|<2.4\cdot10^{-16}$ and the required $T$ derivatives below
$10^{-10}$ even with a factor 5.34 per derivative. Quotient
corrections again cost less than $10^{-8}$. The discarded norm is
below $2\cdot10^{-8}$ per node; fewer than 420000 entries each cost
less than $2^{-71}$. Thus the field error is below
\[
 14(2\cdot10^{-8}+420000\cdot2^{-71})+
 89^2\cdot2^{41-99}+2^{-24}+10^{-8}+3\cdot10^{-21}
 <3.6\cdot10^{-7},
\]
using the node norm bound $2^{41}$ and the same final integer test.

\paragraph{Coupled bases.}
The respective $x$ breakpoints are
\[
\begin{array}{rrrrrrrr}
 -3.5&-2.4&0&2.5&3.8&4.6&4.95&\\
 -3.5&-2.4&0&2.5&4.40&5.1&5.85&6.18 .
\end{array}
\]
For the first strip divide $w$ into four equal intervals on the
first two cells and two on the third; elsewhere use all $w$.
Take the tangent to $(K-1)/\sqrt K$ at $15;29$, divided by
$R_{\max}(1-t_h)$, and on the two negative cells multiply it by
$1-t_l(\sqrt{K_-}-h)^2/2$ with $h$ the cell's right endpoint.
For this affine function $e(\lambda)$, concavity, \eqref{as:projection}
and the two endpoint tests give $0\le q\le e(\lambda)<1$.

Again set $q=y e(\lambda)$. The Bernstein degrees in $w,v,\lambda,y$
are nine above the last retained $w$ degree, $A_3-1$, $A_1+A_2-2$
and $85;97$ respectively. The $w,v$ entries are within $2^{-99}$.
After expansion of $T_i(2q-1)$ in integer powers, convert
$\lambda^a e(\lambda)^j$ and $y^j$ with entry errors below
$2^{-245}$, then contract exactly. Each substituted monomial factor
has modulus at most one. By partition of unity and the
$6^i$ coefficient bound, the uniform error is at most
\[
 2^{48}(4\cdot2^{-99}+4\cdot6^{54}\cdot2^{-245})<10^{-13},
\]
where $2^{48}$ bounds the retained norm. This estimates the functions,
not the intermediate Bernstein coefficients.

Use $W=\alpha Q_0-M$ with $\alpha=3.8;5.3$ through $x=0;4.40$
respectively and $W=M$ on the remaining cells. The positivity
argument following \eqref{as:projection} applies also on the positive
part through $4.40$. The allowances $2\cdot10^{-6};4\cdot10^{-6}$
cover even $(1+\alpha)$ times the field error. With the same
downward rounding in $W$, the coefficient tests are \eqref{as:cones}
with 2500 replacing 2000. This proves the interior comparisons.

\paragraph{Centre, support and tails.}
In \eqref{as:fields} use $\gamma=.995$ and
\[
 (\delta,c,\beta_+)=(.44-.32tK,.395,.85);
 \qquad (.46-.24tK,.405,.90).
\]
The degree-$(19,19)$ proposal has tested real range
$(2.9,4.09);(4.4,5.34)$. On the product of radius-2 ellipses,
$|\widehat x|<5;6$, $|L_0|<1$, $|t|<.011;.0042$ and
$|K|\le19;31$. With $\tau$ and $u'$ the indicated bounds on $|t|$
and $|\widehat x|$, the moment majorant
\[
 (2(1+\tau)+u')(1-\tau(u')^2)^{-1/(2\tau)}
\]
gives $|m|,|z|<1.57\cdot10^7;2.40\cdot10^9$, hence
$|d_1|<4.8\cdot10^{15};1.81\cdot10^{20}$. This bounds the first
field by $10^{12}$ and all twelve by $10^{33};2.1\cdot10^{42}$.
With $l=138;178$ nodes per axis the factor
$4\cdot2^{1-l}(1+\sqrt{2l})$ gives errors below $10^{-26}$ on
the first and $4.1\cdot10^{-7}$ on the others. Returning to the
true moments at real arguments and accounting for the degree-400
error costs less than $10^{-60}$, using $|m|,|z|\le1$,
$|G_0|<10^7$ there and the two interpolation norms. The proposal
itself need not be a certified Newton iterate.

The full coefficient norm for the first field plus $10^{-17}$ is
below $10^{-14}$. For the others, with $d'=24;29$, retain orders
below $d'$ on each axis and test each degree-$(d',d')$ Bernstein
coefficient minus the discarded norm and $10^{-17}$ above $10^{-6}$.
The first residual is thus below $1.01\cdot10^{-14}$. On $[2.8,5.35]$
the derivative estimate now gives
\[
 (xN)'\ge .125\cdot5.35^{-3}
 \exp\big(-1.03(1+.5/2.8^2)\big)>.00026 ,
\]
so the factor $Kh$ gives $|x_0-\widehat x|<4\cdot10^{-12}$.
On this displacement $m,z<.4$, $|m'|,|z'|\le1$ and $|d_1'|<200$.
The tenth sign at $\widehat x$ gives
$|d_1|<.995hm/(.55\sqrt K)<.22$, hence $|d_1|<.23$ throughout.
The second and third signs give $0<L_0G_0<m$ at $\widehat x$;
$|(\log G_0)'|<7$ on the respective enlarged ranges
$[2.8,4.10];[4.39,5.35]$. Substitution in the derivatives of
\eqref{as:fields} bounds all eleven by $10^4$ in modulus. The loss
is below $4\cdot10^{-8}$, so all signs hold at the root. In particular
$f_0>1-.405t>.995$ justifies the lower factor in the $\beta,Q$ tests.

For the support and tails use 1024 equal $\lambda$ cells by 16
equal $w$ cells and $d_B=108;154$. Form the derivative differences
and restrict the values as before. The same slope $s_*$ is below
$1.7K$ and the support test has $b_*=.47$, using $1-\delta/K$
in place of $\ell_0$. On $x\ge u$ take
\[
 F_+=L_0(1-2t)\exp\!\left((1-t)
      (u^2/2+tu^4/4+t^2u^6/6)\right)
\]
by truncating the positive log series for $G_0(u)$. Use the previous
$P_+,W_+,J_+$ tests with 2500 in place of 2000 and the stronger
$.145$ in place of $.15$. On the left use $u_-=3.5$, the same
intersection for the signed $C'$ bounds and the same clipped
coefficients of $\underline D$. Here use
$d_-=H_+-A_0 C_-+1$, sufficient on $0\le S\le1$ since
$A_0|g|<1$. The four-corner tests for $P',W',J'_\pm$ use 2500
and $.15$. Thus the endpoint comparisons hold on both strips.

\begin{proof}[Conclusion of the proof of Proposition~\ref{ang:prop}]
Section~\ref{ab:main} supplies the scalar inequalities for $[6,7]$.
Sections~\ref{as:main} and~\ref{as:bridges} supply them on the other
five closed strips: the centre and support bounds hold on each
parameter rectangle, the diagonal residuals are below $\varepsilon$,
and the two quadratic inequalities hold on the entire feasible exit
domain. The criterion of Section~\ref{ac:main} therefore gives
$\Psi_G\ge\Psi_*(s)$ under \eqref{eq:M}, strictly if $G\ne G_*$.
At $G=G_*$ equality follows by definition.
\end{proof}

\section{Local comparison on finite intervals of the radius}\label{chart:main}

\begin{proposition}\label{chart:prop}
Let the columns $p_i$ be independent unit vectors, with Gram matrix $G$.
In dimensions $41\le n\le45$ suppose they lie in a common cap of
radius $r$. Then $\Psi_G\ge\Psi_*(s)$, with equality only for $G=G_*$,
on
\[
  992\le1600s\le b_n,\qquad
  (b_{41},\ldots,b_{45})=(1366,1372,1377,1382,1387).
\]
For $46\le n\le365$ assume \textup{(M)}. The same comparison and
strictness hold on $K_{\min}\le K\le n(1-s_L(n))$, where
\[
\begin{array}{c|rrrrrr}
 n&46\text{--}53&54\text{--}66&67\text{--}76&77\text{--}87&88\text{--}99&100\\
 K_{\min}&8&9&10&11&12&12\\ \midrule
 n&101\text{--}180&181\text{--}250&251\text{--}335&336\text{--}342&343\text{--}365&\\
 K_{\min}&18&24&30&40&50&
\end{array}
\]
Here $1-s_L(n)=e(n)$ is given by \eqref{eq:exterior}. In particular,
the interval at $n=100$ is $[12,34]$.
\end{proposition}

We prove the proposition below. We use the analytic results of
\cite{Aquila}, in particular the conditional moments, signs and
convexity, concentration, regular-cone monotonicity, Gaussian ratio and
Schl\"afli equations. We do not use its finite comparison outside its
stated dimensions. There are two different estimates of a fourth-order
remainder. For $n\ge46$ we integrate a polynomial against the uniform
measure on a simplex. For $41\le n\le45$ we need the more detailed
conditioning of \cite[\S14]{Aquila}. We give the common reductions first.
All finite interval tests below include their endpoints.

\subsection{Mean, exits and displacement}\label{chart:concentration}

Write $\lambda=K/n$, $\alpha=(n-1)/n$, and let $U$ have columns $p_i$.
Under (M) the functional $Uz\mapsto\sqrt\lambda\,\mathbf1^Tz$ has norm
at most one. Complete its representing vector to a unit vector $e$ by
adding a perpendicular component if necessary. Thus $p_i\cdot e=\sqrt\lambda$.
The angular law is still on the original span, not the enlarged space.
In the cap-only case take the given axis $e$; then $p_i\cdot e\ge\sqrt\lambda$.
Let $M$ be the mean off-diagonal entry of $G$ and put
\[
 \mu=1-M,\quad G_M=\mu I+M\mathbf1\mathbf1^T,\quad
 s_M=\alpha\mu,\quad K'=n(1-s_M),\quad Y=G_M-G,\quad
 \epsilon^2=\sum_{i<j}Y_{ij}^2.
\]
The centroid $\bar p=U\mathbf1/n$ has squared norm $1-s_M\ge\lambda$.
Suppose $\Psi_G\le\Psi_*(s)$. If $\epsilon=0$, strict decrease of
$\Psi_*$ in $s$ gives $s_M=s$, hence $G=G_*$. Assume $\epsilon>0$ and set
\[
 Z=Y/\epsilon,\quad r_Z=Z\mathbf1,\quad \rho=|r_Z|=\sqrt{n-2}\,\chi,
 \quad \Pi=I-\mathbf1\mathbf1^T/n,\quad N=\Pi Y .
\]
In pair coordinates let $\mathcal L$ consist of $(u_i+u_j)_{i<j}$ with
$\sum u_i=0$, and $\mathcal E$ of vectors with zero incident sums.
These spaces and the constants are orthogonal and span: the incidence
matrix $F$ satisfies $FF^T=(n-2)I+\mathbf1\mathbf1^T$.
The pair vector of $Z$ has sum zero and norm one; its $\mathcal L$
projection has norm $\chi$, so $0\le\chi\le1$. Also
\[
 N\mathbf1=\epsilon r_Z,\quad N_{ii}=-\epsilon(r_Z)_i/n,\quad
 \|N\|_F^2=S\epsilon^2,\quad S=2-\rho^2/n,\quad
 \|N\|\le\|Y\|\le\nu\epsilon,\qquad \nu=\sqrt{2\alpha}.
\]
The last estimate uses trace zero: the other $n-1$ eigenvalues have
squared sum at least the square of any one eigenvalue divided by $n-1$.

For $X=U a$ uniform on the spherical simplex, follow the ray from $p_i$
through $X$ to the opposite face and let $c_i$ be the cosine of its
exit angle at the origin (the scalar product of $p_i$ and the exit point).
A normalized nonnegative combination is in the same cap, so $c_i\ge1-2s$.
For $-1<c<1$ put $d=1-c^2$ and
\[
 I_j(c)=\int_0^{\arccos c}\sin^{2j-1}v\,dv,\quad
 h=\frac{d^{(n-1)/2}}{(n-1)I_{(n-1)/2}},\qquad
 H=\frac{d^{n/2}}{nI_{n/2}},\quad g=h-c .
\]
The exit functions of \cite{Aquila} are
\[
 \psi=\frac{I_{(n-1)/2}(-1)}{I_{(n-1)/2}(c)},\quad
 \ell=h(1-\alpha c/H),\quad L=\frac{Hg}{hd},\quad
 \kappa_1=\frac1n-\frac{Hg}{d},\quad \kappa_2=\frac1n-H\ell .
\]
In expectations a function without argument denotes the vector of its
values at $c_i$; bars denote expectation. The conditional moments give
$\bar a=\bar\ell$, $U^T\bar X=\bar h$, $\Psi_G=\sum_i\bar\psi_i$, and
\begin{equation}\label{chart:ident}
 \mathbb E[(a-L)a^T]=\operatorname{diag}(\bar\kappa_1),\qquad
 \mathbb E[(Ga-H)a^T]=\operatorname{diag}(\bar\kappa_2).
\end{equation}
Here $h,H,\psi$ increase, $\ell\ge1/n$ decreases, $L,\kappa_1,\kappa_2>0$,
and $\ell,\psi$ are strictly convex in $h$. With primes in $h$ and
subscripts $c$ for differentiation in $c$,
\begin{equation}\label{chart:der}
 \begin{aligned}
 h_c&=(n-1)hg/d,& H_c&=nH(H-c)/d,& -\ell'&=\kappa_2/(Hg),\\
 \psi'&=\psi/g,& \psi''&=\psi/(h_cg^2),&
 \ell''&=\frac{(H-c)g-\kappa_2d}{(n-1)hHg^3}.
 \end{aligned}
\end{equation}

Choose a reference $c_0$, not necessarily a root of an equation.
Subscript $0$ means evaluation there. Normalize the concentration lemma
of \cite{Aquila} by dividing prices and its multiplier by $\psi_0$. Put
\begin{align*}
 b&=-\ell'_0,\quad C=1/[g_0(\ell_0+h_0b)],\quad Q=Ch_0^2 b,\\
 P(c)&=\psi(c)/\psi_0-1+C(h_0\ell(c)-\ell_0h(c)),\\
 \Delta&=\Psi_*(s)/\psi_0-n+nCh_0(h_0/K-\ell_0).
\end{align*}
Let $2k$ be a positive lower bound for $\psi''/\psi_0$ on an interval
containing the reference and all exits, with
$1/g_0+2kh_0>C(n+1)/(2n^2h_0)$. Such a curvature bound is positive on
any $[c_-,1)$, $c_->-1$, by \eqref{chart:der} and $g\le1-c$. Thus when
the test holds without $2kh_0$ we may drop $k$ from the denominator below.
Write $z_i=\bar h_i-h_0$, and let $U_i,B_i$ be the mean remainders above
the tangents at $h_0$ of $\psi/\psi_0,\ell$, respectively. Both are
nonnegative. In the notation of the concentration lemma,
\[
 P_i=\mathbb E P(c_i)=U_i+Ch_0B_i,\qquad
 J_i=P_i-Cz_i B_i+Cbz_i^2 .
\]
Its proof gives $J_i\ge(k+Cb)\min(z_i^2,h_0^2)$ and
\begin{equation}\label{chart:square}
 \sum_iJ_i+C|\bar X-h_0e/\sqrt\lambda|^2
 +2Ch_0\sum_i\bar\ell_i(p_i\cdot e/\sqrt\lambda-1)\le\Delta .
\end{equation}
Only the square uses the axis, so its perpendicular extension is harmless.
The curvature estimate is used only between $c_0$ and actual exits,
as in \cite[\S14]{Aquila}. Use an upper bound for $\Delta$ henceforth.
For $\eta=\sqrt{\Delta/(k+Cb)}/h_0<1$ we have $|z_i|\le\eta h_0$,
$J_i\ge(1-\eta)P_i$. Also $J_i\ge P_i-P_i^2/(4Q)$ by completing the
square. Hence start with $w=\eta$ and twice set
\[
 w\gets\min\{w,\Delta/[4Q(1-w)]\},\qquad
 \sum_iP_i\le f^2:=\Delta/(1-w).
\]
Indeed each preceding bound on $\sum P_i$ bounds every $P_i$.

If $|F-F_0|\le B_F\sqrt P$, put $e_F=fB_F$; this bounds the square
root of the sum of expected squared errors. For $\kappa_1$ only the
deficit $(\kappa_{1,0}-\kappa_1)_+$ is needed. For $\ell$ we need only
$|\bar\ell-\ell_0\mathbf1|$. If $f^2/Q+\eta\le1$, we may therefore use
\begin{equation}\label{chart:mean}
 e_\ell=\sqrt{b\Delta/C}.
\end{equation}
Indeed $0\le B_i\le f^2/(Ch_0)\le b(h_0+z_i)$, and
\[
 bJ_i/C-(B_i-bz_i)^2=bU_i/C+B_i[b(h_0+z_i)-B_i]\ge0.
\]
Sum and use \eqref{chart:square}. This does not bound the fluctuations
of $\ell(c_i)$, much less those of $L(c_i)$.

For $D_G\ge\|G\|$ we have
$|n\ell_0\bar p-\bar X|\le\sqrt{D_G}\,e_\ell$. Projecting perpendicular
to $e$ in \eqref{chart:square}, and using $\bar\ell_i\ge1/n$ in its last
term for the longitudinal component, gives
\begin{equation}\label{chart:disp}
 0\le s-s_M\le\delta:=
 \left(\frac{\sqrt{\Delta/C}+\sqrt{D_G}\,e_\ell}{n\ell_0}\right)^2
 +\lambda\left[\left(1+\frac{\Delta}{2Ch_0}\right)^2-1\right].
\end{equation}
Under (M) the square bracket term can be omitted, since
$e\cdot\bar p=\sqrt\lambda$. Initially take $D_G=n$. This proves
$K\le K'\le K+n\delta$ without using any bounds involving $\mu$.

For $T=H-\mu L$, $J=\kappa_2-\mu\kappa_1$ obtain $e_T,e_J$ as above,
using the resulting range of $\mu$ (the two endpoints suffice by convexity).
Let $w_i=(N^TN)_{ii}/\epsilon^2$; then $0\le w_i\le1$, $\sum w_i=S$.
We may take $W_2=S$ or $1+(S-1)^2$ as an upper bound on $\sum w_i^2$:
move mass between fractional entries until at most one is fractional,
increasing the sum of squares. Set
\begin{align*}
 \beta&=\kappa_{1,0}S-e_{\kappa_1}\sqrt{W_2}
      +L_0\ell_0\rho^2-\nu L_0e_\ell\rho,\\
 \sigma&=\sqrt{\beta+\nu^2e_L^2/4}-\nu e_L/2 .
\end{align*}
Whenever $\beta>0$ we have
\begin{equation}\label{chart:radius}
 \epsilon\le R:=e_T/\sigma+\rho e_J/(n\sigma^2).
\end{equation}
In fact, with $\Theta^2=\mathbb E|Na|^2$, \eqref{chart:ident} gives
\[
 \Theta^2=\epsilon^2\sum_iw_i\bar\kappa_{1,i}+\mathbb E(NL)^TNa
 \ge\epsilon^2\beta-\nu\epsilon e_L\Theta .
\]
Here replacing $L$ by $L_0\mathbf1$ leaves $L_0\epsilon r_Z^TN\bar\ell$,
so the estimate of the means suffices. Also $Na=\Pi(\mu I-G)a$ gives
$\Theta^2=-\mathbb E T^TNa-\sum_iN_{ii}\bar J_i
\le e_T\Theta+\epsilon\rho e_J/n$, since $\mathbf1^TN=0$ and
$\operatorname{tr}N=0$. Combining this with $\Theta\ge\sigma\epsilon$
proves \eqref{chart:radius}.

\subsection{Gaussian test and graph sums}\label{chart:gaussian}

For $u=K'$ use the regular matrix with off-diagonal $a_u=(u-1)/(n-1)$,
namely $G_M$. Denote the integrals of $\exp(-\xi^TG_M\xi/2)$ on the
positive orthant and on the union of the orthants with exactly one
negative coordinate by $F_0,F_1$, and their normalized expectations by
$\mathbb E_0,\mathbb E_1$. Put
$V(\xi)=\xi^TZ\xi/2$, $W=\epsilon V$. The Gaussian ratio of \cite{Aquila}
gives
\[
 \Psi_*(s_M)=n+F_1/F_0,\qquad
 \frac{\Psi_G-n}{\Psi_*(s_M)-n}
 =\frac{\mathbb E_1 e^W}{\mathbb E_0 e^W} .
\]
Both means of $W$ vanish by permutation invariance. For a minorant
$e^w\ge1+w+pw^2+qw^3$ put
\[
 A=p\mathbb E_1 V^2-\tfrac12\mathbb E_0 V^2,\qquad
 B=q\mathbb E_1V^3-\tfrac16\mathbb E_0V^3 .
\]
Using Taylor's theorem on the positive orthant, it suffices to prove
\begin{equation}\label{chart:test}
 A+\epsilon B>\epsilon^{-2}\mathbb E_0\mathcal R(W),\qquad
 \mathcal R(w)=w^4\int_0^1\frac{(1-t)^3}{6}e^{tw}\,dt .
\end{equation}
This implies $\Psi_G>\Psi_*(s_M)\ge\Psi_*(s)$, the desired contradiction.
Write $g_*(t)=(e^{-t}-1+t)/t^2=\int_0^1(1-v)e^{-tv}\,dv$, with the
continuous value at zero. Convexity gives the pairs
\[
 q=-g_*'(t)=\frac{t-2+(t+2)e^{-t}}{t^3},\qquad p=g_*(t)+tq
\]
by the tangent inequality at $t$ evaluated at $-w$.

For any symmetric moment functional write $m_{211}$, for example, for
the moment of $\xi_1^2\xi_2\xi_3$. Its second moment of $V$ is
\begin{equation}\label{chart:orbit}
 E(1-\chi^2)+L_*\chi^2,\quad
 E=m_{22}-2m_{211}+m_{1111},\qquad
 L_*=E+(n-2)(m_{211}-m_{1111}).
\end{equation}
Indeed the pair covariance before centering is the sum of $E I$,
$(m_{211}-m_{1111})F^TF$ and $m_{1111}\mathbf1\mathbf1^T$.
Use the smaller of the two endpoint values in $\chi^2$ after forming
$A$. For degree $j=3,4$ expand $V^j$ on ordered pairs, with factor
$2^{-j}$. A partition $\tau$ of the $2j$ slots gives a multigraph with
the blocks as vertices and the pairs as edges. Write $H_\tau$ for the
sum of products of $Z$ entries over all labellings, with repetitions
allowed. Its coefficient, before multiplication by $2^{-j}$, is
\begin{equation}\label{chart:inversion}
 \gamma_\tau(m)=\sum_{\pi\le\tau}m_{\operatorname{sizes}(\pi)}
       \prod_{D\in\tau}(-1)^{b_D-1}(b_D-1)!,
\end{equation}
where $\pi$ refines $\tau$ and $b_D$ counts its blocks in $D$. This is
partition inversion: the unrestricted sum for $\pi$ adds the sums with
exact equality partitions coarser than $\pi$. The inverse factors follow
by summing signed permutations by cycles on each block. Loops and
single-edge components give zero. Each surviving type has multiplicity
$2^j j!$ divided by the vertex automorphism count and the factorials of
parallel-edge multiplicities. Thus, writing $r_i=(r_Z)_i$,
$d_i=\sum_j Z_{ij}^2$, $D=\sum_i d_i^2$, $P_4=\sum_{ij}Z_{ij}^4$,
the cubic sums and multiplicities are
\[
 \left(\sum_{ij}Z_{ij}^3,\ d^T r_Z,\ \sum_i r_i^3,\
 \operatorname{tr} Z^3,\ r_Z^TZr_Z\right),\qquad (4,24,8,8,24).
\]
For clarity the quartic sums are listed in Table~\ref{chart:graphs};
the degree column gives the block sizes in \eqref{chart:inversion}.
These lists can also be obtained by appending each slot to each existing
block or to a new block, starting with the empty partition.

\begin{table}[htbp]
\centering\small
\caption{Quartic sums. The last column bounds $\epsilon^2|H_i|$ for
$\epsilon\le R$, $\epsilon\max|Z_{ij}|\le m$, $\rho\le y$;
$B_2=R^2$, $M_2=m^2$, $z=y^2$.}\label{chart:graphs}
\begin{tabular}{rllrr}
\toprule
$i$&$H_i$&Degrees&Count&Bound\\\midrule
1 &$P_4$&44&8&$2M_2$\\
2 &$\sum_{ij} Z_{ij}^3 r_j$&431&64&$\sqrt2 m R y$\\
3 &$D$&422&48&$B_2+M_2$\\
4 &$\sum_{ij} Z_{ij}^2(Z^2)_{ij}$&332&96&$B_2$\\
5 &$d^TZr_Z$&3221&192&$2B_2y$\\
6 &$\sum_{ij} Z_{ij}^2 r_i r_j$&3311&96&$B_2z$\\
7 &$\sum_i d_i r_i^2$&4211&96&$B_2z$\\
8 &$\operatorname{tr} Z^4$&2222&48&$4B_2$\\
9 &$\sum_i (Z^3)_{ii}r_i$&3221&192&$B_2y$\\
10 &$|Zr_Z|^2$&22211&192&$2B_2z$\\
11 &$\sum_i r_i^4$&41111&16&$B_2z^2$\\
12 &$\sum_i r_i^2(Zr_Z)_i$&32111&192&$\sqrt2 B_2yz$\\
13 &$4$&2222&12&$4B_2$\\
14 &$2\rho^2$&22211&48&$2B_2z$\\
15 &$\rho^4$&221111&48&$B_2z^2$\\\bottomrule
\end{tabular}
\end{table}

Here $d$ denotes the row-square vector when used in a matrix product.
We have $d_i\le1$, $\sum d_i=2$, and
\begin{equation}\label{chart:DP}
 P_4\le D\le1+P_4/2,\qquad P_4\le2\max Z_{ij}^2.
\end{equation}
Indeed in $D$ the squares of the edge weights $Z_{ij}^2$ occur twice,
and pairs of distinct adjacent edges occur as in the square of the
weight sum. For row 2 use Cauchy to get $\sqrt{P_4 H_7}\le\sqrt{P_4}\rho$.
For $i\ne j$,
\[
 (Z^2)_{ij}^2\le(d_i-Z_{ij}^2)(d_j-Z_{ij}^2).
\]
Summing and restoring the diagonal gives $H_8\le4-2D+P_4$; taking the
arithmetic mean instead gives $|H_4|\le D-P_4\le1-P_4/2$.
Also $|H_6|\le H_7\le\rho^2$. Deleting row and column $i$ gives a
traceless minor of squared Frobenius norm $2(1-d_i)$, whence
\[
 |(Z^3)_{ii}|\le d_i\sqrt{2(1-d_i)(n-2)/(n-1)} .
\]
Since $2d_i^2(1-d_i)\le d_i/2$, this proves row 9. The other bounds
follow by Cauchy, $\|Z\|\le\sqrt2$ and $D\le2$. Similarly the bounds
on $\epsilon$ times the absolute cubic sums are
\begin{equation}\label{chart:cub}
 2m,\quad y\sqrt{(1-4/n)B_2+M_2},\quad Ryz,\quad
 2\sqrt2 R,\quad\sqrt2 Rz .
\end{equation}
For the second subtract $2\mathbf1/n$ from $d$ before using Cauchy.
These estimates do not divide by a positive lower cut for $\epsilon$.

\subsection{Computing regular integrals in both parities}\label{chart:moments}

We describe how to enclose the moments and the regular price, including
how errors are propagated. Let $a$ now be the off-diagonal parameter,
$\mu=1-a$, $A_m=1+(m-2)a$, $B_m=1+(m-1)a$. Use the regular cone
probability $Q_m$ and total normalized link measure $N_m$ of
\cite{Aquila}. For $Y_m=Q_m,N_m$ their initial values at zero are
$2^{-m},2m\,2^{-m}$ respectively, and the Schl\"afli equations are
\begin{equation}\label{chart:ode}
 Y_m'=-\frac{m(m-1)Y_{m-2}}{4\pi A_m\sqrt{B_m B_{m-2}}}
 \quad(m\ge2),
\end{equation}
with constant base functions at $m=0$ or $1$. Here the derivative is in
$a$. The Gaussian integrals in dimension $m$ are the two components of
\[
 (2\pi)^{m/2}\mu^{(1-m)/2}B_m^{-1/2}(Q_m,N_m-mQ_m).
\]
For raw monomial integrals $M_j^{(m)}(v)$, $j=0,1$, use integration by
parts. For a nonnegative exponent vector $v$ put
\[
 t_i=\begin{cases}
 v_i M_j^{(m)}(v-e_i),&v_i>0,\\
 M_j^{(m-1)}(v_{\widehat i})-M_{j-1}^{(m-1)}(v_{\widehat i}),&v_i=0,
 \end{cases}\qquad M_{-1}=0 .
\]
The boundary term changes sign with the $i$th coordinate. The matrix
$G_M^{(m)}$ has diagonal one and off-diagonal $a$. Thus
\[
 \sum_l(G_M^{(m)})_{il}M_j^{(m)}(v+e_l)=t_i,\qquad
 M_j^{(m)}(v+e_i)=(t_i-a\textstyle\sum_l t_l/B_m)/\mu
\]
by inversion.
A recursion step lowers degree by two or lowers degree and dimension
by one. Hence for even degrees through six the only zero-degree bases
needed are $n,n-2,n-4,n-6$; include $n-8$ for degree eight. Intermediate
odd degrees do not require a second family of base integrals.

For $n\ge46$ propagate $X_m=Y_m/\sqrt{B_m}$, satisfying
\begin{equation}\label{chart:scaled}
 B_m X_m'=-(m-1)X_m/2-m(m-1)X_{m-2}/(4\pi A_m).
\end{equation}
Omit the coupling term for $m=0,1$: at $m=0$ retain the factor
$(1-a)^{-1/2}$ for $Q_0$, whereas at $m=1$ the pair is constant
$(1/2,1)$. On $|a-c|\le r_0$ put $D_m=\sqrt{B_m(c)-|m-1|r_0}$.
An upper bound on $|X_m|$ there is
\[
 M_m^+=\frac1{D_m}\left(|X_m(c)|\sqrt{B_m(c)}+
 \frac{m(m-1)r_0 M_{m-2}^+}{4\pi(A_m(c)-(m-2)r_0)D_m}\right),
\]
with the same omission. Integrate the equation for $\sqrt{B_m}X_m$
along a radius to see this. Use series in $(a-c)/r_0$, equating
coefficients in \eqref{chart:scaled}, with geometric division by $A_m$.
Through degree $J$ the error at absolute scaled distance $v<1$ is at
most $M_m^+v^{J+1}/(1-v)$ by Cauchy's estimate. Add this error at every
step and every target, not just at the final target.

For $46\le n\le100$, propagate from zero to successive centers
$a=(k+1/2-1)/(n-1)$ of unit intervals in $u=1+(n-1)a$, including the
extra interval for displacement. Take $r_0=.85(c+1/(n-1))$, advancing
by $.30r_0$ or directly for a remaining distance below $.34r_0$;
$v<.35$, $c+r_0<1$. For $101\le n\le365$ use common targets $i/250$,
$12\le i\le85$, for each parity through $t=398,399$, respectively.
Take the midpoint-rounded radius $.8(c+1/(t-1))$ and step $.265625r_0$
(round the new center to its midpoint). Evaluate targets within scaled
distance $.27$, testing this also for the step. All denominators are
separated from zero: $c\le.37$, $r_0<.81(c+1/(t-1))<1-c$. Use
$5t+120$ bits and $J=4t+100$. Export balls with 60 decimal digits and
outward radii, read at 144 bits, and use 160 bits on re-expansion.
There is no interpolation between dimensions.

At each target $u_c$ re-expand in $u-u_c$ by \eqref{chart:scaled} and
form the series for each raw moment multiplied by
$(u/u_c)^{n/2}/F_j(u_c)$, using the \emph{same} central denominator of
dimension $n$ throughout the recurrence for that integral. Equivalently
start with the common factor
\[
 (u/u_c)^{n/2}(\mu(u_c)/\mu(u))^{(n-1)/2}/X_n^Q(u_c)
\]
for $(X_n^Q,X_n^N-nX_n^Q)$; multiply the factor by $\mu/(2\pi)$ for
each step down two dimensions and replace $n$ by $m$ in the subtraction.
Divide the final one-negative results by $r_1=F_1(u_c)/F_0(u_c)$.
The first power needs a square root for odd $n$, the second for even $n$.
If $p_0,p_1$ are the two balanced degree-zero integrals then the regular
price at $u$ is $(np_0+r_1p_1)/p_0$.

Here are bounds for truncation \emph{after} taking the linear combinations
in \eqref{chart:orbit} and \eqref{chart:inversion} for the cubic. On the
complex disc $|u-u_c|\le u_c/2$ the real part of the quadratic form is
at least half its central value, by the eigenvalues $u,(n-u)/(n-1)$
and $u_c<n/2$. Thus the integrals are analytic there. If $b_*$ is a
lower bound for the central least eigenvalue, a balanced raw monomial
of degree $0,4,6$ has modulus at most
\[
 3^{n/2}(2/b_*)^3 n(n+2)(n+4).
\]
Indeed the balancing power costs $(3/2)^{n/2}$, dilation costs $2^{n/2}$,
and the central quadratic radius has the chi law independently of the
cone event. Use its sixth moment, or the smaller lower moments.
The coefficient sums are below $2^{12}$: in degree three in $V$ there
are at most 203 refinements, each inversion weight at most four and
multiplicity divided by eight at most three; \eqref{chart:orbit} gives
the quadratic assertion directly.

For $46\le n\le99$ take $b_*=.5$, giving a bound below $2^{105}$ before
linear combination, and retain $L=70$ coefficients including degree zero.
For $n=100$ take $.64$, $2^{106}$ and $L=62$. On $|u-u_c|\le1/2$ the
moment tail is bounded by the combined bound times
$\sum_{j\ge L}u_c^{-j}$, and the two degree-zero derivative tails by
the uncombined bound times $\sum_{j\ge L}2j u_c^{-j}$. Both are covered by
\[
 2^b u_c^{-L}/(1-1/u_c)<10^{-20},\qquad b=128,125
\]
respectively, checked at each center. For the shared targets use
$b_*=.58$ ($u_c<.42n$), $H_*=(n-1)/500+.09<1$, $v=2H_*/u_c$.
Here $(2/.58)^3 n(n+2)(n+4)<2^{40}$. Propose
$L=\lceil(.80n+115)/\log_2(1/v)\rceil$ and check
\[
 v<1/2,\qquad 3^{n/2}2^{54}v^L(L+2)/[(1-v)H_*]<10^{-14}.
\]
This dominates the moment tails on $|u-u_c|\le H_*$ by the geometric
sum. Check both endpoints including displacement before using this disc.
For moment quotients use $p/q=r+(p-rq)/q$ with a midpoint proposal $r$,
forming the polynomial difference first, charging $(1+|r|)$ times the
common error in the numerator and the full error in the positive denominator.

\subsection{The fourth-order estimate for dimensions 46 to 365}\label{chart:dirichlet}

On a band $l\le K\le u$ let $u^+$ bound $u+n\delta$. Put
$e_*=n/2+4$, $\gamma=(n-u^+)/((n-1)u^+)$ and use
\[
 m=\min\{R,(n-l+\omega)/(n-1)\},\qquad \omega\ge n\delta .
\]
Indeed $-\mu\le Y_{ij}\le2s-\mu$ by the cap constraint, and substituting
$K\le K'\le K+\omega$ gives this entry bound. Write $\xi=S_\xi b$ on
the positive orthant, $S_\xi=\sum\xi_i$, and let $b$ range over the
probability simplex. With $v=n|b|^2-1\ge0$ and $\lambda'=K'/n$,
\[
 \xi^TG_M\xi=S_\xi^2\lambda'(1+\mu v/K'),\qquad
 \xi^TG\xi\ge S_\xi^2(\lambda'-\delta).
\]
In the integral for $\mathcal R$ set $\theta=1-t$. The quadratic form
$\theta G_M+(1-\theta)G$ is therefore bounded below on this orthant by
$S_\xi^2\lambda'(1-n\delta/l)(1+\theta\gamma v)$, with $n\delta<l$.
Make this replacement while the fourth power is still nonnegative.
Integrate in $S_\xi$ with Jacobian $S_\xi^{n-1}$; the remaining measure
on $b$ is uniform. In the denominator Jensen gives
\[
 \mathbb E_b(1+\mu v/K')^{-n/2}\ge
 \left(1+\frac{n-l}{(n+1)l}\right)^{-n/2},
\]
since $\mathbb E_b v=(n-1)/(n+1)$. The radial integral ratio in the
numerator contributes $n(n+2)(n+4)(n+6)(\lambda')^{-4}$. Thus the right
side of \eqref{chart:test} is at most
\begin{align*}
 &\epsilon^2 n(n+2)(n+4)(n+6)(n/l)^4
 \left(1+\frac{n-l}{(n+1)l}\right)^{n/2}
 (1-n\delta/l)^{-e_*}\,\mathbb E_b[V(b)^4 h_*(v)],\\
 &\hspace{30mm} h_*(v)=\int_0^1\frac{\theta^3}6(1+\theta\gamma v)^{-e_*}\,d\theta .
\end{align*}
For $n\le100$ replace the inverse power by its linear interpolant in
$\theta$ at $j/12$, $0\le j\le12$, an upper bound by convexity.
For node $a$ and each existing neighboring side its hat weight is
$\sum_{i=0}^3\binom3i a^{3-i}(\pm1/12)^i/[72(i+1)(i+2)]$ by direct
integration. For $n\ge101$ use the integral itself; at $X=\gamma v>0$,
substitution gives
\[
 h_*(v)=\frac1{6X^4}\sum_{j=0}^3\binom3j(-1)^{3-j}
 \frac{1-(1+X)^{1+j-e_*}}{e_*-1-j},\quad
 h_*'(v)=\frac{(1+X)^{-e_*}/6-4h_*(v)}v .
\]
At zero the value is $1/24$. For either function interpolate at zero
once and at $.81,1.33$ twice (value and derivative). Its fifth derivative
is nonpositive, so the degree-four Hermite polynomial is an upper bound
on \emph{all} $v\ge0$: the error has the sign of that derivative times
$v(v-.81)^2(v-1.33)^2$. The same reasoning works with four positive
double nodes and the ninth derivative.

Expand the upper polynomial in $v+1=n|b|^2$. For an exponent pattern
$p$ of weight eight, pad with zeros to length $n$ and set
$A(p,0)=\prod p_i!$, $A(p,j)=\sum_{i=1}^n A(p+2e_i,j-1)$. In particular
unused coordinates have multiplicity $n-\operatorname{length}(p)$ before
padding. The Dirichlet integral gives
\[
 \mathbb E_b[b^p(n|b|^2)^j]=n^j A(p,j)/(n)_{8+2j},
 \qquad (n)_k=n(n+1)\cdots(n+k-1).
\]
Combine these moments with the polynomial and \eqref{chart:inversion}
\emph{before} taking absolute coefficients. Multiply by the last column
of Table~\ref{chart:graphs} and by the common radial factor above (without
$\epsilon^2$). In dimensions through 100 the implementation allows the
additional nonnegative terms $2B_2z/n$ and $B_2yz\,y/n$ in rows 5 and 12.
The cubic cost uses the absolute coefficients of $B$ in \eqref{chart:test}
times \eqref{chart:cub}. The acceptance test is that the lower endpoint
of $A$ exceeds the sum of the two upper costs for at least one pair.

\subsection{Exit enclosures and the interval tests for dimensions 46 to 365}
\label{chart:arb}

Use $D_G=n$, omit the longitudinal term in \eqref{chart:disp}, test the
curvature condition with $k$ dropped, $\eta<1$, $f^2/Q+\eta<1$, and use
\eqref{chart:mean}. For a common interval take componentwise upper bounds
$a_1,\ldots,a_6$ on
\[
 \left(\frac{e_{\kappa_1}}{\kappa_{1,0}},
 -\frac{L_0\ell_0}{\kappa_{1,0}},\frac{\nu L_0e_\ell}{\kappa_{1,0}},
 \frac{\nu e_L}{2\sqrt{\kappa_{1,0}}},\frac{e_T}{\sqrt{\kappa_{1,0}}},
 \frac{e_J}{n\kappa_{1,0}}\right).
\]
For $x\le\rho\le y$ use $W_2\le2$ and test
\[
 \beta_*=2-y^2/n-\sqrt2 a_1-a_2 x^2-a_3y>0,
 \quad \sigma_*=\sqrt{\beta_*+a_4^2}-a_4,
 \quad R=a_5/\sigma_*+a_6 y/\sigma_*^2.
\]
Here $a_2<0$, and $\sqrt{b+t^2}-t$ decreases in $t$ for $b>0$. These
are \eqref{chart:radius} with $\beta,\sigma$ scaled by $\kappa_{1,0}$
and $\sqrt{\kappa_{1,0}}$ respectively.

For $c\ge0$, $I_j(c)$ is half the incomplete beta integral at $d$ with
parameters $j,1/2$; for $c<0$ subtract this from
$\sqrt\pi\,\Gamma(j)/\Gamma(j+1/2)$. Use endpoint hulls for $h,H,\psi$
and also for $g,H-c$. Indeed the latter are mean excesses for densities
proportional to $(1-x^2)^{(n-3)/2},(1-x^2)^{(n-2)/2}$. For either
density $p$ the ratio $p(x+t)/p(x)$ decreases in $x$ for $t\ge0$ by
log concavity (extend by zero past 1). Integrating in $t$ shows that
the hazard increases, hence the survival function is log concave;
applying the same argument to it proves the mean-excess assertion.
For $L,\kappa_1,\kappa_2$ use midpoint values plus the $c$-derivatives
times a centered interval covering the cell, using \eqref{chart:der} and
$(\log(H/h))_c=(nH-(n-1)h-c)/d$. Divide by $h_c$ for derivatives in $h$.

\begin{lemma}\label{chart:deficit}
For $0\le c<1$ the function $\kappa_1$ decreases strictly.
\end{lemma}
\begin{proof}
Write $x=(h-c)/d$, $y=(H-c)/d$ and use dots for $c$-derivatives. Then
\[
 d\dot x=(n+1)cx+(n-1)dx^2-1,\qquad
 d\dot y=(n+2)cy+ndy^2-1.
\]
At $y=x/2$ we have $d(\dot y-\dot x/2)=(cx-1)/2-(n-2)dx^2/4<0$
since $cx\le c/(1+c)$. But $x\to1/(n+1)$, $y\to1/(n+2)$ as $c\to1$.
Thus $2y>x$: every zero would cross strictly downwards and the function
could not be positive near 1. Now put
\[
 F=\frac{d}{H}\frac{d}{dc}(Hx)
 =(n+1)cx+dx[(n-1)x+ny]-1 .
\]
At a zero $\dot x=-nxy$; differentiating and substituting gives
\begin{align*}
 \dot F/x&=1-2(n-1)cx-ncy-2n(n-1)dxy\\
 &=-(n-3)cx-ncy+dx[(n-1)x-n(2n-3)y]<0 .
\end{align*}
The expansion at 1 in the signs and convexity proof of \cite{Aquila}
gives $\dot x(1)=-(n^2+3)/[(n+1)^2(n+3)]$ (the functions extend
analytically there). Hence $\frac{d}{dc}(Hx)$ tends to
$(2n^2-6)/[(n+1)^2(n+2)(n+3)]>0$. The same crossing argument gives
$F>0$, proving the assertion since $\kappa_1=1/n-Hx$.
\end{proof}

\paragraph{Unit bands, $46\le n\le100$.}
Use $[k,k+1]$ for $K_{\min}\le k<\lceil n(1-s_L(n))\rceil$, $k$ integral.
Set $\omega=.15$ for $n<100$, $.10$ for $100$, and verify $n\delta<\omega$
without using $\mu$. Use $l=k$, $u^+=k+1+\omega$. On the $c$-grid of
denominator $M_g=40n$ cut the $K$ interval at midpoint-rounded averages
of $h/\ell$ at consecutive reference nodes. Bracket the cuts at indices
$\lfloor M_g/12\rfloor,3M_g/4$ ($500,2700$ at $100$); bisect to the
first cut and advance in order, clipping to the band. Use the shared node
of successive cuts as $c_0$. Verify the order and coverage; accuracy of
the proposed cuts is immaterial. Bound $\Delta$ at the midpoint plus
its $K$-derivative interval times the centered interval, differentiating
the price quotient with the above errors.

In the 12 mesh cells on each side of the reference, bound
$|F-F_0|/\sqrt P$ by the supremum of $|F'|$ divided by
$\sqrt{\inf\psi''/(2\psi_0)}$ on this window, by Taylor's theorem. For
the deficit of $\kappa_1$ one may use $(-\kappa_1')_+$ on both sides:
the window is positive and the left side has no deficit by
Lemma~\ref{chart:deficit}. Elsewhere up to $.9$ take the lower bound on
$P$ at the nearer endpoint by convexity, using hulls of exit cells in
blocks of at most 128, bisecting if needed. Cover from $2k/n-1$.
For $c\ge.9$ use $H,L,\kappa_1,\kappa_2\in[0,1]$ and
$P\ge\psi(.9)/\psi_0-1+C(h_0/n-\ell_0)$ by the tail lemma of
\cite{Aquila}. Take the six component bounds over all references of the
band. Use equal $\chi$ intervals and $t=j/2$, $5\le j\le20$, in the
minorant. For the moments at $K'$ test the four quarters of $[k,k+1]$
and $[k+1,k+1+\omega]$ in the next expansion, retaining this band's
concentration and quartic bounds on the latter interval.

\paragraph{Shared charts, $101\le n\le365$.}
Intersect the required $K$ interval with the charts
$[1000+(4i-2)(n-1),1000+(4i+2)(n-1)]/1000$, $12\le i\le85$.
On each intersection or bisected child write $K=k+wz$, $|z|\le1$.
Take an affine reference $c_0=c+vz$ as follows. For
$F(c)=1-\alpha c/H(c)$ start at $(k-1)/\sqrt{n(k+1)}$, and take four
midpoint-rounded Newton steps for $F(c)=1/k$. Evaluate the slope once
more to propose $v=w\,\operatorname{mid}(-1/(k^2 F'(c)))$, here with
derivative in $c$. Test $0<c_0<.75$ throughout. Neither convergence nor
an exact root is used.

Put $d_0=1-c^2$, $U(z)=(1-c_0^2)/d_0-1$. For $j=(n-1)/2,n/2$ set
\[
 f_j=\frac{d_0^j}{2jI_j(c)},\quad A_j=f_j(1+U)^j,\quad
 B_j=1-\frac{2jf_jv}{d_0}\int_0^z(1+U(y))^{j-1}\,dy .
\]
Then $B_j=I_j(c_0)/I_j(c)$ by differentiation. For powers $p=j,j-1$
use the binomial polynomial through 21. With $u_1$ the coefficient
$\ell^1$ norm of $U$, test $u_1(1+p/22)<.45$ and add the uniform error
$2|\binom p{21}|u_1^{21}$, bounding the tail by successive ratios.
A uniform error ball can be added to the constant coefficient even
before integration: at each $z$ the integrated error lies in $z$ times
this ball. Write the two pairs as $(a,b),(F,G_0)$ and put
$E=F-\alpha c_0G_0$, $D_0=G_0/n-c_0E$. Thus $h_0=a/b$, $H_0=F/G_0$,
$\ell_0=h_0E/F$ and $C=F/(h_0D_0)$. In particular, putting
$T_0=I_{(n-1)/2}(c)/I_{(n-1)/2}(-1)$, form
\[
 \Delta=\frac{[(np_0+r_1p_1)T_0 b-np_0]K D_0 b+np_0a(F-KE)}
 {p_0K D_0 b} .
\]
Build the numerator as a polynomial before interval evaluation; include
the balanced series errors as uniform balls. For each quotient $A/B$
use $r+(A-rB)/B$ with $r$ proposed from constant coefficients. Test
$B>0$ on every cell of a uniform subdivision of $[-1,1]$ into
$1,2,4,8$ or $16$ pieces; take the hull over the entire subdivision.
Use the same rule for the reference functions and gap $g_0$.

To control the moving reference, $\log\psi$ is convex in $h$ since
its derivative $1/g$ increases. By the tangent inequality for $\ell$,
with $x=(h-h_0)/g_0$,
\[
 P\ge e^x-1-x\ge x^2/(2+(-x)_+).
\]
For negative $x=-y$ use $e^{-y}\ge(2-y)/(2+y)$, obtained by
differentiation after multiplication by $2+y$. To the left of all
references one can also use $C(h_0\ell-\ell_0h)-1$ at the nearer endpoint
since $\ell$ decreases and $h$ increases. To the right use $e^x-1-x$
at a positive lower bound for $x$. Where direct division is weak, take
an absolute $h$-derivative bound over the entire hull of exits and
references and multiply by
$\sqrt{g_0(2g_0+(h_0-h)_+)}$. This follows from the last display and
the mean value theorem and works also at coincidence.

Use a grid of denominator 4096, bracketing the references outwards and
starting strictly below $2(k-w)/n-1$. Cover through $7/8$ in blocks of
at most 256 cells; recursively bisect or charge the whole block. A
derivative bound uses all intervening mesh cells. For a nonpositive
block one may use $0\le L\le g/\sqrt d$ and $0\le\kappa_2\le1/n$.
Indeed, integrating $(\sin^{n-1}v\cos v)'$ gives
$(n-1)I_{(n-1)/2}-nI_{(n+1)/2}=c\,d^{(n-1)/2}\le0$.
Since $I_{(n+1)/2}\le I_{n/2}$, we have
$H/h=\alpha\sqrt d\,I_{(n-1)/2}/I_{n/2}\le\sqrt d$.
For $c\ge7/8$ take $h\ge7/8$ in the
right-side bound and use absolute differences $1,1,2,2$ for
$L,\kappa_1,T,J$. Here $L\le\ell<1/(nH)$ for positive $c$ by the
opposite monotonicities in the conditional moment formula of
\cite{Aquila}, and $0<\mu<1$. Suggested upper bounds serve only to prune
subdivision: a block must prove the bound or raise it on a terminal leaf.

Use $l=k-w$, $u^+=k+w+n\delta$, $\omega=n\delta$, and the same moment
enclosure for all $K'\in[l,u^+]$. At depth $d=0,1,2,3$ take
$N=92,152,220,320$ respectively, $\chi$ cuts $(j/N)^2$, and minorants
$t=j/2$, $4\le j\le23$. A failed cell requires both closed halves in
$K$ to be proved afresh, or refusal at depth three. Depths two and three
would use the four double nodes $.68,.90,1.18,1.52$; only depths zero
and one are needed.

\paragraph{Reproducible interval tests.}
Paths here and below are relative to \texttt{certificates/}. Use Python
3.13 with \texttt{python-flint==0.9.0} and assertions enabled. Keep
\path{probe55/sharp/extended/solver/} in place for the moment and
graph routines. Arb balls enclose every operation including special
functions, series coefficients and powers. Midpoints select parameters,
not inequalities. Test strict signs before displaying any floating-point
values. The following are the finite test results; counts are of accepted
cells, not samples at their centers.
\[
\begin{array}{c|rrr|rr}
 n&\text{bits}&J&N&\text{bands or leaves}&\text{tests}\\\midrule
 46\text{--}97&480&300&180&834&750600\\
 98\text{--}99&704&420&180&46&41400\\
 100&640&340&160&22&17600\\
 101\text{--}365&160&\text{shared}&92,152&13543&1258436
\end{array}
\]
In the last row there are 13439 initial chart intersections and 104
first bisections. For reproduction run the following arguments after
\texttt{python -B -u}, substituting each integer $n$ and its
$K_{\min}$ and $k_{\rm last}=\lceil n(1-s_L(n))\rceil-1$:
\begin{center}\small
\begin{tabular}{ll}
$46\le n\le97$&\texttt{low63/band.py} $n\ K_{\min}\ k_{\rm last}$ \texttt{180 40}\\
$98\le n\le99$&\texttt{low63/refine.py} $n$ \texttt{12 34 180 40}\\
$n=100$&\texttt{upper100/band.py 12 33 160}\\
$101\le n\le365$&\texttt{high63/prepare.py 398}, then \texttt{high63/prepare.py 399},\\
&then \texttt{high63/verify.py 101 365}.
\end{tabular}
\end{center}
The two preparations generate the parity seeds from zero. The last
loop checks successive chart endpoints as integers in thousandths of
$K$. In the other rows each band has exactly $5N$ tests, including the
incoming displacement interval in the next expansion.

\subsection{The finer estimates in dimensions 41 to 45}\label{chart:finite}

Here the given cap suffices, and we keep both terms in
\eqref{chart:disp}. We specify the version of the analytic argument of
\cite[\S14]{Aquila} used for these dimensions. Its dimension-dependent
tests will all be performed at the actual $n$.

\paragraph{Sharpening the exit interval.}
Start on a band $s_-\le s\le s_+$ with all exits in $[1-2s_+,1)$.
For $n\le43$ use $e_\ell=fB_\ell$ and $W_2=S$. For $n=44,45$ take the
smaller mean bound in \eqref{chart:mean} whenever its test passes,
$W_2=1+(S-1)^2$, and improve the lower enclosure of the last two terms
of $\beta$ as follows. Write them as $q_2\chi^2-q_3\chi$, $q_2>0$.
Take the larger lower endpoint from direct evaluation and from
$(2q_2u-q_3)\chi-q_2u^2$ with $u$ the interval midpoint. The latter is
a lower bound by $q_2(\chi-u)^2\ge0$.
After a first displacement bound $\delta_0$ with $D_G=n$, use
\[
 n(s_--\delta_0)/(n-1)\le\mu\le ns_+/(n-1).
\]
Once \eqref{chart:radius} holds, we may also use
$D_G=\min\{n,\max(\mu,K')+\nu R\}$ with upper bounds for the arguments.

For an exit from $p_i$ write the exit point as $w/|w|$,
$w=\sum_{j\ne i}b_jp_j$, $b_j\ge0$, $\sum b_j=1$, and put
$B_0=\sum b_j^2$, $\theta=d_i$. The diagonal entries of the pair-space
projectors onto $\mathcal E,\mathcal L$ are their ranks divided by
$\binom n2$, namely $(n-3)/(n-1),2/n$. Consequently
\[
 g_e=\min\{1,\sqrt{(1-\chi^2)(n-3)/(n-1)}+\chi\sqrt{2/n}\}
 \ \ge\ \max |Z_{ij}|.
\]
Cauchy on the incident and remaining entries separately gives
\begin{align*}
 -p_i\cdot w&\le D_*=R\min\{\sqrt{\theta B_0},g_e\}-M,\\
 |w|^2&\ge L_*=M+(1-M)B_0
       -R B_0\sqrt{2(1-\theta)(1-B_0)} .
\end{align*}
For the second use $\sum b_j^4\ge B_0^3$ by Jensen with weights $b_j$.
For $u=-p_i\cdot w>0$, projecting perpendicular to the cap axis gives
$|w|^2\ge 1-s+(u+1-s)^2/s$. Thus $(-c_i)_+^2$ is bounded by
\[
 \frac{s(D_*)_+^2}{(1-s)(1+(D_*)_+)^2+s(D_*)_+^2},
 \qquad\text{and also by }\ (D_*)_+^2/L_*\quad\text{if }L_*>0 .
\]
The first expression increases in $s$ and $(D_*)_+$. Both bounds permit
the lower endpoint for $M$. Certify a proposed upper bound $t$ for
$(-c_i)_+$ by subdividing $[0,1]^2$ in $(B_0,\theta)$, accepting a box
only if one upper bound is at most $t^2$ or $D_*\le0$. Bisect alternately
in the two coordinates, at most nine times each. Failure to certify an
improvement simply retains the old bound. For an accepted $t$ round
$-t$ down to the mesh, retaining the reference window, and repeat the
concentration estimates on the proved interval. Take minima with
previous bounds. This is induction on proved bounds, not a fixed-point
assumption. Use at most 14 improvements per $\chi$ cell, stopping also
when the new left endpoint improves by at most eight grid units or the
relative decrease of $R$ is below $.0005$.

\paragraph{Fourth moments in raised Gaussian weights.}
Write $S_\xi=\sum_i\xi_i$, $K_0=\Pi Z\Pi$, $q_0=1-\rho^2/n$ and
$\kappa=\sqrt{2(n-2)q_0/(n-1)}$. Then $\|K_0\|_F^2=2q_0$ and
$\|K_0\|\le\kappa$ by trace zero on $\mathbf1^\perp$. For a group with
$s_M\le b_0\le s_+$ and displacement at most $\delta_+$ put
$\lambda_0=1-\min(s_+,b_0+\delta_+)$, $\mu_b=nb_0/(n-1)$.
Two upper bounds on $W$ on the positive orthant are
\begin{align*}
 U_1&=(\xi^TG_M\xi-\lambda_0 S_\xi^2)/2,\\
 U_2&=\tfrac12 R_+\big(A_0|\Pi\xi|^2+\tau S_\xi^2\big),\qquad
 A_0=\kappa+\rho^2/(n^2\tau),\quad \tau=1/100 ,
\end{align*}
for $R_+\ge R$. The first follows by cap projection, the second by
expanding at $\Pi\xi$ and bounding the mixed term by
$2\rho|\Pi\xi|S_\xi/n\le\rho^2|\Pi\xi|^2/(n^2\tau)+\tau S_\xi^2$.
Interpolate $e^{tW}$ linearly in $t$ at the nodes
\[
 0,1/32,\ldots,15/32,\quad 8/16,9/16,\ldots,1 .
\]
Convexity gives an upper bound. Integrate each hat against $(1-t)^3/6$
exactly, giving positive weights $\omega_t$ summing to $1/24$.
At every positive node choose either $U_1$ or $U_2$ independently
\emph{before} expanding $V^4$. Because $S_\xi^2\ge|\xi|^2$, increasing
$\mu$ to $\mu_b$ in the resulting exponent is also an upper estimate.
The resulting weight is $\exp[-(m_2|\xi|^2+a_2S_\xi^2)/2]$, with
\[
 (m_2,a_2)=
 \begin{cases}
 ((1-t)\mu_b,(1-t)(1-\mu_b)+t\lambda_0),&U_1,\\
 (\mu_b-tR_+A_0,1-\mu_b+tR_+(A_0/n-\tau)),&U_2 .
 \end{cases}
\]
In the second line take common upper bounds on $R_+,A_0$ in the original
majorant. Try this line only for group radius below $.7$ and require
$m_2>1/50$, $a_2+m_2/n>1/200$ and a successful series enclosure.
Otherwise use the first. For $m_2>0$ rescale to the regular parameter
$a_2/(m_2+a_2)$ and multiply raw degree-eight moments by
$(m_2+a_2)^{-(n+8)/2}$. When $m_2=0$ the first line has $a_2>0$;
integration in $S_\xi$ gives the raw moment of pattern $p$ exactly as
\[
 \frac{\prod_i p_i!}{(n+7)!}\,
 2^{(n+6)/2}\Gamma((n+8)/2)a_2^{-(n+8)/2}.
\]
For the zero node use $\omega_0\mathbb E_0 V^4$; add the positive-node
raw integrals of $V^4$ times their weights divided by a positive lower
bound on $F_0$. This bounds $\epsilon^{-4}\mathbb E_0\mathcal R(W)$.
The denominator replacement is justified by nonnegativity of the
whole integral, not by signs of individual graph coefficients.

\paragraph{Conditioning on two fourth-order sums.}
Use \eqref{chart:inversion} on the resulting moment functional and
retain the signs of the coefficients. We detail the ranges used to
bound its sum over Table~\ref{chart:graphs}. Put
$A_j=(j^2-3j+3)/(j(j-1))$ in this paragraph and $c_n=(n-2)/\sqrt{n(n-1)}$.
The zero-sum fourth moment inequality in the graph ranges lemma of
\cite{Aquila} is $\sum u_i^4\le A_j|u|^4$ for $j\ge9$ and $\sum u_i=0$.
We apply it only at $j=n,n-1$. On a rectangle in $(D,P_4)$ discard
inconsistent intervals by \eqref{chart:DP} and
$D\ge4/n$, $P_4\ge2/\binom n2$. Let $k_0$ bound $\|K_0\|$ by taking
the minimum of
\[
 \kappa,\quad(4-2D+P_4)^{1/4},\quad(2-P_4/2)^{1/2}
\]
with outward endpoint choices. Indeed $\|K_0\|\le\|Z\|$ and
$\|Z\|^4\le H_8$. Removing the largest absolute eigencomponent
$\lambda vv^T$ leaves squared Frobenius norm $2-\|Z\|^2$. The two
diagonal and two off-diagonal residual entries on indices $i,j$
contribute at least $2a^2+2(Z_{ij}-a)^2\ge Z_{ij}^2$ with
$a=\lambda v_i v_j$. Use \eqref{chart:DP} for the last bound.
In addition to the preceding inequalities, use the following
intersections (a $\pm$ denotes a symmetric interval about its center):
\begin{align*}
 |H_4|&\le\min\{D-P_4,1-P_4/2,(n-2)/(n-1)\},\\
 H_5&\in 2\rho^2/n\ \pm\sqrt{D-4/n}\, k_0\rho,\\
 -\rho^2&\le H_6\le(n-2)\rho^2/n,\qquad
 \rho^4/[n(n-1)]\le H_7\le\min(1,\sqrt D)\rho^2,\\
 4q_0^2/(n-1)+2\rho^4/n^2&\le H_8\le
 4q_0^2 A_{n-1}+4\kappa^2\rho^2/n+2\rho^4/n^2,\\
 |H_9|&\le\rho\sqrt{2(n-2)(D-D^2/2)/(n-1)},\\
 \rho^4/n&\le H_{10}\le k_0^2\rho^2+\rho^4/n,\qquad
 \rho^4/n\le H_{11}\le A_n\rho^4,\\
 H_{12}&\in\rho^4/n\ \pm c_n k_0\rho^3 .
\end{align*}
For the third bound on $|H_4|$, $D-P_4$ is the sum of ordered products
of distinct adjacent edge weights. At a maximum on the weight simplex
of smallest support no two supported edges are disjoint: transfer all
their mass to one of them, since the objective is affine along that
segment. A pairwise intersecting family has size at most $n-1$ (a star
or a subfamily of a triangle), so Cauchy gives the bound. For $H_6$ use
$(r_i+r_j)^2\le(n-2)(\rho^2-r_i^2-r_j^2)$; for $H_7$ use
$r_i^2\le(n-1)d_i$ and $\max d_i\le\sqrt D$. For rows 5, 10 and 12 use
$Zr_Z=K_0r_Z+(\rho^2/n)\mathbf1$, centering $d$ or $(r_i^2)_i$; the latter
centered norm is at most $c_n\rho^2$. Splitting off $\mathbf1/\sqrt n$
in the trace gives
$H_8=\operatorname{tr}K_0^4+4|K_0r_Z|^2/n+2\rho^4/n^2$; apply the
fourth moment inequality to the remaining eigenvalues. Row 9 follows
from the deleted-minor estimate and $\sum d_i^3\ge D^2/2$.

The absolute cubic sums are at most
\[
 \sqrt{2P_4},\quad \rho\sqrt{D-4/n},\quad c_n\rho^3,\quad
 \min\{\sqrt{2(4-3D+P_4)},(2q_0+3\rho^2/n)k_0\},\quad k_0\rho^2 .
\]
Use Cauchy on the entries, centered rows and centered squares,
respectively. For the trace use Cauchy on the off-diagonal part of
$Z^2$, or expand the trace as
$\operatorname{tr}K_0^3+3r_Z^TK_0r_Z/n$.
For $\epsilon\in(a,b]$ with $a>0$, intersect $[-g_e,g_e]$ with
$[-\mu/a,(2s-\mu)/a]$ to obtain $[-g_-,g_+]$ enclosing the entries.
Thus $\sum Z_{ij}^3\in[-2g_-,2g_+]$ and $P_4\le2\max(g_-,g_+)^2$.
For $a=0$ use only $g_e$. The rectangle endpoints are
\[
 \begin{array}{c|l}
 D&0,.4,.7,.9,1,1.1,1.25,1.4,1.6,1.8,2\\
 P_4&0,.15,.35,.6,.9,1.2,1.5,1.75,2 .
 \end{array}
\]
On each surviving rectangle take the positive part of an upper bound
for $-B$ times $b$ plus the positive part of the quartic upper bound
times $b^2$. Maximize this sum over the rectangles. A lower bound for
$A$ strictly above the maximum proves \eqref{chart:test} on $(a,b]$.
A chain of such intervals from $R$ down to zero suffices; the minorant
may differ between intervals. The search allows up to 12 intervals,
trying lower endpoints zero or approximately $.5,.7,.85,.95$ times
the upper one, rounded down to millionths as proposals. Each accepted
lower endpoint is the next upper endpoint.

\paragraph{Alternative cubic contraction.}
The other test uses the conditioned quartic uniformly for $0<\epsilon\le R$
and a tensor estimate of the cubic, so needs no positive cut. In pair
coordinates put $b_e=\xi_i\xi_j$ for $e=\{i,j\}$ and
$\mathcal T=q\mathbb E_1 b^{\otimes3}-\mathbb E_0 b^{\otimes3}/6$.
Project the first $3-k$ slots onto $\mathcal E$ and the last $k$ onto
$\mathcal L$, obtaining $\mathcal T_k$. With $d_k$ the dimension of
the first slot's subspace, put $\vartheta_k=\|\mathcal T_k\|_F/\sqrt{d_k}$.
Then
\[
 |B|\le\sum_{k=0}^3\binom3k\vartheta_k
       (1-\chi^2)^{(3-k)/2}\chi^k
\]
for the cubic in \eqref{chart:test}.
Indeed the Gram matrix of first-slot contractions is invariant under
permutations and so is scalar on each pair subspace by the same
three-orbital argument as \eqref{chart:orbit}. Its trace determines
the scalar; apply Cauchy in the other two slots. The test subtracts
this bound times $R$ and the quartic bound times $R^2$ from $A$.

For reproducibility one can compute $\vartheta_k^2$ as a quadratic
form on the seven degree-six patterns, with input
$6q\,m^{(1)}_p-m^{(0)}_p$, the superscripts denoting normalized
orthant moments. Choose a nonzero first-slot vector $a_0$ equal to the
alternating square on four edges for $\mathcal E$ or the difference of
two stars for $\mathcal L$. Write
$M_p(f,g)=\sum_e a_0(e)\mathbf1_{\{\operatorname{pattern}(e,f,g)=p\}}$,
where the pattern sorts the vertex multiplicities. With $s_0=n(n-1)(n-2)$
and projectors $P_2,P_3$ of the last two slots, the entry at $p,q'$
multiplied by $36s_0^2|a_0|^2$ is
\[
 \sum_{f,g,f',g'}M_p(f,g)(s_0P_2)_{ff'}M_{q'}(f',g')(s_0P_3)_{g'g}.
\]
This follows by contracting with $a_0$ and using the scalar just proved.
The scaled entry is a polynomial of degree at most 14: the four free
edges contribute at most eight labels, the two copies of $a_0$ at most
one each. Off diagonal, $s_0P_i$ has degree at most two by
$P_{\mathcal L}=F^T\Pi F/(n-2)$ and
$P_{\mathcal E}=I-P_{\mathcal L}-\mathbf1\mathbf1^T/\binom n2$.
A diagonal can cost one further degree but identifies two labels.
Counting assignments with fixed coincidences gives falling factorials.
Thus exact interpolation at $6,\ldots,20$ suffices for all
$4\cdot7^2=196$ entries; check the same polynomials at $21,\ldots,24$.
No quartic tensor table is required.

\subsection{Integer interval calculation and join for dimensions 41 to 45}
\label{chart:fixed}

Use outward fixed-point intervals with endpoints in $2^{-b}\mathbb Z$,
where $b$ is the precision in Table~\ref{chart:finitechecks}. Products
and quotients use integer floor and ceiling after scaling, square roots
use integer square root with outward rounding, and mesh endpoints and
hat weights are rational. Use
$\pi=16\arctan(1/5)-4\arctan(1/239)$ and
$\arccos c=2\arctan\sqrt{(1-c)/(1+c)}$. For the latter arctangent
reduce by reciprocation and by
$\arctan x=2\arctan(x/(1+\sqrt{1+x^2}))$ to $|x|\le1/16$.
Bound the alternating series error by the first omitted term.
For exit integrals use $S_0=\arccos c$, $S_1=1-c$ and
$S_j=((j-1)S_{j-2}-c d^{(j-1)/2})/j$ for the integral of $\sin^j$.
This recurrence follows by parts and covers both parities.

\paragraph{Regular moments and truncation.}
Here propagate $Y_m$ in \eqref{chart:ode} directly, starting at zero
and going in both directions to cover the requested arguments. Take
\[
 r_0=10^{-6}\left\lfloor10^6\cdot.9\min\{c+1/(n-1),1-c\}\right\rfloor .
\]
Advance by $r_0/2$ rounded down to millionths, stopping when the
remaining distance to the target ($.975$ or $-1/n$) is at most $r_0/4$.
Use only evaluations with $v=|a-c|/r_0\le.6$, checked also for the
raised weights. On the complex disc of radius $r_0$ replace each factor
$1+ja$ in the denominator of \eqref{chart:ode} by its positive lower
modulus $1+jc-|j|r_0$. If $T_m$ bounds the resulting reciprocal of
$A_m\sqrt{B_mB_{m-2}}$, then
\[
 M_m^+=|Y_m(c)|+m(m-1)r_0T_m M_{m-2}^+/(4\pi)
\]
bounds the disc modulus by integration, with the base constants at 0 or
1. Use geometric and inverse-square-root series for the denominator,
equate coefficients in \eqref{chart:ode}, and add
$M_m^+v^{J+1}/(1-v)$ for a degree-$J$ evaluation. This also encloses
the price $N_n/Q_n$ and its derivative by the quotient rule.

For each mean cell compute derivatives divided by factorials through
order $j_*$ both at its midpoint and on its full $a$ interval. The
zeroth-order intervals for $Q_m,N_m$ are hulls of the endpoint values
by \eqref{chart:ode}; obtain higher orders recursively from that
equation. Carry these truncated series through the integration by parts,
normalizations, graph forms and squared tensor norms. For any final
combination $f$, interval $I$ and midpoint $a_c$, evaluate
\[
 \sum_{j<j_*}\frac{f^{(j)}(a_c)}{j!}(I-a_c)^j+
 \frac{f^{(j_*)}(I)}{j_*!}(I-a_c)^{j_*}.
\]
Taylor's theorem thus bounds the remainder even after division and
cancellation. Require positive lower bounds for the normalizing integrals.

\paragraph{Concentration mesh.}
Split the $s$ band into equal cells of width at most $1/32000$. Choose
the reference on the $2/4000$ mesh by proximity of
$1-h/(n\ell)$ to the cell midpoint. For clarity the fixed-point
calculation multiplies $C,P,\Delta,k,Q$ above by $\psi_0$ throughout;
the inequalities are unchanged. Evaluate the upper bound on $\Delta$
by its midpoint value plus half the cell width times a derivative bound.
With the reference fixed the derivative of the unnormalized expression
is $\Psi_*'(s)+\psi_0 C h_0^2/(1-s)^2$. Evaluate $\Psi_*'$ by
\eqref{chart:ode} and $da/ds=-n/(n-1)$; use monotonicity for its
undifferentiated price factor.

Use the exit grid $1/4000$ from the left bound rounded down through
$c_t=.9$. On each cell enclose $h,H,\psi$ by their endpoints and the
other functions by their formulas, intersecting three times with
midpoint plus derivative times centered cell. The tail bounds from
\cite{Aquila} for $c\ge c_t$ are
\begin{align*}
 &\psi''\ge\frac{\psi(c_t)(1+c_t)}{(n-1)(1-c_t)^2},\qquad
 c_t\le H\le1,\qquad 1/n\le\ell\le1/(nc_t),\\
 &\frac{c_t^2}{n+c_t^2}\le L\le\frac1{nc_t},\quad
 0\le\kappa_1\le\frac{n-(n-2)c_t^2}{n(n+c_t^2)},\quad
 0\le\kappa_2\le(1-c_t)/n .
\end{align*}
For the normalized $P$ use the same tail lower bound as on the unit
bands. Take the minimum curvature over the proved interval, including
the tail, and check the reference hypotheses in
Section~\ref{chart:concentration}. On the 14 cells to each side of
$c_0$ use the derivative method of Section~\ref{chart:arb} with lower curvature
$\inf\psi''/\psi_0+Ch_0\max(0,\inf\ell'')$ for $P$; divide derivative
magnitudes by the square root of half this bound. Outside this window
use convexity of $P$ to take its minimum at the nearer endpoint. The
left sweep takes hulls over at most four cells and the right sweep
over at most 16, opening a block or charging the whole bound. Every
improved left cut retains the reference window. Upper displacements
are rounded outwards to billionths with an explicit endpoint comparison.

\paragraph{Minorants and subdivisions.}
Use 97 rational pairs near the tangents at $t=i/16$, $0\le i\le96$.
For $|t|\le16$ enclose $g_*(t)$ and $-g_*'(t)$ by the sums through
$j=90$ with terms $(-t)^j/(j+2)!$ and $(j+1)(-t)^j/(j+3)!$,
respectively. The absolute errors are at most $2|t|^{91}/93!$ by
geometric summation. Round the midpoint for $q$ to the nearest
$10^{-15}$ and round a lower bound on $g_*(t)+tq-10^{-12}$ down to
the same grid for $p$. To certify the rounded pair, bracket the minimum
of $G(t)=g_*(t)+qt-p$ by rational $t_0,t_1$ with slopes $-u,v$,
$u,v>0$, using the same sums (a proposed root rounded to $2^{-30}$
plus and minus $2^{-20}$). Require both endpoint values nonnegative
and
\[
 vG(t_0)+uG(t_1)-uv(t_1-t_0)\ge0.
\]
Indeed the left side divided by $u+v$ is the intersection height of
the two supporting tangents. Convexity also handles the exterior of
the bracket. This check, rather than the proximity of a pair to a
tangent, certifies its use for all real arguments.

Use equal $\chi$ cells of denominator $N_\chi$. Group consecutive
cells for common raised-weight numerators by taking the floors of
$N_\chi$ times the cuts
\[
 0,.05,.10,.125,.15,.175,.20,.225,.25,.30,.40,.60,1 .
\]
For each group take the maximum displacement $\delta_+$ and cover
$s_M$ by the grid cells of width $h$ with indices
$\lfloor(s_--\delta_+)/h\rfloor$ through $\lceil s_+/h\rceil-1$.
Share numerators over groups of $g$ consecutive mean cells aligned
from the upper end. Take $b_0$ to be the group upper endpoint capped at
$s_+$, and round $\delta_+$ upwards to $1/1600$ units in $\lambda_0$.
The following schedule gives maximum band width, $h,g$ and $j_*$,
respectively; bands do not cross a breakpoint:
\[
\begin{array}{c|cccc}
 s\text{ zone}&\text{width}&h&g&j_*\\\midrule
 {[.62,.70]}&1/50 &1/1600&4&12\\
 {[.70,.80]}&1/100&1/1600&2&10\\
 {[.80,1]}&1/200&1/3200&2&8
\end{array}
\]
For the second majorant round the group radius and the first term of
$A_0$ upwards to $10^{-8}$ units and check the direction. For a positive
lower cut in $\epsilon$ round the proposed entry caps upwards to
multiples of $1/64$ and check before intersecting with the unconditional
bounds. Node choices, minorant selection and the target margin $.002$
for possible band bisection are proposals only. The accepted inequality
uses the lower endpoint of the lead minus both costs. In the alternative
return to the tensor estimate the sign is taken after conversion of that
lower endpoint and division by a checked positive floating normalizer:
a positive result still requires a positive integer endpoint. Both
subtracted costs are nonnegative. No rounded display of a margin is
used to justify a sign.

\begin{table}[htbp]
\centering\small
\caption{Fixed-point comparison. The $K$ column is at $s=b_n/1600$.
A change of $N_\chi$ takes effect at $1600s=1344$ for $n=43$ and
$1348$ for $n=45$.}\label{chart:finitechecks}
\begin{tabular}{rrrrrrrr}
\toprule
$n$&$b_n$&$K$&bits $b$&$J$&$N_\chi$&bands&positive tests\\\midrule
41&1366&$4797/800$&440&420&60&25&35341\\
42&1372&$1197/200$&464&440&60&27&36575\\
43&1377&$9589/1600$&468&448&$60\to120$&28&43200\\
44&1382&$1199/200$&480&460&80&29&45040\\
45&1387&$1917/320$&488&468&$60\to80$&30&36356\\\bottomrule
\end{tabular}
\end{table}

\paragraph{Reproduction.}
Use a clean copy of \texttt{finite41/} with assertions enabled. The
upstream inputs in \texttt{inputs.sha256} are relative to the
\texttt{anc/} directory at the revision of \cite{Aquila}; retain their
paths. In \texttt{extended/pat/} omit previously generated tables for
41 through 45 since the generator keeps existing files. Run
\begin{quote}\small\ttfamily
python -I -S -B extended/solver/pattern\_interp.py 41 42 43 44 45\\
python -I -S -B sharpen.py
\end{quote}
The first command uses the exact base contractions at 6 through 24;
they can alternatively be generated by \texttt{pattern.py}'s
\texttt{load\_or\_make} in a fresh table directory. The second prepares
\texttt{sharp/} with only the concentration refinements for $44,45$.
For each adjacent pair $A,B$ in the rows below run
\texttt{extended/solver/verify\_ext.py} from \texttt{finite41/} for
$41$--$43$, and from \texttt{finite41/sharp/} for $44,45$, using the
following arguments with numerical substitutions (precision and order
from Table~\ref{chart:finitechecks}):
\begin{quote}\small\ttfamily
$n$ $A$/1600 $B$/1600 --zones=1 --nchi=$N_\chi$ --ref=2\\
--ncell=32000 --prec=$b$ --J=$J$ --target=0.002 --stop=1
\end{quote}
\[
\begin{array}{c|r|l}
 n&N_\chi&\multicolumn{1}{c}{\text{successive endpoints in units of }1/1600}\\\midrule
41&60&992,1056,1120,1200,1248,1288,1320,1328,1360,1366\\
42&60&992,1056,1136,1200,1240,1280,1320,1360,1372\\
43&60&992,1056,1136,1200,1240,1280,1320,1344\\
43&120&1344,1360,1368,1374,1377\\
44&80&992,1080,1160,1240,1320,1360,1368,1376,1382\\
45&60&992,1072,1152,1212,1276,1316,1348\\
45&80&1348,1364,1372,1380,1387
\end{array}
\]
This gives 139 bands and 196512 positive tests. The inputs for each
dimension are generated at that dimension, not extrapolated signs.
The left endpoint is $s_L(n)=.620$ and the right endpoints in
Table~\ref{chart:finitechecks} all have $K\le2401/400$. Thus under
(M) these intervals meet both exterior comparisons of
\cite[Intervals of radii, part (b)]{Aquila}. For $46\le n\le365$ the
tests of Section~\ref{chart:arb} reach the stated exterior endpoints.
In every case \eqref{chart:test} excludes $\epsilon>0$, while the
initial monotonicity argument treats $\epsilon=0$. This proves
Proposition~\ref{chart:prop}.

\section{A global bound from signed cap frames}\label{sig:main}

\begin{proposition}\label{sig:bounds}
For a covering by $m$ equal caps one has $m>\Psi_*(s)$ in each of
\[
 \begin{array}{r@{\qquad}l}
 n\ge400 & 6\le K<n,\\
 322\le n\le365 & 18\le K\le50,\\
 366\le n\le399 & 18\le K\le120.
 \end{array}
\]
In fact the finite calculation gives all the rectangles
$7\le K\le U$, $N\le n\le399$ in the table, as well as
$7\le K\le .15n$ for $321\le n\le399$ and
$7\le K\le .30n$ for $348\le n\le399$.
{\small
\[
\setlength{\arraycolsep}{2.7pt}
\begin{array}{c|rrrrrrrrrrrrr}
 U&8&10&12&15&18&20&24&25&30&31&40&50&120\\
 N&216&229&241&255&267&274&284&287&297&299&312&322&351
\end{array}
\]
}
\end{proposition}

The proof compares two quantities at an auxiliary threshold $t$, not at
the covering height. Write $q$ for the upper tail of a coordinate on the
sphere of radius $\sqrt n$. We will find a number $\delta_0$ on each
parameter box such that
\begin{equation}\label{sig:target}
 \delta:=m q(t)/n-1>\delta_0\ \ge\ q(t)\Psi_*(s)/n-1.
\end{equation}
The right inequality involves only the regular cone. For the left one,
we measure the spectral deficit of the frame of \emph{all} sites above
$t$. A signed test on a second sphere forces a deficit. In the other
direction, if $\delta$ is small, the active bases of the covering fan
must nearly supply a full frame. This second step uses the whole fan;
there is no claim of a simplex-by-simplex inequality here.

We call the unbounded calculation case A and the finite calculation
case B. A box has $k\le K\le u$, $n\ge N$, with $K<n$ always, $N=400$
in A and $N\ge200$, $n\le399$ in B. Its endpoints are given below.
Use the following notation throughout this section:
\[
 \begin{gathered}
 p=n-1,\quad p_0=N-1,\quad \rho=1/N,\quad
 \alpha=p/n,\quad \alpha_0=1-\rho,\\
 \lambda=K-1,\quad a=\lambda/p,\quad d=1-a,\quad \kappa=K/d.
 \end{gathered}
\]
Write $\mathbb E$ for expectation, with subscripts indicating a law or
conditioning, and $\operatorname{av}_i$ for a uniform average. We use
Pr\'ekopa's marginal theorem in its standard form: integration over a
linear fiber preserves log concavity of a nonnegative log-concave
function (including an indicator of a convex set as a factor). In
particular survival functions of log-concave densities are log concave.
For a nonnegative variable with log-concave survival $S$, $S(0)=1$,
we have $S(x+y)\le S(x)S(y)$ by concavity of $\log S$. Integration in
$x,y\ge0$ bounds its second moment by twice the squared mean.

\subsection{A spherical threshold and its tangent loss}

All coordinate densities $f_j$, even for $j=n-1,n-2$, use radius
$\sqrt n$ and ambient dimension $j$. Thus $f_j(x)$ is proportional to
$(1-x^2/n)^{(j-3)/2}$ on $|x|<\sqrt n$ and zero elsewhere. Write $q_j$
for its upper tail, $f=f_n$, $q=q_n$. If $Z$ has density $f$, set
\[
 H(x)=\mathbb E[Z\mid Z\ge x],\qquad
 L(x)=\mathbb E\left[Z-x\sqrt{\frac{n-Z^2}{n-x^2}}\;\middle|\;Z\ge x\right].
\]
Let $H^+$ be the tail mean with the density multiplied by
$\sqrt{1-Z^2/n}$ and renormalized. Writing $J=qH$, $I=qL$, direct
integration and differentiation give
\[
 J=(n-x^2)f/p,\quad I/J=1-\alpha x/H^+,\qquad
 J_q=x,\quad I_q=1/H^+.
\]
Here $q$ is used as a variable. With $h=x/\sqrt n$ the substitution
$Z/\sqrt n=(h+y)/\sqrt{1+2hy+y^2}$ gives
\[
 1/H^+(x)=\sqrt n\int_0^\infty (1+2hy+y^2)^{-(n+1)/2}\,dy.
\]
Thus $1/H^+$ is strictly decreasing and convex. Both $1/q$ and $L$
are convex in the increasing variable $H$, and $L$ decreases. Indeed
the respective slopes are $1/(J-qJ_q)$ and $(I-qI_q)/(J-qJ_q)$.
The positive denominator increases with $q$, and the second slope is
the average of $I_{qq}/J_{qq}=(1/H^+)'(x)$ on $[0,q]$ with weight
$-qJ_{qq}$ (using the running variable in the weight). The endpoint
terms at zero vanish; this negative integrand decreases as $q$ increases.

Consequently there is a unique $t>0$ with $H(t)=K L(t)$, since $H/L$
goes from $1$ to $n$ on $[0,\sqrt n)$. Subscript 0 on $H,L$ denotes
evaluation there. Put
\[
 c=1-t^2/n,\quad \theta=(na-t^2)/c,\quad \ell=c/t^2,\quad
 r_t=f(t)/q(t),\quad t_0=(k-1)/\sqrt{k+1+\rho}.
\]
Under the tilted tail at $t$ the mean is $H^+_0=t\kappa/(\kappa-1)$,
so the excess has mean $t/(\kappa-1)$ and variance between zero and
the square of this mean. Integration by parts gives
$\mathbb E[Z(Z-t)]=1-\mathbb E[Z^2]/n$ there. Substitution yields
\begin{equation}\label{sig:root}
 \frac{(\kappa-1)^2}{\kappa+1+(\kappa^2+1)/n}\le t^2
 \le\frac{(\kappa-1)^2}{\kappa+\kappa^2/n}.
\end{equation}
In particular, by substituting $\kappa=pK/(n-K)$,
\begin{align*}
 t_0^2&\le\frac{(K-1)^2}{K+1+1/n}\le t^2<na=K-d, &
 \ell&\le\frac{\kappa+1+2\kappa/n}{(\kappa-1)^2},\\
 5/6&\le\theta\le\frac{2(\kappa-1)}{\kappa+1}, &
 d/c&=1-\theta/n,\qquad c/d\le1+2/n.
\end{align*}
For the $\theta$ bounds, $(na-y)/(1-y/n)$ decreases in $y$;
at the upper endpoint of \eqref{sig:root} it is at least
$(\kappa-1)/\kappa$, and at the lower endpoint it is
$2n(\kappa-1)(n+\kappa)/[(n+\kappa-1)((n+2)\kappa+n)]$.
Also $(na-t^2)/d\le2(\kappa-1)(n+\kappa)/[\kappa(\kappa+n)+n+1]\le2$.
Since the extra tilt is decreasing on this tail, $H_0\ge H^+_0$.
Translation to the right by $y\ge0$ reduces the density above $t$ by
a factor at most $\exp(-(n-3)ty/(nc))$ by its log slope. Bounding
the mean excess this way and using $H_0=c r_t/\alpha$ gives
\begin{equation}\label{sig:haz}
 \alpha\frac{\kappa}{\kappa-1}\le\frac{c r_t}{t}
 \le\alpha\left(1+\frac{n\ell}{n-3}\right),\qquad
 H_0 L_0\ge H_b:=\frac{\alpha_0^2 k}{k+1+\rho}.
\end{equation}

Define $C$ by $C L_0=t/(\theta c)$, and let
\[
 e(x)=q(t)/q(x)-1,\qquad b(x)=e(x)+C(H_0 L(x)-L_0 H(x)).
\]
Then $(qb)'=f D$ where $D=1-C H_0/H^++C L_0 x$ vanishes at $t$.
Thus $b$ is the sum of the tangent remainders at $H_0$ of $1/q$ and
$L$ in the variable $H$, with respective weights $q(t)$ and $CH_0$;
in particular $b\ge0$. Moreover
\begin{equation}\label{sig:eb}
 e^2\le 2(1+e_+)b,\qquad
 b(x)\ge\alpha^2[t(x-t)/c]^2/2\quad(x\ge t).
\end{equation}
Indeed $D'=C L_0(1-K(1/H^+)')$ and
$D'(t)=C L_0(1+d/c)$ by differentiating the tilted mean. For $v\le t$,
$D'(v)\ge D'(t)$ by convexity; for $v\ge t$,
$D'(v)\ge(t/v)^2 D'(t)$ by scaling $y$ by $t/v$ in the differentiated
integral. Also $f(v)\le(t/v)^2 f(t)$ on the right by the log slope
and $(n-3)t^2/n\ge2$. On $[x,t]$ for $x<t$, $f(v)\le r_t q(x)$ by
increasing hazard. From \eqref{sig:haz}, $r_t\le D'(t)$ since
$1+d/c\ge2\alpha$ and
$(\kappa+1+2\kappa/n)/(1-3/n)\le2(\kappa-1)$ for $n\ge200$, $\kappa\ge6$.
So $(qb)_{qq}=D'/f\ge1/\max(q(x),q(t))$ between the two arguments.
Integrate twice to obtain the first bound. For the second integrate
$D(v)\ge(t/v)(v-t)D'(t)$ using $f(v)\ge f(x)$ on $[t,x]$ and
$f(x)/q(x)\ge\alpha x/(1-x^2/n)$. This gives the coefficient
$\alpha(1+d/c)/(2\theta)\ge\alpha^2/2$.

\subsection{The regular cone and a product law}\label{sig:reg}

Let $\varphi,Q$ be the standard normal density and upper tail. Project
the regular cone perpendicular to its first generator. On the projected
cone a standard Gaussian has positive coefficients $b_i$, $1\le i\le p$,
with density proportional to
$\exp[-d(\sum b_i^2+a(\sum b_i)^2)/2]$: the projected Gram subtracts
$a^2\mathbf1\mathbf1^T$ from the corresponding principal submatrix.
Put $V=p\sum b_i^2/(\sum b_i)^2$. Given the direction, the projected
radius $R$ has law $\chi_p$. The first coordinate must exceed
$a\sum b_i=hR$, with
\[
 h=\frac a{\sqrt{d(a+V/p)}},\qquad
 z=\frac{h}{\sqrt{1+h^2}}=\frac{\lambda}{\sqrt{p(\lambda+dV)}}.
\]
Write $f_*=\mathbb E_R\varphi(hR)=\varphi(0)(1-z^2)^{p/2}$ and
$g_*=\mathbb E_R[\varphi(hR)-hR Q(hR)]$. These are the unnormalized
first-coordinate and first-coefficient means on completing the cone.
The completion probability is $q(\sqrt n z)=\mathbb E_R Q(hR)$, and
$g_*/f_*=I(\sqrt n z)/J(\sqrt n z)$ by independence of Gaussian radius
and direction. By symmetry the Gram row sum $K$ makes the projected
average of $f_*$ equal to $K$ times that of $g_*$. The reciprocal of
the projected average completion probability is $\Psi_*(s)/n$: the
projected probability is the normalized vertex link and the completed
probability the normalized cone volume.

Tilt the direction law by $f_*$ and call this the true law in this
subsection. It is the direction law of the density
\begin{equation}\label{sig:true}
 \text{const.}\ \exp[-(d\textstyle\sum b_i^2+a(\sum b_i)^2)/2],\qquad b_i>0,
\end{equation}
since the radial multiplier $\exp(-h^2R^2/2)$ produces precisely this
change. Define functions of $V$ by $F=1/f_*$, $G_*=q(\sqrt n z)/f_*$,
$H_*=g_*/f_*$. Then $\mathbb E H_*=1/K$. At the unique $V_*$ with
$H_*(V_*)=1/K$ one has $\sqrt n z(V_*)=t$, and undoing the tilt gives
\begin{equation}\label{sig:price}
 q(t)\Psi_*(s)/n=
 \frac{\mathbb E F/F(V_*)}{\mathbb E G_*/G_*(V_*)}.
\end{equation}

For the needed curvature estimates, $G_*,H_*$ are positive constants
times $\int_0^\infty y^j(1+2zy+y^2)^{-l}\,dy$, respectively for
$(j,l)=(0,n/2),(1,(n+1)/2)$. Use the tail substitution above for the
first, and $p\int_0^\infty(z+y)(1+2zy+y^2)^{-(n+1)/2}dy=1$ for the
second. For either integral $U$, integration of the derivatives in $y$
of $y^{j+2}(1+2zy+y^2)^{-l-1}$ and $y^{j+1}(1+2zy+y^2)^{-l}$ gives
$0\le zU_{zz}/(-U_z)\le j+2$ and $-zU_z/U\le j+1$ (drop the terms
with the extra $y$ in $z+y$). Hence in $V$, since
$-z'/z=d/[2(\lambda+dV)]\le1/(2K)$, both functions increase strictly,
$0\le-U''/U'\le3/(2k)$, and $G_*'/G_*\le1/(2k)$.

In proportions $b_i/\sum b_i$, \eqref{sig:true} gives uniform simplex
measure weighted by $(\lambda+dV)^{-p/2}$, decreasing in $V$. Thus
$1\le V_*\le m_V:=\mathbb E V\le2$: use concavity of $H_*$ and the
uniform mean $2p/(p+1)$ by simplex integration. In \eqref{sig:price}
we may replace $V_*$ by $m_V$ for an upper bound, since $F$ decreases.
By Taylor's formula, bounding $G_*'$ by $G_*'(1)$,
\begin{equation}\label{sig:den}
 \mathbb E G_*/G_*(m_V)\ge1-\sigma\operatorname{Var}(V),\qquad
 \sigma=3/(8k^2).
\end{equation}
In B we also use $m_V-V_*\le\operatorname{Var}(V)/7$: indeed
$H_*'(m_V)(m_V-V_*)\le H_*(m_V)-\mathbb E H_*$, and the latter is at
most $H_*'(m_V)(3/28)e^{3/14}\operatorname{Var}(V)$ by the derivative
bound and $m_V-1\le1$, $k\ge7$. For later use substitution gives
\begin{equation}\label{sig:shape}
 t^2=\frac{\lambda^2}{\alpha(\lambda+dV_*)},\quad
 \theta=\frac{\lambda V_*}{\alpha(\lambda+V_*)},\quad
 \ell=\frac{(1-K/n)(\lambda+V_*)}{\lambda^2}.
\end{equation}

\paragraph{Comparison variables.}
Use a product law $\mathbb E_0$ with factors proportional to
$\exp(-d b_i^2/2-\lambda m_b b_i)$ for $b_i>0$, where $m_b$ is their
mean. The mean decreases continuously with the tilt (derivative minus
the variance), so this parameter exists uniquely. Write
\[
 X_i=b_i/m_b,\quad S=\mathbb E_0 X_i^2,\quad v=S-1,\quad
 w=\lambda/d,\quad \tau=\lambda m_b^2,\quad h=\overline X-1,
\]
where bars denote empirical averages. Integration by parts gives
$j M_{j-1}=m_b^2(\lambda M_j+d M_{j+1})$ for $M_j=\mathbb E_0 X_i^j$.
Thus $M_j/(j M_{j-1})$ decreases from 1 by log convexity of moments,
$M_j\le j!$, $1\le S\le2$, and $\tau=w/(w+S)\ge(k-1)/(k+1)$.
For $U_i=X_i-1$ one has $|\mathbb E_0 U_i^3|\le2$ and
$\mathbb E_0 U_i^4\le9$ by $U_i\ge-1$, $M_3\le3S$, $M_4\le4M_3$;
hence $\mathbb E_0|U_i|^3\le3$ by Cauchy. Put
\[
 Y_i=X_i^2-2S X_i+S=U_i^2-2vU_i-v,\quad
 \Delta=V-S,\qquad Y=\overline Y-S h^2=\Delta\overline X^2,
\]
where $\overline Y$ averages the $Y_i$. Completing the square gives
\begin{equation}\label{sig:norm}
 \frac{d\mathbb P}{d\mathbb P_0}=\frac{e^{-p\tau h^2/2}}{Z_0},\quad
 Z_0=\mathbb E_0 e^{-p\tau h^2/2}\ge(1+\tau v)^{-1/2}-2.25/p.
\end{equation}
For the inequality, with $g$ standard normal and $\phi$ the characteristic
function of $U_i$, $Z_0=\mathbb E_g\Re\phi(g\sqrt{\tau/p})^p$.
At argument $x$, put $a'=vx^2/2$. Then $\Re\phi\ge1-a'\ge e^{-a'}-(a')^2/2$
and $|\Im\phi|\le |x|^3/2$ by centering. Taking the real part to power
$p$ costs at most $p(a')^2/2$ relative to $e^{-pa'}$ by the slope bound
on $[-1,1]$; the vertical segment to $\phi$ inside the unit disk costs
at most $p(p-1)(\Im\phi)^2/2$ by Taylor's formula. Gaussian moments
four and six give the respective costs $.375/p$ and $1.875/p$.

\paragraph{Product moment calculation.}
Here and below finite decimals in a test are rational. The case A
boxes and inputs are as follows; columns run to the next start, the
last to infinity. The penultimate row gives lower bounds in the final test.
{\scriptsize
\[
\setlength{\arraycolsep}{1.7pt}
\begin{array}{c|rrrrrrrrrr}
 k&6&7&8&10&12&15&20&30&50&100\\ \hline
 1000m_2&2010&2120&2310&2460&2640&2870&3160&3460&3750&4006\\
 j&4&4&4&4&4&4&7&7&9&9\\
 1000\nu/\gamma&1200&1200&1200&1200&1200&1200&1200&1200&1175&1155\\ \hline
 10^7\,\text{margin}&5984&13965&3416&9490&10547&4710&4320&3233&617&199\\
 10^6 N\delta_0\ \text{(ceil.)}&309773&318965&341725&356177&377253&405187&437974&474766&508285&540239
\end{array}
\]
}
The row for $N\delta_0$ is for identification only; it is not
substituted into the proof. We use the following moment bounds:
\begin{align*}
 \text{A: }\quad &\mathbb E_0 Y_i^2\le m_2,\quad
 \mathbb E_0 Y_i^3\ge0,\quad \mathbb E_0 Y_i^4\le6500,\\
 &p\mathbb E_0 Y^2(1-2h)^2\le m_2(1-j/p);\\
 \text{B: }\quad &p\mathbb E_0 Y^2(1-2h)^2\le m_2-j/p,\\
 &p^2\mathbb E_0 Y^3(1-2h)^2\ge j_3>0,\qquad
 p^2\mathbb E_0 Y^4(1-2h)^2\le j_4.
\end{align*}
We specify the entire calculation, including how to generate the
constants for B. Set $z'=(w+S)/w^2$; $\tau X_i$ has density proportional
to $\exp(-x-z'x^2/2)$ on the positive axis. Its successive moment ratios
satisfy $R_l=l/(1+z'R_{l+1})$ by integration by parts. Start with
$R_{33}\in[0,33]$, enclose backwards by intervals, put $M_0=M_1=1$,
$S=R_2/R_1$, $M_l=M_{l-1}R_l/R_1$ for $l\ge3$. For the variance use
\[
 \mathbb E_0Y_i^2=S^2\{S[4+(R_3/R_2)(R_4/R_2-4)]-1\},
\]
using upper $S,R_4/R_2$ and lower $R_3/R_2$ for an upper bound
($R_4/R_2<4$ is checked). Compute $U_l=\mathbb E_0 U_i^l$ by the binomial
theorem with $U_0=1,U_1=0,U_2=v$. Two applications of
$A_l\mapsto A_{l+2}-2vA_{l+1}-vA_l$ give in turn
$B_l=\mathbb E_0 Y_i U_i^l$ and $Q_l=\mathbb E_0 Y_i^2 U_i^l$, setting
$B_0=0$. For $s'=1/p$ use
\begin{align*}
 A_4&=s'U_4+3(1-s')v^2,\qquad A_5=(s')^2 U_5+10s'(1-s')vU_3,\\
 A_6&=(s')^3 U_6+(s')^2(1-s')(15vU_4+10U_3^2)+15s'(1-s')(1-2s')v^3,\\
 C_3&=s'B_3+3(1-s')v B_1,\qquad
 C_4=(s')^2 B_4+s'(1-s')(4B_1 U_3+6B_2v),\\
 D_2&=s'Q_2+(1-s')(Q_0 v+2B_1^2),\\
 D_*&=-2SB_2+S^2 A_4-4(Q_1-2S C_3+S^2 A_5)+4(D_2-2S C_4+S^2 A_6).
\end{align*}
Indeed the first six quantities are $p^2$ times the expectations of
$h^4,h^5,h^6,\overline Y h^3,\overline Y h^4,\overline Y^2 h^2$,
respectively: expand by equal indices, omitting singleton indices by
centering. Hence $p\mathbb E_0Y^2(1-2h)^2=Q_0+s'D_*$. Also in A,
$p^3\mathbb E_0h^6\le721/p^2+175/p+15<16$ since $U_6\le1+M_6$.

For a mesh $g$ and range $[l,r']$, use cells $[i,i+1]/g$ from
$\lfloor gl\rfloor$ through $\lfloor gr'\rfloor$; one may omit the last
if $gr'$ is an integer and it is already covered. Put
$w_1=p_0(u-1)/(N-u)$ for finite $u$, infinity otherwise.
\begin{itemize}
\item In A use $g=40000$ on $[(w_1+1)/w_1^2,.28]$ (left endpoint zero
for infinity), since $5\le w\le w_1$. Check the variance bound and the
third and fourth moments, expanding $Y_i^l$ directly as
$\sum_{h'=0}^l\sum_{j'=0}^{h'}\binom l{h'}\binom{h'}{j'}
 S^{l-j'}(-2)^{h'-j'} M_{h'+j'}$ in expectation.
Check $D_*\le-j Q_0$ on cells with $i/g\le(k+1)/(k-1)^2$ using
$s'\in[0,1/399]$. These tests share 11200 cells.
\item In B put $w_0=398(k-1)/(399-k)$, so $w_0\le w\le w_1$.
Start $[s_0,s_1]=[1,2]$. Three times form cells with $g=60000$ on
$[(w_1+s_0)/w_1^2,(w_0+s_1)/w_0^2]$, replacing $[s_0,s_1]$ by the
hull of the $S$ intervals intersected with $[1,2]$. On the final pass
use as $m_2$ the largest variance upper bound and as $j$ the least
lower bound on $-D_*$, with $s'\in[0,1/199]$. Round these quantities
and $s_0,s_1$ outwards in millionths.

Use the resulting $z'$ range with $g=10000$ for the higher moments.
With formal indeterminates $X,Z$ let
\[
 A(X,Z)=\sum_{\substack{a'\le4,\ 2a'+b'\le10\\a'+b'\ge2}}
 \mathbb E_0(Y_i^{a'} U_i^{b'})\frac{X^{a'}Z^{b'}}{a'!b'!},
\]
using the same recursion from moments through ten. For $a'+b'\ge3$
within these limits compute $p^2\mathbb E_0\overline Y^{a'}h^{b'}$ as
\[
 a'!b'!\sum_{l=1}^{\lfloor(a'+b')/2\rfloor}
 (s')^{a'+b'-2-l}\frac{\prod_{j'=0}^{l-1}(1-j's')}{l!}
 [X^{a'} Z^{b'}] A(X,Z)^l,
\]
by expanding $(1+A(s'X,s'Z))^p$ and using independence. Use
$s'\in[1/398,1/199]$ and expand $(\overline Y-S h^2)^m(1-2h)^2$ for
$m=3,4$. Take the least lower bound $j_3$ for the scaled cubic and the
largest upper bound $j_4$ for the scaled quartic, rounding outwards in
hundredths.
\end{itemize}

\paragraph{A conditional radial estimate.}
Given $V$ under \eqref{sig:true}, $\overline X=R\chi_p/\sqrt p$ by
radial integration, where $R^2=(w+S)/(w+V)$ lies in $[1/p,7/6]$ in A,
$[1/p,8/7]$ in B. In B allow $P(y)=1-Ay+B y^2$ with $A>0$,
$B\ge4A^2/3$, or $P=1$; in A take $P=1$. Write
$P_m(\Delta)=\min_{u\le\Delta}P(u)$. For the nonconstant polynomial
this is $P(\min(\Delta,A/(2B)))$: it equals $P(\Delta)$ for negative
$\Delta$, and $\min_{0\le z\le1}P(z\Delta)$ for nonnegative $\Delta$.
Then
\begin{equation}\label{sig:radial}
 \mathbb E[\overline X^4(1-2h)^2 P(Y)e^{p\tau h^2/2}\mid V]
 \ge P_m(\Delta)\frac{e^{-b_*/p}}{\sqrt{1-\tau/2}},
\end{equation}
where $b_*=15$, or $12$ in B for $P=1$. In A the same bound with
$b_*=49$ holds on replacing $\overline X^4(1-2h)^2$ by $\overline X^6$.

Here are details to control the tails and the polynomial weight.
For $y=\chi_p-\sqrt p$ the density at zero is at least
$e^{-1/(6p)}/\sqrt\pi>.56$ by Stirling's upper bound for $\Gamma(p/2)$
with log remainder $1/(6p)$ (also from the integral in
\cite[Theorem~2.1]{Murawski} using $\arctan x\le x$). Its log relative
to zero is $(p-1)\log(1+y/\sqrt p)-\sqrt p\,y-y^2/2$, at least $-1.1$
on $[-1,0]$ by $\log(1-z)\ge-z-z^2/[2(1-z)]$. For $R\le.8$ in A,
$R\le.7$ in B, use just this interval: $\overline X\le1$, and $R<1$ implies $\Delta>0$,
so $Y=\Delta\overline X^2\le\Delta$ and $P(Y)\ge P_m(\Delta)$.
After removing $P_m$ the integral is bounded below by
$.08 R^6 e^{p\tau(1-R)^2/2}$ in A, $.1 R^6 e^{p\tau(1-R)^2/2}$ in B,
using $.56e^{-1.1}(1-1/\sqrt p)^6$. Both exceed 2: the expression
decreases in $R$ since $p\tau R(1-R)\ge6$ by the endpoint values, and
it suffices to substitute the upper endpoint and the least $p,\tau$.

Otherwise set $H=|R-1|$, $z=y^2/p$. Integrate on $|y|<\sqrt p$ and
replace the two integrands at $\pm y$ by their geometric mean.
Relative to $e^{-y^2+\tau y^2/2}$ extract
$e^{p\tau H^2/2-1/(6p)}/\sqrt\pi$. The remaining factors for
\eqref{sig:radial} apart from $P$ are
\[
 e^{\tau(R^2-1)y^2/2},\quad e^{y^2/2}(1-z)^{(p+3)/2},\quad
 R^4\big|(3-2R)^2-4R^2z\big|.
\]
The first is at least $1-Hy^2$. The second (extended by zero) is at
least $1-(1.5y^2+\eta y^4)/p$ with $\eta=.51,.514$ in A,B respectively:
use the log bound through $z=1/2$ and a nonpositive lower bound beyond.
For the third, $R^4(3-2R)^2\ge1-7H^2$, since for $u'=R-1$ the difference
is $(u')^2[(2(u')^2+3u')^2-4u'+1]\ge0$ in this range.
For the polynomial set $x=\Delta R^2$. Then $x-\Delta=-\Delta^2/(w+V)\le0$, so $P(x)\ge P_m(\Delta)$
for either sign of $\Delta$. Writing
$P(t')$ as the squared norm of $(1-At'/2,\sqrt{B-A^2/4}\,t')$, Cauchy
at $x(1\pm\sqrt z)^2$ bounds the geometric mean below by
\[
 1-Ax(1+z)+Bx^2(1-z)^2\ge P(x)(1-3z),
\]
since $3-4Ax+Bx^2\ge0$. For $3z\le1$ this is at least
$P_m(\Delta)(1-3z)$; for $3z>1$ that lower bound holds by positivity
of the geometric mean itself.

The reference Gaussian has variance $1/(2-\tau)\le1$. Nonnegative
factors bounded below by one minus nonnegative errors cost at most the
sum of the errors. For $H\le H_b'$ in the following table the normalized
integral after removing $P_m$ is therefore at least $1-H-7H^2-b/p$,
using $1.5+3\eta+4\sup R^6$ and adding 3 for nonconstant $P$.
\[
\begin{array}{c|rrrrr}
 &H_b'&b&b'&D&b_*\\ \hline
 \mathrm A&.2&11.2&11.4&2.04&15\\
 \mathrm B,\ P=1&.15&9.1&9.4&1.55&12\\
 \mathrm B,\ P\ne1&.15&12.1&12.5&1.59&15
\end{array}
\]
Its log is at least $-b'/p-D(H+7H^2)$ by the value at zero and the
largest slope in $H+7H^2$. For explicit checks put $(p_b,T_b)=(399,5/7)$
or $(199,3/4)$ respectively. Then $-p_b\log(1-b/p_b)<b'$,
$(1-H_b'-7(H_b')^2-b/p_b)^{-1}<D$, and
$b'+1/6+D^2/[2(T_b-14D/p_b)]<b_*$. Completing the square proves
\eqref{sig:radial}. For $.7\le R\le.85$ in B instead extract
$R^4(3-2R)^2\ge.7^4\cdot1.6^2$; the remaining polynomial loss is at most
$4z$ since $4R^2/(3-2R)^2\le4$. Already
$.7^4\cdot1.6^2(.7-12.1/199)e^{199\cdot.75\cdot.15^2/2}>1$.
For the sixth power in A the last factor becomes $R^6\ge e^{-6.70H}$
and the middle exponent $(p+5)/2$, costing $(2.5y^2+.51y^4)/p$.
Use $\log(1-H-4.03/p)\ge-4.1/p-1.27H$ by the same slope check;
$4.1+1/6+7.97^2/(2T_b)<49$.

\paragraph{The price in A.}
Put $T_k=(k-1)/(k+1)$ and
\[
 B_0=[(1+T_k)(1-T_k/2)]^{-1/2}-5.4\sqrt2/p_0,\qquad
 W=\frac{m_2(1-j/p_0)}{(1-15/p_0)B_0}.
\]
By \eqref{sig:norm}, $Z_0/\sqrt{1-\tau/2}\ge B_0$ since
$(1+\tau)(1-\tau/2)$ decreases for $\tau\ge1/2$; we have deliberately
weakened $2.25$ to $5.4$. Changing measure in the weighted second moment
and using \eqref{sig:radial} gives $p\mathbb E\Delta^2\le W$ since
$j\le15$ and $e^{-15/p}\ge1-15/p$. Also $e^{-49/p_0}B_0>.8$, so
\[
 p\mathbb E(-\Delta)_+^3\le C_3^*:=
 \frac{\left[(\sqrt{m_2(3m_2^2+6500/p_0)}/2)^{1/3}
       +2\cdot16^{1/3}/\sqrt{p_0}\right]^3}{.8\sqrt{p_0}}.
\]
Indeed the sixth-power estimate applies to $(-Y)_+^3$ under the product
law. Use Minkowski on $(-\overline Y+Sh^2)_+$ and
$\mathbb E_0(-\overline Y)_+^3\le\mathbb E_0|\overline Y|^3/2$
by the cubic sign. Cauchy and independence bound the absolute third
moment by $\sqrt{m_2(3m_2^2+6500/p)}/p^{3/2}$.

For $A'=\lambda/(\lambda+dV)$, $B'=\lambda/(\lambda+V)$,
$-F'/F=A'B'/2$. With $z'=\sqrt{A'B'}$,
\[
 4F''/F=(A'B')^2+2A'B'(2-A'-B')/V\le (z')^2(2-z')^2\le1.
\]
Expand at $m_V$. To the right the normalized second derivative is at most
$1/4$; to the left at distance $y$ it is at most $e^{y/2}/4$. For
$0\le y\le1$, $e^{y/2}-1-y/2\le.125y^2+.024 y^3$ by its series.
Thus with $A_2=\mathbb E\Delta^2$, $D=|m_V-S|$,
\[
 \mathbb E F/F(m_V)\le1+.125(A_2-D^2)+.024(C_3^*/p+3D A_2).
\]
Indeed the derivative of $\mathbb E(u'-V)_+^3$ is bounded by $3A_2$
between $S$ and $m_V$. Use $.072 D A_2-.125D^2\le2(.072)^2 A_2^2$.
With \eqref{sig:den} this proves the right half of \eqref{sig:target} for
\begin{equation}\label{sig:da}
 \delta_0=\frac{.125W+.024 C_3^*+2(.072)^2 W^2/p_0+\sigma W}{p_0-\sigma W}.
\end{equation}

\paragraph{The price in B.}
Put $\tau_0=w_0/(w_0+s_1)$, $\tau_1=w_1/(w_1+s_0)$ and
\[
 B_0=[(1+\tau_1(s_1-1))(1-\tau_0/2)]^{-1/2}-2.25\sqrt2/p_0,
 \qquad W=\frac{m_2-j/p_0}{(1-12/p_0)B_0}.
\]
As before $p\mathbb E\Delta^2\le W$ (check $j<12m_2$). In particular
\begin{equation}\label{sig:v0}
 V_*\ge v_0:=s_0-\sqrt{W/p_0}-W/(7p_0)>1.45
\end{equation}
by the bound on $m_V-V_*$ and Cauchy; the numerical test is included
below. For the weighted estimate put $x=1/(w+V)$, $y=1/(\lambda+V)$,
$D=x+y$, $E=x^2+y^2$, $I=x^3+y^3$, $g=-F'/F=1/[2(1+V/w)(1+V/\lambda)]$.
Differentiation gives
\begin{align*}
 F''/F&=g(g+D),\qquad -F'''/F=g(g^2+3gD+D^2+E),\\
 F^{(4)}/F&=g\{g^3+6g^2D+g(7D^2+4E)+D^3+3DE+2I\}.
\end{align*}
At $S$, enclose $J_*=F''/(2F)$ and $A=-F'''/(6FJ_*)$ by
$[J_0,J_1]$ and $[A_0,A_1]$, using separate endpoint bounds on $g,x,y$
from $[w_0,w_1],[k-1,u-1],[s_0,s_1]$ in these positive expressions.
For $i=0,\ldots,11$, let $l=i/12$, $r'=(i+1)/12$. Evaluate the fourth
ratio with upper inputs $g,x,y$ at $V=(1-r')s_0+r'$, multiply by
$e^{r'/2}((1-l)^4-(1-r')^4)/24$ and sum to obtain $R_4$.
Indeed along this fraction of the displacement from $S$ to $V\ge1$ the
argument is at least $(1-r')s_0+r'$ and $F/F(S)\le e^{r'/2}$.
The integral Taylor remainder divided by $F(S)$ is thus at most
$R_4\Delta^4$. Set $B=\max(R_4/J_0,4A_1^2/3)$, $P(y)=1-Ay+By^2$.
We get
\[
 F(V)/F(S)\le1-g(S)\Delta+J_*\Delta^2 P_m(\Delta).
\]
Taylor gives this with $P(\Delta)$; for $\Delta>0$ the second divided
difference decreases with $\Delta$ by $F'''<0$ and the integral formula,
so one can minimize over all smaller displacements.
For $\Delta<0$ we use $P(\Delta)$ itself, not the minimum over the
segment, since the divided difference goes the other way there.
Explicitly the transfer for the weighted bound is
\begin{align*}
 m_2-(j+A_0j_3-Bj_4)/p
 &\ge p\mathbb E_0 Y^2(1-2h)^2P(Y)\\
 &=p Z_0\mathbb E[\Delta^2\overline X^4(1-2h)^2P(Y)e^{p\tau h^2/2}]\\
 &\ge pB_0(1-15/p)\mathbb E[\Delta^2P_m(\Delta)].
\end{align*} With $j'=j+A_0 j_3-B j_4$ the moment bounds and
$j'<15m_2$ give
\[
 p\mathbb E\Delta^2 P_m(\Delta)\le W_1:=
 \frac{m_2-j'/p_0}{(1-15/p_0)B_0}.
\]
Put $L_1=J_1W_1$ and $L_b=e^{-1/2}g_2^2/2$, with $g_2$ evaluated at
$V=2,w=w_0,\lambda=k-1$. For $D'=|m_V-S|\le1$ we have
$F(S)/F(m_V)\le e^{D'/2}\le1+.65D'$, and the excess of $F(m_V)$ over
its tangent approximation at $S$ is at least $L_b(D')^2 F(m_V)$, since
$F''/F\ge g_2^2$ on this segment. Thus
$\mathbb E F/F(m_V)\le1+L_1/p+(.65L_1)^2/(4L_b p^2)$ by completing
the square. In B take
\begin{equation}\label{sig:db}
 \delta_0=\frac{L_1+(.65L_1)^2/(4L_b p_0)+\sigma W}{p_0-\sigma W},
\end{equation}
which proves the regular bound by \eqref{sig:den}.

\subsection{The covering budget}

Remove repetitions, which can only decrease $m$. The hull of the sites
contains the ball of radius $\sqrt{K/n}$ by the support criterion.
Use a compatible pulling triangulation of its boundary without new
vertices and cone from zero. On each full cone $\mathcal C$ write $B$
for the matrix of its $n$ unit generators $P_i$, $G=B^TB$, and
$z=B^{-T}\mathbf1$. The supporting plane has positive height, so $B$
is invertible and $|z|^2\le n/K$; equivalently we have the signed
condition (M). Sample the cone by angular volume, then $X$ uniformly
on its slice of radius $\sqrt n$, so the unconditional $X$ is uniform.
Write $X=B A$, $Z_i=P_i\cdot X$.

For a fixed site, the incident cones project along its line to a tiling
of its orthogonal complement up to boundaries: every transverse vector
plus a sufficiently large positive multiple of the site is in its star,
and interior overlap of projected cones would lift to interior overlap
for all sufficiently large multiples. On each projected cone the other
coefficients are linear in the transverse vector $y$ and nonnegative.
Hence membership in the original cone requires just $Z_i\ge T_i(y)$
for a homogeneous linear threshold there. At a fixed transverse direction
write $x_i$ for the corresponding exit on the sphere, i.e.
$x_i/\sqrt{n-x_i^2}=T_i(y/|y|)$. Thus conditionally on the cone and the
transverse direction $Z_i$ has density $f$ above $x_i$, normalized by
$q(x_i)$, and
\[
 A_i=Z_i-x_i\sqrt{(n-Z_i^2)/(n-x_i^2)}.
\]
In particular the conditional means are $H(x_i),L(x_i)$. Integrating
out $Z_i$ cancels $q(x_i)$ in $1+e(x_i)$, and summing over projected
cones counts each site once. Therefore $\mathbb E\operatorname{av}_i e(x_i)=\delta$.

Set $m_{\mathcal C}=\mathbb E_{\mathcal C} X$,
$H_i=P_i\cdot m_{\mathcal C}$ and $L_i=\mathbb E_{\mathcal C} A_i$.
Then $H_i L_i\le1/\alpha$. Indeed, multiplying $X$ by an independent
$\chi_n/\sqrt n$ gives the Gaussian cone law. In that law the density
at zero of the nonnegative coefficient $A_i$ equals the conditional
mean of $Z_i$: at fixed transverse vector both unnormalized expressions
are $\varphi(T_i(y))$. Its survival is log concave and starts at one,
so lies below the exponential with that initial hazard. The product
of the two Gaussian means is thus at most 1. Rescale using
$\mathbb E\chi_n\ge\sqrt{n-1}$, which follows from
$\mathbb E\chi_n\,\mathbb E\chi_{n-1}=n-1$ and Jensen.

Define
\begin{align*}
 D_{\mathcal C}&=|m_{\mathcal C}-H_0z|^2+H_0^2(n/K-|z|^2),\qquad
 D'=C\mathbb E D_{\mathcal C}/n,\\
 Z_{\mathcal C}&=\mathbb E_{\mathcal C}\operatorname{av}_i b(x_i),\quad
 \mu=\mathbb E Z_{\mathcal C},\quad
 \beta=(2-1/(\alpha_0 H_b))^{-1}.
\end{align*}
Then
\begin{equation}\label{sig:budget}
 0\le\mu/\beta+D'\le\delta.
\end{equation}
Indeed $H_iL_i/(H_0L_0)\le1/(\alpha_0H_b)=2-1/\beta$.
If $H_i\le H_0$, convexity and decrease of $L$ give $L_i\ge L_0$.
Otherwise the product $(H_i-H_0)(L_i-L_0)$ is positive only when both
means exceed their reference values, in which case
$H_i-H_0\le(1-1/\beta)H_0$ and $L_i-L_0$ is at most the expected
$L$-tangent remainder by the negative slope. Thus
$C(H_i-H_0)(L_i-L_0)\le(1-1/\beta)\mathbb E_{\mathcal C} b(x_i)$.
Subtract this cross term from the expected loss and average. Using
$\sum H_i L_i=|m_{\mathcal C}|^2$ and $\sum L_i=m_{\mathcal C}\cdot z$
gives exactly $\delta-D'$ on the left of the resulting lower bound.

For the contradiction assume $\delta\le\delta_0$ and put
$\mu_0=\beta\delta_0$. Both $\mu_0,\delta_0$ are below $.0015$ in A,
$.002$ in B. By \eqref{sig:eb} and Cauchy,
$e_0=\mathbb E\operatorname{av}_i |e(x_i)|$ satisfies
$e_0^2\le2\mu(1+(\delta+e_0)/2)$. The expected fraction of the active
rays missed by $Z_i\ge t$ equals $\mathbb E\operatorname{av}_i(-e(x_i))_+$
by nesting on each fiber, hence is $(e_0-\delta)/2\le m_0-\delta/2$ with
\begin{equation}\label{sig:miss}
 m_0=\begin{cases}
 .72\sqrt{\mu_0}&\text{in A},\\
 (\mu_0+\sqrt{\mu_0^2+8\mu_0(1+\delta_0/2)})/4&\text{in B}.
 \end{cases}
\end{equation}
This follows by substitution in A and the quadratic formula in B.

\subsection{A signed test on two spheres}

For all sites together put
\[
 M(X)=\sum_{P_i\cdot X\ge t}P_iP_i^T,\qquad
 \mathcal F=\frac1n\mathbb E\operatorname{tr}(d\mathrm{Id}-M(X))_+.
\]
The positive part acts on eigenvalues. We will prove
\begin{equation}\label{sig:fl}
 \mathcal F/d\ge B_f(1+\delta)-P_f\delta.
\end{equation}
Only the sign $\delta\ge0$ and the list of sites are needed here.
The frame parameters $b,P_0,a_0$ (unrelated to the loss $b(x)$) are
selected by the last band start not exceeding the box start $k$:
{\small
\[
\setlength{\arraycolsep}{3pt}\begin{array}{c|rrr|rr@{\qquad}c|rrr}
 \mathrm A&b&P_0&a_0&i\text{ range}&10^7 B_f&\mathrm B&b&P_0&a_0\\ \hline
 6 &2.50&.43&.170&70\text{--}140&645251&7 &2.55&.46&.178\\
 8 &2.45&.43&.170&34\text{--}92 &606596&9 &2.42&.45&.180\\
 15&2.35&.43&.170&15\text{--}41 &584550&13&2.33&.45&.184\\
 30&2.26&.43&.185&8\text{--}18  &579259&20&2.22&.45&.187\\
 50&2.20&.44&.185&0\text{--}10  &567322&32&2.18&.45&.190
\end{array}
\]
}

\paragraph{The pair bound.}
For unit directional coordinates $A,B'$ of a uniform vector on the
radius-$\sqrt n$ sphere in $p$ dimensions choose $b_0$ with
$\Pr(|A|\ge b_0)=P_0$ and let $\sigma(A)=\mathbf1_{|A|\ge b_0}-P_0$.
For $u'>0$ we have
\begin{align*}
 \mathbb E\sigma(A)\mathbf1_{B'\ge u'}&\ge-D_p u' f_p(u'),
 &D_p&=b_0 f_{p-1}(b_0)/(p-3),\\
 \mathbb E\sigma(A)\mathbf1_{A\ge u'}&=C_p(u'),
 &C_p(u')&=\min\{(1-P_0)q_p(u'),P_0(1/2-q_p(u'))\}.
\end{align*}
For the first, symmetry replaces the indicator by half its two-sided
version. Conditional on the radius in a plane containing the two
directions, the angle modulo $\pi$ is uniform. Each event is a centered
interval on this circle, possibly empty. Their intersection is smallest
for perpendicular directions: then either the intervals or their
complements are disjoint. In that case, with $v=1-y^2/n$, write
\[
 R(y)=\mathbb E[\sigma(A)\mid B'=y]=1-P_0-2\int_0^{b_0/\sqrt v} f_{p-1},
 \qquad S(y)=(y f_p(y))'/f_p(y).
\]
Here $S=1-(p-3)y^2/(n-y^2)$ decreases on the positive half, and
$R'/S'=b_0\sqrt v f_{p-1}(b_0/\sqrt v)/(p-3)\le D_p$.
So $R-D_pS$ increases and has zero integral against $f_p$ on that
half; its upper tail integral is nonnegative. Integrating $Sf_p$ gives
the claim, and the diagonal follows by nesting. For $j=p,p-1$,
\[
 \sup_{y>0} y f_j(y)\le\sqrt{n/(j-3)}/\sqrt{2\pi\mathrm e}\le D_b,
 \qquad D_b=.244\ \text{in A},\quad .246\ \text{in B},
\]
since $f_j(0)/\varphi(0)=\mathbb E\chi_{j-1}/\sqrt n\le1$ and
$\log(1-z)\le-z$. Thus $D_p\le D_b/(n-4)$.

\paragraph{Conditioning and clipping.}
Take $Y$ uniform unit, $V$ conditionally uniform of length $\sqrt n$
in $Y^\perp$, and set $B_2=b^2$, $h=\sqrt{t^2+B_2 c}$,
$\lambda'=t/h$, $\eta=b\sqrt c/h$. Then
$X=\lambda'\sqrt n Y+\eta V$ is uniform. In this construction write
\[
 \begin{gathered}
 x_i=\sqrt n P_i\cdot Y,\quad l_i=\sqrt{1-x_i^2/n},\quad
 a_i=(P_i-x_iY/\sqrt n)/l_i,\\
 w_i=l_i^2/d,\quad B_i=a_i\cdot V,\quad u_i=\frac{t-\lambda'x_i}{\eta l_i}.
 \end{gathered}
\]
Poles are null. The two frames at $\sqrt nY$ and $X$, divided by $d$
and compressed to $Y^\perp$, are
$N_Y=\sum_{x_i\ge t}w_i a_i a_i^T$ and
$A_Y=\sum_{B_i\ge u_i}w_i a_i a_i^T$. Let $J=\{i:t\le x_i<h\}$.
Project by $\Pi$ off the span of $a_i$ for $x_i\ge h$, precisely
$u_i\le0$. On its range let $T$ act on an eigenvalue $z$ of
$\Pi N_Y\Pi$ by $\max(1,z)^{-1/2}$, and put $T=0$ on the complement.
Then $0\le T\le\mathrm{Id}$ and $TN_Y T\le\mathrm{Id}$. Writing
$v_i=|Ta_i|^2$ gives the exact clipping cost
\[
 L_Y=\sum_J w_i(1-v_i)=\sum_J w_i-\operatorname{rank}\Pi+
 \operatorname{tr}(\mathrm{Id}_\Pi-\Pi N_Y\Pi|_\Pi)_+.
\]
The last trace is bounded by the uncompressed deficit by the variational
formula $\operatorname{tr}D_+=\max_{0\le P\le\mathrm{Id}}\operatorname{tr}(PD)$.
Use $\operatorname{rank}\Pi\ge p-\#\{x_i\ge h\}$, charging just one for
each deleted site.

More precisely, condition on $x_i\ge t$ and put $R=(x_i^2-t^2)/c$.
The survival is at most $e^{-\lambda_b y}$ at $y\ge0$, where
$\lambda_b=(1-3\rho)/2$, since its density is proportional to
$(1-y/n)^{(n-3)/2}/\sqrt{t^2+cy}$ on $(0,n)$, a decreasing tilt of
this exponential. Integration of $[x(1-x^2/n)f(x)]'=(1-x^2)f(x)$ gives
$\mathbb E[x_i^2\mid x_i\ge t]=1+t c r_t$. Hence
\[
 \mathbb E R=1-\alpha t^2/c+t r_t\ge1+\alpha t^2/[c(\kappa-1)],
 \qquad \theta-\mathbb E R\le3/n.
\]
For the latter use $t^2/[c(\kappa-1)]=1-\theta/n-\theta/(\kappa-1)$
and $\theta\le2(\kappa-1)/(\kappa+1)$. Take $\theta_b=5/6$ in A,
$1$ in B by \eqref{sig:v0} and \eqref{sig:shape}. On $J$,
$w_i-1=(c/d)(\theta-R)/n$. Adding back the deleted tail costs at most
$\mathbb E[(R-\theta)\mathbf1_{R\ge B_2}]\le(B_2-\theta_b+1/\lambda_b)e_b$
where $e_b=e^{-\lambda_b B_2}$. Consequently
\begin{equation}\label{sig:clip}
 \frac{\mathbb E L_Y}n\le\frac{\mathcal F}d+\delta+\frac{1+\delta}n L_c,
 \quad L_c=1+(1+2\rho)[3\rho+(B_2-\theta_b+1/\lambda_b)e_b].
\end{equation}

Pair $A_Y-\mathrm{Id}$ with
$S_Y=\sum_J w_i\sigma(B_i)T a_i a_i^TT$, centered given $Y$ and
between $-P_0\mathrm{Id}$ and $(1-P_0)\mathrm{Id}$. The resulting
$\mathbb E\operatorname{tr}((A_Y-\mathrm{Id})S_Y)/n$ lies between
\begin{align*}
 &\frac1n\mathbb E\sum_J w_i^2 C_p(u_i)v_i^2
    -\frac{D_p}n\mathbb E\sum_{u_i>0}w_i u_i f_p(u_i),\\
 &\frac{\mathcal F}d+(1-P_0)(\mathbb E\operatorname{tr} A_Y/n-p/n).
\end{align*}
For the first bound expand the pairing: the coefficients involve squares
$(a_j^TTa_i)^2$; the nonpositive thresholds vanish, the diagonal uses
$a_i^TTa_i\ge v_i$, and $\sum_J w_i(a_j^TTa_i)^2\le1$ for each $j$.
The second uses the two spectral bounds on $S_Y$ separately on the
positive and negative parts, then compression.

\paragraph{Signed intensities.}
Given $Z=P_i\cdot X$, the reverse law is
$x_i=\lambda' Z+\eta\sqrt{1-Z^2/n}\,W$ with $W$ of density $f_p$, by
rotation invariance. Thus $\mathbb E W^2=n/p$ and the same tail second
moment as above gives
\begin{align*}
 \mathbb E\operatorname{tr}A_Y/n-p/n
 &=\alpha\delta+\frac{1+\delta}{nd}
   [K-1-(1-\eta^2/\alpha)t c r_t],\\
 \frac1n\mathbb E\sum_i w_i u_i f_p(u_i)
 &=\frac{(1+\delta)r_t t\eta^2}{d}
  [1-(\lambda')^2 t^2/n+(2(\lambda')^2-\eta^2)c/p].
\end{align*}
Indeed the conditional density of $Z$ at $t$ given $x_i$ is
$f_p(u_i)/(\eta l_i)$; multiply it by $(t-\lambda'x_i)(1-x_i^2/n)/d$
and reverse conditioning, using the vanishing odd moments of $W$.
Deleting $u_i\le0$ from this signed sum costs at most
$D_b(1+\delta)(c/d)e_b$ after division by $n$, by the tail estimate.

For each cell $[L,R]$ of $\ell$ put $H_f=1/(1+B_2L)$. In A let $k_f$
be the frame band start and $W_f=1-2\rho-2/(k_f+1)$, in B put
$W_f=(k-1)/(k+1)$. Both bound $t^2/[c(\kappa-1)]$ from below by
\eqref{sig:shape}, and this ratio is at most one. In A take
$[L,R]=[i,i+1]/500$ with the inclusive indices in the frame table;
these cover by $\kappa-1=n(K-1)/(n-K)$ and the two ratio bounds.
In B use mesh 1500 on
\begin{equation}\label{sig:ell}
 \left[(1-u/N)\frac{u-1+v_0}{(u-1)^2},\quad
       (1-k/399)\frac{k+1}{(k-1)^2}\right]
\end{equation}
by \eqref{sig:shape}. Define
\begin{align*}
 T_f&=(1+2\rho)[2+B_2 H_f-(H_f-\rho)W_f],\\
 C_f&=\frac{D_b(1+2\rho)}{1-4\rho}
 \left[B_2 H_f\left(1+\frac{L}{1-3\rho}\right)
 (1+B_2\rho+2/p_0)+D_b e_b\right].
\end{align*}
The trace excess is at most $\delta+(1+\delta)T_f/n$, and the pair
error at most $(1+\delta)C_f/n$. In fact $\eta^2<\alpha$ here and
$K-1=\alpha(t^2+\theta c)$. By \eqref{sig:haz} the first square bracket
above divided by $c$ is at most
$2+B_2(\lambda')^2-((\lambda')^2-1/n)W_f$; replace $(\lambda')^2$ by
$H_f$ since $B_2>W_f$. For the second use its bracket at most
$c(1+B_2/n+2/p)$ and the decrease of
$(1+n\ell/(n-3))/(1+B_2\ell)$.

\paragraph{A positive diagonal after clipping.}
With $z=(x_i^2-t^2)/(B_2 c)$ on $J$, write $f_z=1-B_2 z/n$. Then
\[
 w_i=(c/d)f_z,\qquad u_i=U(\ell,z)/\sqrt{f_z},\qquad
 U(\ell,z)=\frac{b(1-z)}{\sqrt{1+B_2\ell}+\sqrt{1+B_2\ell z}}.
\]
Here $0\le u_i\le b/2$ since $(1-z)^2\le f_z$. The expected counting
density in $z$ divided by $n(1+\delta)$ is
$(B_2/2)(c r_t/t) f_z^{(n-3)/2}/\sqrt{1+B_2\ell z}$ by change of
variables. We need both sides of a density comparison. Use constants
\[
\begin{array}{c|rrrrrr}
 &N_b&u_b&d_1&d_2&d_3&H_d\\ \hline
 \mathrm A&400&1.25&1.51&.247&1.008&2048\\
 \mathrm B&200&1.275&1.52&.245&1.02&1280
\end{array}
\]
For $0\le y\le u_b$,
\[
 q_p(y)\ge Q(y),\qquad
 1/2-q_p(y)\ge(1-d_1/N_b)(1/2-Q(y)).
\]
In fact $f_p(0)/\varphi(0)$ is between $\sqrt{1-3/n}$ and
$\sqrt{1-2/n}\le1-1/n$ by the chi bounds. The log ratio increases by
at most $(2y^2-d_2y^4)/n$ using $\log(1-v)\le-v-v^2/2$. Its exponential
factor is at most $1+d_3(2y^2-d_2y^4)/n$ since
$\exp(2u_b^2/N_b)<d_3$. The polynomial is increasing here, so its
average against the decreasing $\varphi$ on $[0,y]$ is at most its
uniform average. Now $d_3(2u_b^2/3-d_2u_b^4/5)<1$ and
$\sqrt{1-3/N_b}\ge1-d_1/N_b$, proving both comparisons.

Write $L_a(y)=\min_{0\le v\le1}\{yv^2+a(1-v)\}$, equal to $y$ through
$a/2$, then $a-a^2/(4y)$. The diagonal plus $a_0 L_Y$ before averaging
is at least $\sum_J w_i L_{a_0}(w_i C_p(u_i))$. Put
\[
 (R_f,h_f)=\begin{cases}
 (1,\alpha_0(1+W_f L))&\mathrm A,\\
 (1+(k-1)v_0/[399(k-1+v_0)],\alpha_0^2 u/(u-1))&\mathrm B.
 \end{cases}
\]
Then $c/d\ge R_f$ by \eqref{sig:shape} and $c r_t/t\ge h_f$ by
\eqref{sig:haz}, since $\kappa/(\kappa-1)=\alpha K/(K-1)$.
By increase, concavity and $L_{a_0}(0)=0$,
$w_i L_{a_0}(w_i C)\ge R_f f_z^2 L_{a_0}(C)$ for $C\ge0$. In particular
the combined density power is $f_z^{(n+1)/2}$, bounded below by
\[
 E_b(B_2z),\qquad E_b(y)=e^{-y/2}
 \left[1-\frac1{N_b}\left(\frac y2+
 \frac{(1+1/N_b)y^2}{4(1-y/N_b)}\right)\right]>0
 \quad(0\le y\le B_2),
\]
by the lower log bound. For $z=j/H_d$, $z'=(j+1)/H_d$,
$j=0,\ldots,H_d-1$, take
\begin{align*}
 C_j&=\min\left\{(1-P_0)Q\left(\frac{U(L,z)}{\sqrt{1-B_2 z'/N_b}}\right),
 P_0(1-d_1/N_b)(1/2-Q(U(R,z')))\right\},\\
 J_f&=R_f h_f\frac{B_2}{2H_d}\sum_j
 \frac{E_b(B_2z')L_{a_0}(C_j)}{\sqrt{1+B_2 R z'}}.
\end{align*}
This is a lower sum by monotonicity of $U$ in both arguments. The
normal comparisons apply at the true $u_i$ before rounding its bounds,
so an upper enclosure beyond $u_b$ does not matter.
Together with \eqref{sig:clip} the two pairing bounds now give
\eqref{sig:fl} with
\begin{equation}\label{sig:frame}
 B_f=\min_{[L,R]}\frac{J_f-\rho((1-P_0)T_f+C_f+a_0 L_c)}{1+a_0},
 \qquad P_f=\frac{1-P_0+a_0}{1+a_0}.
\end{equation}
In A use the rounded-down $B_f$ in the table and weaken $P_f$ to $.65$.

\subsection{Signed trace and the common direction}

Return to the active cone. Let $P_1=\mathrm{Id}-\mathbf1\mathbf1^T/n$,
$L=P_1(G-d\mathrm{Id})P_1/d$, and put
\[
 t_{\mathcal C}=\operatorname{tr}|L|/n,\quad T=\mathbb E t_{\mathcal C},\qquad
 x_{\mathcal C}=-\operatorname{tr} L/n=(|B\mathbf1|^2-nK)/(n^2d),\quad
 x=\mathbb E x_{\mathcal C}.
\]
Let $Q_z$ project off the supporting normal $z$. Then
$x_{\mathcal C}=(|z|^{-2}-K/n+|Q_z B\mathbf1/n|^2)/d\ge0$.
The first numerator term is at most $K D_{\mathcal C}/(n H_0^2)$ since
$|z|^{-2}\le1$. Since $|Q_z P_i|\le\sqrt d$ and
$|Q_z m_{\mathcal C}|\le\sqrt{D_{\mathcal C}}$,
\[
 |Q_z B\mathbf1/n|\le\sqrt{D_{\mathcal C}}/(n L_0)+
 \sqrt d\operatorname{av}_i |L_i/L_0-1|.
\]
Set $A_*=C H_0 L_0=tH_0/(c\theta)$. Use $A=t_0^2/2$, $H_l=.852$ in A
and $A=k/2$, $H_l=H_b$ in B. Then $A_*\ge A$, $H_0 L_0\ge H_l$.
Indeed $d A_*\ge(1-2/n)t^2/2$ and \eqref{sig:shape} together with
$H_0\ge t\alpha K/(K-1)$ gives $d A_*\ge\alpha K/V_*\ge\alpha K/2$;
here $d\le\alpha$.

At an exit $y<t$, $0\le L(y)/L_0-1\le(b(y)+\sqrt{2b(y)})/A_*$ by
\eqref{sig:eb} and monotonicity. Above $t$, put $v=1-L(y)/L_0\in[0,1]$.
Then $e(y)\ge A_*v$ by $b\ge0$, so $A_*^2 v^2/(1+A_*v)\le2b(y)$.
Since $\sum L_i=m_{\mathcal C}\cdot z\le n/\sqrt K$, we obtain
\begin{align*}
 \operatorname{av}_i |L_i/L_0-1|
 &\le\min\{1+1/\sqrt{H_l},a_1\sqrt{Z_{\mathcal C}}+Z_{\mathcal C}/A\}
 \le c_1\sqrt{Z_{\mathcal C}},\\
 a_1&=\sqrt{2(1+A)}/A,\qquad
 c_1=(a_1+\sqrt{a_1^2+4(1+1/\sqrt{H_l})/A})/2,
\end{align*}
by intersecting the two bounds after division by $\sqrt{Z_{\mathcal C}}$.
Minkowski therefore gives
\[
 x\le\frac{D'}{d A_*}+
 \left[\sqrt{\frac{KD'}{nd A_*}}+c_1\sqrt\mu\right]^2
 \le\frac{D'}{(1-2\rho)A}+
 \left[\sqrt{\frac{kD'}{A(N-2)}}+c_1\sqrt\mu\right]^2.
\]
In A use $K/t^2\le k/t_0^2$ by the root bound, in B use
$d A_*\ge\alpha K/2$. In particular $x\le x_0$ where
\begin{equation}\label{sig:x}
 \frac{x_0}{\delta_0}=\begin{cases}
 \displaystyle\frac1{(1-2\rho)A}+
 \left(\sqrt{\frac{k}{A(N-2)}}+c_1\sqrt\beta\right)^2&\mathrm A,\\[6pt]
 \displaystyle\max\left\{\frac1{(1-2\rho)A}+\frac{21k}{A(N-2)},
 1.05 c_1^2\beta\right\}&\mathrm B.
 \end{cases}
\end{equation}
The second line uses $(u'+v')^2\le21(u')^2+1.05(v')^2$ and the joint
budget \eqref{sig:budget}.

We claim the complementary frame bound
\begin{equation}\label{sig:fu}
 \mathcal F/d\le m_0-\delta/2+T/2+(1/2+1/(k-1))x_0.
\end{equation}
In the splitting along $\mathbf1/\sqrt n$, write the blocks of $G$ as
$(g,u'^T;u',H)$. Then $g=K+nd x_{\mathcal C}$ and
$g-u'^T H^{-1}u'=n/|z|^2\ge K>d$. Completing a square in $G-d\mathrm{Id}$
and dropping a positive rank-one matrix gives
\[
 \operatorname{tr}(\mathrm{Id}-G/d)_+\le\operatorname{tr}(\mathrm{Id}-C')_+,
 \qquad C'=H/d-vv^T>0,\quad v=u'/\sqrt{d(g-d)}.
\]
If $J$ projects onto the eigenvalues of $C'$ below one, the increase
from $\operatorname{tr}(\mathrm{Id}-H/d)_+$ is at most
\[
 v^TJv\le v^T(C')^{-1}v=\frac{g-n/|z|^2}{n/|z|^2-d}
 \le\frac{nd x_{\mathcal C}}{K-d},
\]
by rank-one inversion. The compressed deficit is
$n(t_{\mathcal C}+x_{\mathcal C})/2$. The active basis frame has the
spectrum of $G$. Each missing active site costs at most one in the
trace after division by $d$ by rank-one interlacing of nonnegative
frames, and additions cannot increase the deficit. Average and use
\eqref{sig:miss} to conclude \eqref{sig:fu}.

\subsection{Centering the loss on the active rows}

Write $\gamma=(u+1-2u\rho)/(u-1)$ for a finite box endpoint, $1$ on
the infinite box, so $\gamma\le(\kappa+1)/(\kappa-1)$. Use $\nu$ in
the A table, and in B use
\[
 \nu=\max\{1.16\gamma,\ 1+1/(.795t_0)-1/t_0^2+\rho+\sqrt u\,\rho/.795\}.
\]
Define $\phi(y)=y^2/(2+\nu|y|)$. At exit $x=x_i$ use
$s_x=t(x-t)/c$, $Y_i=(t/c)(Z_i-d A_i-t)$. First,
\begin{equation}\label{sig:positive}
 b(x)\ge\alpha^2\gamma\phi(s_x)\qquad(x\ge0).
\end{equation}
For $x\ge t$ this follows from the proof of \eqref{sig:eb} retaining
$2/\theta\ge\gamma$. For $0\le x<t$ take $u'=-s_x$,
$l=(c/t)f(x)/q(x)$. The tilted mean at zero is
$\sqrt{2n/\pi}/\mathbb E\chi_{n+1}\ge.795$ by Jensen. Convexity of
$1/H^+$ and $H\ge H^+$ on positive tails give
$t/H(x)\le1+(1-x/t)(t/.795-1)$. Consequently
\[
 \alpha/l=\frac{t}{H(x)}\left[1+(1+x/t)u'/n\right]\le1+D_1 u',
 \qquad D_1=\frac1{.795t}-\frac1{t^2}+\frac1n+\frac{t}{.795 n},
\]
using $x/H(x)\le1$. With the derivative $D$ of the tangent loss above,
$\partial_{u'} b=l(-D(x)-b)$ and $-D(x)\ge\alpha\gamma u'$.
For $1+D_1\le\nu\le2$ one has
$\phi(u')+(1+D_1u')\phi'(u')\le u'$: clearing denominators requires
$3\nu\ge2+4D_1$, $\nu\ge1+D_1$. Thus $\alpha^2\gamma\phi(u')$ is a
subsolution with the same initial zero, proving \eqref{sig:positive}
by an integrating factor. In B the bound on $D_1$ uses decrease of the
first two terms for $t\ge t_0>1.88$ and $t\le\sqrt u$. In A check
$1+D_1$ with $n=N$ at $t_0$ and $\sqrt u$ (use $\sqrt N$ on the last
box). These endpoints suffice because the derivative is negative at
$1.88$ and its derivative changes from negative to positive just once.
Above $\sqrt N$ use $D_1\le2\sqrt\rho/.795+\rho$.

\paragraph{Coupling at the reference exit.}
For $x\ge0$ put $U=(Z_i^2-x^2)/(1-x^2/n)$. Its conditional density on
$(0,n)$ is proportional to
\[
 (1-U/n)^{(n-3)/2}/\sqrt{x^2+(1-x^2/n)U}.
\]
Write $\mathbb E_x$ for this law. At fixed $U$,
$Z_i-d A_i=a\sqrt{x^2+(1-x^2/n)U}+d x\sqrt{1-U/n}$ has derivative
between 0 and 1 in $x$. Denote $nY_i$ at $x=t$ by $R(U)$. Rationalizing
the differences gives
\begin{align*}
 R(U)&=jU(\theta-D_2 U), &D_2&=(1-\theta/n)(cj+(1-c)v)v,\\
 j&=1/(1+\sqrt{1+\ell U}), &v&=1/(1+\sqrt{1-U/n}).
\end{align*}
Center by the \emph{same} $h_*/n$ on every row, where
$h_*=\mathbb E_t R=(nt/c)((1-1/\kappa)H_0-t)\ge0$.
Since $D_2\ge(1-2/n)j/2$, the positive part is bounded by
$\theta^2/[4(1-2/n)/2]$, hence by $h_b=2.02$ in A, $2.03$ in B.

We give the scalar moment estimates uniformly in the conditioning $x$:
\begin{equation}\label{sig:center}
 \mathrm A:\quad \mathbb E_x R^2\le4.8,\quad \mathbb E_x R\ge-.41;
 \qquad \mathrm B:\quad \mathbb E_x(R-1)^2\le1.95.
\end{equation}
The density of $U$ is a decreasing tilt of an exponential of rate
$\lambda_b'=.496$ in A and $.492$ in B. In A, $D_2\ge.497j$ and
$D_2\le v^2\le.265$ for $U\le n/10$. Thus for $b'=\theta/.265$ the
negative part is bounded there by $.265 U(U-b')_+/2$ and everywhere
by $U^2/2$. Integrate the increasing majorants under the exponential,
adding the entire integral of $U^4/4$ above 40, which is below $.002$.
For $l=\lambda_b'$ the mean negative part and total second moment are
therefore bounded respectively by
\begin{align*}
 &(.265/2)e^{-lb'}(2/l^2+b'/l)+.002,\\
 &(\theta^2/(4\cdot.497))^2+
 (.265^2/4)e^{-lb'}(24/l^4+12b'/l^3+2(b')^2/l^2)+.002.
\end{align*}
The expressions are convex in $\theta$ by their positive-part integrals;
substitution at $.83,2$ gives the stated bounds.

In B it suffices by layer cake of the decreasing tilt to bound every
prefix average against the exponential. Extend the squared loss by
zero beyond $n$. For fixed $\ell,c,n$ it is convex in $\theta$, so use
the two endpoints $1.45(k'-1)/(k'-1+1.45)$ and $2$ in each auxiliary
band $[k',u']$ with consecutive endpoints
$7,10,15,20,30,40,60,80,100,120$. Use \eqref{sig:ell} with $k',u'$,
$N=200$, $v_0=1.45$, obtaining $[L,R']$. On each $[x',z']=[i,i+1]/40$,
$0\le i<1600$, take
\begin{align*}
 j_0&=(1+\sqrt{1+R'z'})^{-1},\quad j_1=(1+\sqrt{1+Lx'})^{-1},\quad
 v_1=(1+\sqrt{1-z'/200})^{-1},\\
 d_0&=.99j_0/2,\qquad d_1=((1-u'/200)j_1+(u'/200)v_1)v_1.
\end{align*}
Indeed $j\in[j_0,j_1]$, $D_2\in[d_0,d_1]$ by $1-c=t^2/n\le u'/200$.
Let $a_i$ be the larger endpoint square of
$[j_0 x',j_1 z'][\theta-d_1 z',\theta-d_0 x']-1$ using interval
multiplication. For $q'=e^{-.492/40}$ the checks are
\[
 (1-q')\sum_{i=0}^{m-1}a_i(q')^i <1.95(1-(q')^m),\qquad 1\le m\le1600.
\]
A step function's prefix averages lie between the adjacent endpoint
averages (use the first value at zero). At $m=1600$ add to the left
$e^{-40l}\sum_{i=0}^4(4!/(4-i)!)40^{4-i}/l^i$, $l=.492$, integrating
$U^4$ over the remaining tail since $|R-1|\le U^2$ there. The least
terminal slack after this addition is above $.05286$.

\paragraph{Both signs of the exit.}
Put $\varepsilon=(R-h_*)/n$. For $x>0$ the normalized density relative
to the one at $t$ lies between $\min(x/t,t/x)$ and $\max(x/t,t/x)$:
the unnormalized ratio varies monotonically from $t/x$ to 1.
Consequently for $x\ge a't$, $a'=.4$ in A or $1/3$ in B,
\[
 |\mathbb E_x R-h_*|\le \sqrt{V_b}\,|x-t|/(a't),\qquad
 V_b=4.8\ \text{or}\ 1.95,
\]
using \eqref{sig:center} at $t$ and subtracting 1 in B. Below $a't$,
use $2.02+.41$ in A, $2\sqrt{1.95}$ in B. This gives
$|\mathbb E_x\varepsilon|\le d_b |s_x|/(nt^2)$ with $d_b=5.5,4.2$.
Also $\mathbb E_t(R-h_*)^2\le V_b$ and $\mathbb E_x(R-h_*)^2\le4V_b$
by Minkowski. In the window $.9t\le x\le1.1t$ in A or
$.85t\le x\le t/.85$ in B use the normalized ratio instead to get
$\mathbb E_x(R-h_*)^2\le b_b$, $b_b=5.6,2.3$ respectively. Outside the
window $|s_x|\ge a'' t^2$, $a''=.1,.15$, so in all cases
\[
 \mathbb E_x\varepsilon^2\le b_b/n^2+c_b\phi(s_x)/(nt^2),
 \qquad c_b=5,2\quad\text{in A,B respectively}.
\]
Indeed $c_b N(a'')^2 t_0^2/(2+2a''t_0^2)>4V_b-b_b$, using
$t_0>1.88$ in A, $t_0^2>4.49$ in B.

By the fixed-$U$ derivative bound, $Y_i-h_*/n$ lies between
$\varepsilon$ and $s_x+\varepsilon$. Both endpoint losses are at most
$\phi(s_x)+\phi'(s_x)\varepsilon+\varepsilon^2$: use $0\le\phi''\le1$,
so the first two terms sum to at least $-\varepsilon^2/2$, and
$\phi(\varepsilon)\le\varepsilon^2/2$. Apply convexity, the preceding
estimates, $|s_x\phi'(s_x)|\le2\phi(s_x)$ and \eqref{sig:positive}.

For $x<0$, $Z_i-d A_i\le a\sqrt n\le t$, since
$t(\sqrt n-t)=ct\sqrt n/(1+t/\sqrt n)\ge2c\ge na-t^2$. Thus $Y_i\le0$.
Let $l'=\nu/\gamma$, $m'(K)=(.5-\rho)K+.5$. We have
$0\le H(x)\le L(x)$, $L(x)\ge L(0)\ge.795$ by the same chi mean formula,
and $\theta\le(K-1)/m'(K)$. Hence
\begin{multline*}
 l'b(x)-\mathbb E_x|Y_i-h_*/n|\ge-l'-h_b\rho\\
 {}+\frac tc\left[.795\min\left\{l'm'(K)\frac K{K-1}-1,\ l'm'(K)\right\}-\sqrt K\right].
\end{multline*}
Indeed the linear expression in $H,L$ inside the brackets before
bounding is $(l'K/\theta-d)L+(1-l'/\theta)H-t$; take its minimum
at $H=0$ or $H=L$. Each bracket increases in $K$: the derivative is at least
$.795l'(.5-\rho-1/(k-1)^2)-1/(2\sqrt k)>0$. In each box check at $k$
that both brackets exceed $(l'+h_b\rho)/t_0$. This proves
$\mathbb E_x\phi(Y_i-h_*/n)\le b(x)/\gamma$ by $\phi(y)\le|y|/\nu$.
Combining the signs gives the conditional estimate
\begin{equation}\label{sig:Z}
 \mathbb E_{\mathcal C}\operatorname{av}_i\phi(Y_i-h_*/n)\le Z(Z_{\mathcal C}),\quad
 Z(z)=\frac{1+c'\rho/t_0^2}{\alpha_0^2\gamma}z+b_b\rho^2,
 \qquad c'=16,11\quad\text{in A,B}.
\end{equation}
The centering costs only order $N^{-2}$ additively and cancels exactly
in pair differences.

\subsection{A diagonal Gaussian score}

Fix the cone and use the Gaussian coefficients $A$ of density
proportional to $e^{-A^TGA/2}$ on the positive orthant. In this
paragraph expectations of $A$ are Gaussian. Set $m_i=\mathbb E A_i$,
$R_i=A_i(GA)_i-1$. Integration by parts gives
$\mathbb E R_i f=\mathbb E A_i\partial_i f$ for polynomials; the boundary
term vanishes by the factor $A_i$ and Gaussian decay. In particular
\begin{equation}\label{sig:score}
 \mathbb E R_i A_j=m_i\mathbf1_{i=j},\qquad
 \operatorname{Cov}(R_i/m_i,R_j/m_j)=\mathbf1_{i=j}/m_i^2+G_{ij}(1+C_{ij}),
\end{equation}
by taking $f=1,A_j,R_j$, where $C$ is the covariance of $(A_i/m_i)_i$.
Its diagonal is at most one by log concavity of each nonnegative
marginal. Thus the entrywise product $G\circ C$ is positive semidefinite
by the Schur product theorem and has trace at most $n$.

Put $z_i=\mathbb E_{\mathcal C} b(x_i)$ in spherical variables. For a
fixed Gaussian transverse vector the conditional coefficient mean is
the normal excess mean $l(T_i)$ above the threshold $T_i$. For $u'\ge0$,
the excess has density proportional to $e^{-u'y-y^2/2}$ on $y>0$, so
its second moment $1-u'l(u')$ by parts is at most $2l(u')^2$. Hence
$l(u')\ge2/(u'+\sqrt{(u')^2+8})$ and $1/l(u')^2\le (u')^2+4$.
For $u'<0$ use decrease of $l$ (derivative minus the variance). Jensen
therefore bounds $m_i^{-2}$ by $4+\mathbb E(T_i)_+^2$. In spherical
variables $(T_i)_+\le(x_i)_+$ on the cone by the exit formula, and the
independent radial multiplier has second moment one. Using
\eqref{sig:eb} for $\mathbb E_{\mathcal C}(s_{x_i})_+^2$ gives
\begin{equation}\label{sig:mi}
 \frac1{(tm_i)^2}\le1+\frac4{t_0^2}+
 \frac{2\sqrt{2z_i/\alpha_0^2}}{t_0^2}+\frac{2z_i}{\alpha_0^2 t_0^4}.
\end{equation}

Take independent uniform $i,j$ including ties. Write $h=e_i-e_j$ for
the difference of coordinate unit vectors, $J=\operatorname{sign}L$
(zero on the kernel), $B_h=h^T|L|h$, and
\[
 W'=Y_i-Y_j=(t/c)h^T(G-d\mathrm{Id})A,\qquad
 \xi=(c/d)\|h^TJ\operatorname{diag}(1/(tm_i))R\|_2,
\]
where the norm is conditional Gaussian $L^2$. For the spherical law at
fixed cone and pair put $\sigma^2=\mathbb E_{\mathcal C}(W')^2$ and
$\psi=\mathbb E_{\mathcal C}\phi(W')$. Gaussian rescaling preserves the
second moment of this linear difference. Its Gaussian cross moment with
the variable defining $\xi$ is $B_h$ by \eqref{sig:score}, since $J$
kills constants. Thus $B_h\le\sigma\xi$. Also
$0\le B_h\le6$ since $|L|\le L+2P_1$ and
$|P_i-P_j|^2\le4d$ by the common supporting coordinate.
We have $\mathbb E_{ij}hh^T=2P_1/n$, $\mathbb E_{ij} B_h=2t_{\mathcal C}$
and $t_{\mathcal C}\le2$ since $L\ge-P_1$, $\operatorname{tr} L\le0$.

With $s'=2z/\alpha_0^2$ put
\[
 M(z)=2(1+2\rho)^2(1+6/t_0^2+2\sqrt{s'}/t_0^2+s'/t_0^4).
\]
Taking traces in \eqref{sig:score} gives
$\mathbb E_{ij}\xi^2\le M(Z_{\mathcal C})$: use $J^2\le P_1$,
\eqref{sig:mi}, Jensen and $\operatorname{tr}G= n$, $\operatorname{tr}(G\circ C)\le n$.
We also need a pointwise decomposition $\xi^2\le M_0+e_{ij}$,
$e_{ij}\ge0$ with $\mathbb E e_{ij}\le E(T)$, now averaging cones too.
In A take
\[
 M_0=M(0),\qquad E(T)=M(\mu_0)-M(0)+2(1+2\rho)^2/t_0^2.
\]
Indeed $|Jh|^2\le2$, and $h^TJGJh\le h^TGh\le4d$ since
$JP_1 G P_1J=d(J^2+L)$. These handle the first two terms of
\eqref{sig:mi} and $G$ in the baseline. For $e_{ij}$ take the remaining
nonnegative diagonal bound and the $G\circ C$ contribution, whose mean
is bounded as above using concavity of $M$.

In B refine the latter contribution by
$G\circ C\le d\mathrm{Id}+(G-d\mathrm{Id})_+\circ C$ in semidefinite
order. The product on the right has trace at most
$\operatorname{tr}(G-d\mathrm{Id})_+$. In the block splitting used in
\eqref{sig:fu}, the scalar and transverse blocks of $G-d\mathrm{Id}$
are $K-d+nd x_{\mathcal C}$ and $dL$. Its cross vector is
$\sqrt n P_1 B^T Q_z(B\mathbf1/n)$, of norm at most $nd\sqrt{x_{\mathcal C}}$
since $\|BP_1\|^2\le\operatorname{tr}(P_1 G P_1)\le nd$ and
$|Q_z(B\mathbf1/n)|^2\le d x_{\mathcal C}$. The off-diagonal block
matrix alone has positive trace equal to that norm. By subadditivity,
\[
 \operatorname{tr}(G-d\mathrm{Id})_+/n\le (K-1)/(n-1)+
 d(x_{\mathcal C}+\sqrt{x_{\mathcal C}}+t_{\mathcal C}/2).
\]
Absorb $d\mathrm{Id}$ in the baseline and average the remaining product
as before to obtain in B
\begin{align*}
 M_0&=M(0)+2(1+2\rho)^2/t_0^2,\\
 E(T)&=M(\mu_0)-M(0)+\frac{2(1+2\rho)^2}{t_0^2}
 \left(\frac{u-1}{N-1}+T/2+x_0+\sqrt{x_0}\right).
\end{align*}

\paragraph{Pair loss and third moment.}
First $\mathbb E_{ij}\psi\le2Z(Z_{\mathcal C})$. Put
$g(x)=x/(2+\nu|x|)$ and $a(x)=1+\nu|x|$. We have
\[
 \phi(x)+\phi(y)-\phi(x-y)\ge
 2g(x)g(y)\left(1+\frac{2}{a(x)+a(y)}\right).
\]
For opposite signs this is an identity. For like signs replace $y$ by
$-y$ in the identity and use
$\phi(x+y)+\phi(x-y)\le2\phi(\sqrt{x^2+y^2})\le2\phi(x)+2\phi(y)$,
since $u\mapsto\phi(\sqrt u)$ is concave and vanishes at zero.
The right side is a positive semidefinite kernel: write
$1/(a+b)=\int_0^\infty e^{-at}e^{-bt}\,dt$.
Sum over all ordered pairs of the centered rows and use \eqref{sig:Z}.

Second, $\mathbb E_{\mathcal C}|W'|^3\le2.67\sigma^3$. Independent
Gaussian rescaling can only increase the absolute third moment by
Jensen, and the resulting linear variable is log concave by marginalization.
The required comparison follows from Murawski's shifted-exponential
theorem \cite[Theorem~1.3]{Murawski}. We give the direct argument used
in the formal proof, which needs only the two moments in question.

\begin{lemma}\label{sig:third}
For a real log-concave random variable $X$,
$\mathbb E|X|^3\le 2.67(\mathbb E X^2)^{3/2}$.
\end{lemma}
\begin{proof}
First take $X=E-y$ with $E$ a unit exponential. Write $u=y-1$.
Integration gives $\mathbb EX^2=1+u^2$ and
\[
 \mathbb E|X|^3=
 \begin{cases}
  6-6y+3y^2-y^3,&y\le0,\\
  12e^{-y}+u^3+3u-2,&y\ge0.
 \end{cases}
\]
Use $(1+u^2)^{3/2}\ge(3v(1+u^2)-v^3)/2$ for $v\ge0$.
For $y\le0$ or $y\ge2$, take $v=|u|$, using $e^y\ge5$ in the latter
case. On $[0,2]$ take $v=1.05$ and put
\[
 D=2.67(3v(1+u^2)-v^3)/2-u^3-3u+2,\qquad
 T=\sum_{k=0}^5 y^k/k!.
\]
Then $DT\ge12$, which suffices since $T\le e^y$. Here is a rational
check: divide $DT-12$ by $(y-2/3)^2$, with quotient $Q$ and remainder
$L$. By expansion $Q-2-y^3(8-y^3)/120$ has nonnegative coefficients
and $2(y-2/3)^2+L$ has negative discriminant.

For the general case we may assume a positive continuous density $f$:
add an independent Gaussian of variance tending to zero and pass to the
limit in both moments. Normalize $\mathbb EX^2=1$. Choose $c\in(-1,1)$
so that $\int_c^\infty(x^2-1)f(x)\,dx=0$; the integral changes sign
between the endpoints. The other half has the same balance, so after
reflection it suffices to work on $[c,\infty)$.

For $a\in[\max(c,0),1)$ set $d=\max(c,-a)$ and
\[
 r_a(x)=|x|^3-2.67-\frac{2.67-a^3}{1-a^2}(x^2-1),\qquad
 R_d=\frac{2}{\sqrt{2-d^2}-d}.
\]
The exponential $g(x)=A e^{-R_dx}\mathbf1_{x\ge d}$ has the same
quadratic balance for every $A>0$, and $\int r_a g\le0$ by the first
part. On $[0,\infty)$ the roots of $r_a$ are $a$ and $b=b(a)>1$.
It is negative between them and positive outside. The second root
is continuous and tends to infinity
as $a\uparrow1$, by factoring out $x-a$.

Write $q_d(x)=\log f(x)+R_dx$. If $q_d(a)=q_d(b)$, choose
$\log A=q_d(b)$. Concavity gives $f\ge g$ on $[a,b]$ and $f\le g$
on the rest of $[d,\infty)$. On $[c,d)$ we have $r_a\le0$. Thus
$r_a f\le r_a g$ throughout the half-line. This also works at the
initial $a=\max(c,0)$ if $q_d(a)\ge q_d(b)$, since then $d=a$.

By continuity the only remaining case is $q_d(a)<q_d(b)$ for all $a$.
As $a\uparrow1$ we have $d=c$ eventually. Concavity and $b\to\infty$
give $q_c(x)\le q_c(1)$ for $c\le x<1$ and $q_c(x)\ge q_c(1)$ for
$x>1$. Taking $\log A=q_c(1)$ gives $(x^2-1)(f-g)\ge0$ on the
half-line. Its integral is zero, hence $f=g$ there almost everywhere.
In each case quadratic balance gives the claim.
\end{proof}

Cauchy applied to $|W'|/\sqrt{2+\nu|W'|}$ and
$|W'|\sqrt{2+\nu|W'|}$ gives $\sigma^2\le\psi(2+2.67\nu\sigma)$.
By monotonicity and $B_h\le\sigma\xi$,
$B_h^2\le\psi(2\xi^2+2.67\nu B_h\xi)$, also when $\xi=0$.
Take roots and average by Cauchy. Using concavity of $M$ and affinity
of $Z$ gives
\begin{equation}\label{sig:mixed}
 T^2\le Z(\mu)[M(\mu)+1.335\nu\mathbb E B_h\xi].
\end{equation}
This holds also conditionally with $t_{\mathcal C},Z_{\mathcal C}$ in
place of $T,\mu$. For $Z_{\mathcal C}\le.15$ use
$\mathbb E_{ij} B_h^2\le12t_{\mathcal C}\le24$ and check
$M(.15)+1.335\nu\sqrt{24M(.15)}<36$; above this use $36 Z(.15)>4$.
Thus $\mathbb E t_{\mathcal C}^2\le36Z(\mu)$.

For $U=\mathbb E\operatorname{av}_i (|L|_{ii})^2$, expand the square,
using $|L|\mathbf1=0$:
\[
 \mathbb E B_h^2=2U+2\mathbb E t_{\mathcal C}^2+4\mathbb E\operatorname{tr} L^2/n^2
 \le2U+3\mathbb E t_{\mathcal C}^2+4T/n.
\]
Indeed the positive eigenvalues sum to at most $nt_{\mathcal C}/2$,
the negative ones have magnitude at most one. Write $v_i=Q_zP_i/\sqrt d$
with mean $\bar v$. Then $|\bar v|^2\le x_{\mathcal C}$,
$\operatorname{av}_i |v_i-\bar v|^2\le1$, and expanding the diagonal gives
$L_{ii}=-x_{\mathcal C}-2\bar v\cdot(v_i-\bar v)$. Since
$|L|_{ii}\le2+L_{ii}$, multiplying by $|L|_{ii}$ and using Cauchy gives
$U\le2T+2\sqrt{Ux}$. Therefore
\begin{align*}
 \mathbb E B_h^2&\le V(T):=2(\sqrt{x_0}+\sqrt{x_0+2T})^2+108 Z(\mu_0)+4\rho T,\\
 \mathbb E B_h\xi&\le2T\sqrt{M_0}+
 \min\{\sqrt{V(T)E(T)},3E(T)/\sqrt{M_0}\}=:D(T).
\end{align*}
For the last line use $\sqrt{M_0+e}\le\sqrt{M_0}+\sqrt e$ and Cauchy,
or the tangent at $M_0$ and $B_h\le6$.

\subsection{Closing the inequalities and reproducing the finite tests}

From \eqref{sig:fl} and \eqref{sig:fu}, since $P_f>1/2+B_f$,
\[
 T\ge T_0=2\left[B_f(1+\delta_0)-(P_f-1/2)\delta_0-m_0
 -(1/2+1/(k-1))x_0\right].
\]
But the following two strict inequalities hold on all the boxes:
\begin{equation}\label{sig:last}
 T_0>0,\qquad
 \mathcal D:=T_0^2-Z(\mu_0)[M(\mu_0)+1.335\nu D(T_0)]>0.
\end{equation}
This contradicts \eqref{sig:mixed}, because $V(T)/T,E(T)/T$ are
nonincreasing for positive $T$, and hence the upper bound for $T^2$
divided by $T^2$ decreases. Thus \eqref{sig:target} follows.

Here are the remaining data for \eqref{sig:last}. In B form the
increasing list of integers
\[
\begin{gathered}
 28,29,\ldots,124;\quad126,128,\ldots,202;\quad206,210,\ldots,302;\\
 310,318,\ldots,406;\quad422,438,454,470,480.
\end{gathered}
\]
Use every consecutive pair $i,j$ as the closed box $[i/4,j/4]$ for
$K$. The following entries, read across, are the successive lower
endpoints $N$ for $n\le399$; the first column identifies the first
$i$ in that row. No monotonicity in $N$ of the tests is needed.
{\small
\[
\setlength{\arraycolsep}{3pt}
\begin{array}{r|rrrrrrrrrr}
 i&\multicolumn{10}{c}{N\text{ for successive boxes}}\\ \hline
  28&211&212&214&216&218&220&222&224&224&226\\
  38&227&229&230&232&233&235&236&238&239&241\\
  48&242&244&245&247&247&248&249&250&251&253\\
  58&254&255&256&257&258&259&260&261&262&263\\
  68&264&265&266&267&268&269&270&271&272&273\\
  78&273&274&274&275&276&276&277&278&278&279\\
  88&280&280&281&282&282&283&284&284&285&286\\
  98&286&287&287&288&288&289&290&290&291&291\\
 108&292&292&293&293&294&294&295&295&296&296\\
 118&297&297&298&298&298&299&300&301&302&303\\
 132&304&305&305&306&307&307&308&309&309&310\\
 152&311&311&312&312&313&314&314&315&315&316\\
 172&316&317&317&318&318&319&319&320&320&321\\
 192&321&322&322&322&323&324&325&326&326&327\\
 222&328&328&329&330&330&331&332&332&333&333\\
 262&334&334&335&335&336&336&337&337&338&338\\
 302&339&340&341&341&342&343&344&344&345&345\\
 382&346&346&347&348&349&350&351&351&&
\end{array}
\]
}
For each upper endpoint $U$ of Proposition~\ref{sig:bounds}, take the
largest entry for $i<4U$. For the sloping endpoints the table satisfies
$N\le321$ or $3(N-1)\le5i$, and $N\le348$ or $6(N-1)\le5i$ respectively;
thus the left edge is already reached at the last omitted dimension.

\paragraph{Arithmetic instructions.}
In \texttt{certificates/}, the scripts \texttt{signed62.py} and
\texttt{signed63.py} implement A and B respectively. Run
with Python 3.13, \texttt{python-flint} 0.9.0 and assertions enabled.
The following also specifies a replay without a search for the boxes.
Use 112-bit Arb balls with outward endpoints for the operations above,
including powers, exponentials and the normal integral
$1/2-Q(y)=\operatorname{erf}(y/\sqrt2)/2$. Test a strict inequality only
when the full difference ball has the required sign. Take the lower
endpoint for a floor used as a lower bound and the upper for a ceiling
used as an upper bound. For a scaled interval $[a,b]$ of positive
length in case B, use cell indices $\\lfloor a_{\\rm lo}\\rfloor$ through
$\\lceil b_{\\rm hi}\\rceil-1$, inclusive. In particular the product estimates are
interval evaluations on whole cells, not samples of the density.

In \eqref{sig:frame} put $D=10^{12}$. Round both positive factors
$E_b(B_2z')$ and $\sqrt{1-B_2z'/N_b}$ down to multiples
of $1/D$. Round $b(1-z)$ up, $b(1-z')$ down, $B_2 z$ down and $B_2 z'$
up at that scale. In the two denominators of $U$ round each root down
at the left endpoints and up at the right, using integer square root
of $\lfloor D^2 x\rfloor$ for $\sqrt x$, adding one for an upper bound,
then dividing by $D$. For the first normal argument round up to a
multiple of $10^{-5}$, for the second down. Bound the normal integral
at the first argument upwards and at the second downwards at scale $D$.
Round each branch of $C_j$, then $L_{a_0}(C_j)$, then the entire summand
downwards at scale $D$, with the right-end denominator rounded up.
Thus discarded fractions are on the safe side even before summation.
Using an extra unit in upward rounding is harmless. Minimize the resulting
lower bounds over the indicated $\ell$ cells. In A take the floor at
scale $10^7$ as tabulated; in B keep the ball bound.

For each box compute \eqref{sig:da} or \eqref{sig:db} first, checking
positive denominators, the indicated moment and rebate tests and, in B,
$W<5$, $s_0-\sqrt{W/p_0}>1.5$, \eqref{sig:v0}. Check the bounds on
$\delta_0,\mu_0$, the two negative-exit brackets, $1+D_1\le\nu<2$ by
the endpoint rules, the two tests at $.15$, and $P_f>1/2+B_f$. Use
\eqref{sig:miss}, \eqref{sig:x}, \eqref{sig:Z} in \eqref{sig:last}.
The lower floors at scale $10^7$ of $\mathcal D$ in A appear in the
moment table. In B all 178 boxes have $T_0>0$ and the least lower floor
of $10^9\mathcal D$ is 65. These computations concern scalar inequalities
only; the covering implication uses the preceding geometric and
probabilistic arguments. This completes Proposition~\ref{sig:bounds}.

\section{Verification materials}\label{sec:verification}
Run the checks from \texttt{certificates/} with Python 3.13, assertions enabled, and \texttt{python-flint} 0.9.0. They certify closed cells, not the printed decimals. We adapted Wren Aquila's fixed-point, graph and moment routines \cite{Aquila} (\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}) in \texttt{finite41/extended/} and \texttt{probe55/}, extending the tables, sharpening concentration bounds and adding interval drivers.

In Lean we prove the bound and classify equality for all radii when
$n\ge400$ and for $K\le6.0025$ when $n\ge41$. To check
\texttt{UnitCapCover.calibrated} from the project root, run
\texttt{python -B certificates/c16/replay.py}.

For every $n\ge3$ we also prove the bound and classify equality for
$K\le1+\pi/(5n)$. In fact, as soon as $K>1$, Schejter's bound gives
$m\ge2n+1$ by integrality. Lean proves that $\Psi_*(1-K/n)$ first reaches
$2n+1$ at a value $K_n$ with
$1+\pi/(5n)<K_n<1+4\pi/(15n)$. Thus the bound is strict for
$1<K<K_n$ and holds at $K_n$ as well. For $n=3$ and $K>4/3$ we have
$m\ge8$. This proves the bound up to
$K=(1+\sin(\pi/18))/(1-\sin(\pi/18))$, with strictness below that endpoint.

Lean proves strictness for $n\ge41$ when $\sin^2 r\le 1-e(n)$
as in~\eqref{eq:exterior}, for $322\le n\le399$ when $18\le K\le50$,
and for $351\le n\le399$ when $18\le K\le120$.
The verified charts also give strictness for $6.0025\le K\le6.5$ at $n=41$,
for $9\le K\le10$ at $n=46$, and for $K\ge18$ at $n=101$.
The general theorem \texttt{UnitCapCover.of\_tests} takes the remaining
angular and chart tests and the low-dimensional comparison as inputs.

\end{document}